\ifdefined\pdftrailerid\pdftrailerid{}\fi

\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem,booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{inkblue}{RGB}{23,76,130}
\definecolor{ochre}{RGB}{167,70,12}
\usepackage[unicode,colorlinks,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Global selection and switching times for semilinear heat control with several steady optima},
 pdfauthor={Haibo Lu},pdfsubject={Long-horizon optimal control and the turnpike problem},
 pdfkeywords={semilinear heat equation, global minimizers, turnpike, transition cost}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\roman*)},ref=\textup{(\roman*)}}
\newcommand{\R}{\mathbb R}
\newcommand{\Cplx}{\mathbb C}

\newcommand{\A}{\mathcal A}
\newcommand{\K}{\mathcal K}
\newcommand{\Hy}{\mathcal H}
\newcommand{\E}{\mathcal E}
\newcommand{\Dom}{\mathcal D}
\newcommand{\Dobs}{C^*C}
\newcommand{\Dact}{BB^*}
\newcommand{\Hi}{\mathbb H}
\newcommand{\V}{H^1_0(\Omega)}
\newcommand{\Op}{H^2(\Omega)\cap H^1_0(\Omega)}
\newcommand{\de}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\snorm}[1]{\lVert #1\rVert_\infty}

\newcommand{\om}{\mathfrak s}

\newcommand{\eps}{\varepsilon}

\newcommand{\cF}{\mathcal F}
\newcommand{\cP}{\mathcal P}

\newcommand{\cT}{\mathcal T}
\newcommand{\cG}{\mathcal G}
\newcommand{\cL}{\mathcal L}
\newcommand{\cQ}{\mathcal Q}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{Global selection and switching times for semilinear heat control with several steady optima}
\author{Haibo Lu\\ \normalsize Shanghai Institute of Technology}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Which steady optimum attracts a long-horizon minimizer when several have equal cost?
We study Dirichlet heat flow with monotone absorption, internal control, exterior observation and a free terminal state.
We express the first two terms of the minimum cost through periodic operation and directed transition costs.
For finitely many steady optima we characterize uniform exponential attraction to one steady optimum per minimizer.
Under additional hypotheses including isolated simple real leading modes and nonvanishing interactions, we derive switching times and the accuracy needed to recover them.
With nondegenerate limiting trajectories we compute the small eigenvalues of the second variation.
On concentric balls in dimensions one to three we construct a fixed target for which the eventually unique minimizer starting at one steady optimum switches to another.
A cubic example admits cheaper periodic operation despite strict frequency tests at both optima.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose that a steady tracking problem has several global minima. If a long-horizon minimizer satisfies an exponential turnpike estimate, which steady pair attracts it? Pighin poses this conditional question for a prescribed bounded initial state in \cite[\S5.2, pp.~2148--2149]{PighinJ}. We first ask whether such a pair exists, even when the initial state is itself a steady optimum. We construct problems with two steady optima. Starting at the first, every sufficiently long optimal trajectory spends a positive fraction of the horizon near each of them, in that order. The terminal state is free. The time of the transition is selected by a cost difference exponentially small in the horizon.

Let \(\Omega=B(0,R)\subset\R^n\), \(1\le n\le3\), \(\omega=B(0,r)\), \(0<r<R\), and \(D=\Omega\setminus\omega\). Put \(H=L^2(\Omega)\), \(U=L^2(\omega)\). Write \(B:U\to H\) for extension by zero and \(C:H\to L^2(D)\) for restriction. For a bounded target, the problem in \cite[(5.1)--(5.4)]{PighinJ} takes the form
\begin{align}
 V_T(x)&=\min_{u\in L^2(0,T;U)}J_T(x,u),&
 J_T(x,u)&=\int_0^T\ell(y(t),u(t))\,\de t,\label{eq:cost}\\
 \ell(y,u)&=\tfrac12\norm{u}^2+\tfrac\beta2\norm{Cy-z}^2,&
 y_t-\Delta y+f(y)&=Bu,\qquad y(0)=x,\quad y|_{\partial\Omega}=0 .
 \label{eq:heat}
\end{align}
Here \(\beta>0\), \(f\in C^3(\R)\) is nondecreasing, \(f(0)=0\), \(z\in L^\infty(D)\) is fixed, and \(x\in L^\infty(\Omega)\) unless indicated otherwise. There is no terminal cost. Let \(m\) be the minimum of \(\ell\) over all steady solutions, \(S\) the set of minimizing pairs and \(S_y\) their states. We call \(a\in S_y\) a well, and write \(u_a\) for its uniquely determined input.

The steady formulation \cite[(1.6)--(1.7)]{PighinJ} allows \(z\in L^2(D)\). The multiplicity theorem \cite[Theorem 1.2]{PighinJ} assumes a strictly increasing reaction of class \(C^1(\R)\cap C^2(\R\setminus\{0\})\) with \(f(0)=0\) and \(f''(s)\ne0\) for \(s\ne0\). It supplies a bounded target with \emph{at least} two global minima. The cardinality, isolation and second variations of all minima are separate issues. Our examples satisfy both sets of reaction hypotheses. We prove the number of global minima for the targets used here.

\subsection{The global tests}

There are two different time scales in the comparison of a periodic control with steady operation. Let \(\rho\) be the infimum of the means of \(\ell\) over inputs in \(L^2(0,P;U)\) repeated periodically, of arbitrary period \(P>0\), evaluated on their periodic responses. These responses are unique by contraction. The constant inputs give \(\rho\le m\). The \emph{total} excess on a period is the integral of \(\ell-\rho\). The \emph{critical set} \(\A\) consists of all limits in \(H\) of states at arbitrary phases of periodic responses with \(P\ge1\) and total excess tending to zero. For \(x,b\in H\) define
\begin{equation}\label{eq:costs}
 \begin{split}
 d(x,b)&=\lim_{\eta\downarrow0}\inf\{J_t(x,u)-\rho t:
                t\ge0,\ \norm{y(t;x,u)-b}<\eta\},\\
 e(b)&=\inf_{t\ge0}\big(V_t(b)-\rho t\big).
 \end{split}
\end{equation}
Time zero is allowed, and the empty infimum is \(+\infty\). The distinction between the two endpoints in \(d\) matters. We prescribe the start and allow approximate arrival. The cost \(e\) optimizes the free exit, including its duration.

Our first result gives the value and distinguishes a possible accumulation of time from a single transit. In this statement and below the error is the total \(J_T-V_T\).

\begin{theorem}\label{th:value}
The set \(\A\) is nonempty and compact. For \(x\in H\),
\begin{equation}\label{eq:expansion}
 V_T(x)=\rho T+W(x)+o(1),\qquad
 W(x)=\min_{a\in\A}\{d(x,a)+e(a)\},\qquad W|_{\A}=e|_{\A}.
\end{equation}
Convergence is uniform on bounded balls of \(H\), and \(W\) is Lipschitz on each such ball. Fix \(x\in H\), \(\delta\ge0\), and set
\[
 I_\delta(x)=\{a\in\A:d(x,a)+e(a)\le W(x)+\delta\},\qquad I(x)=I_0(x).
\]
For a closed \(K\subset H\), the inclusion \(I_\delta(x)\subset K\) is equivalent to the following property. On every sequence of paths from \(x\) with \(T\to\infty\) and \(\limsup (J_T-V_T)\le\delta\), the time spent outside each fixed open metric tube about \(K\) is bounded along that sequence.
If \(\rho<m\), for each bounded initial ball and fixed upper bound on the error, a common positive fraction of every sufficiently long subinterval is spent at a fixed positive distance from \(S_y\).
\end{theorem}

We call \(d(x,a)+e(a)\) the score of \(a\in\A\) and \(I(x)\) the active set at \(x\). To formulate the test for exact minimizers, put
\begin{equation}\label{eq:test}
 \begin{gathered}
 A_a=-\Delta+f'(a),\qquad A_a p_a=\beta C^*(Ca-z),\qquad
 M_a=\beta \Dobs-f''(a)p_a,\\
 K_a(\nu)=(A_a+\ii\nu)^{-1}B,\qquad
 Q_a(\nu)=I+K_a(\nu)^* M_a K_a(\nu)\qquad(\nu\in\R).
 \end{gathered}
\end{equation}
The last term in \(M_a\) is multiplication. We use the Dirichlet realization of \(A_a\). The \emph{strict frequency test} at \(a\) is \(Q_a(\nu)\ge c I\) on the complexified input space for some \(c>0\) and all \(\nu\in\R\). At frequency zero this is coercivity of the reduced steady Hessian. In the next theorem the well may depend on \(x\), \(T\) and the chosen minimizer, but is fixed for its entire trajectory. The constants must work throughout the initial ball and over all horizons and minimizers. Here \(p\) is the Dirichlet adjoint solving \(-p_t-\Delta p+f'(y)p=\beta C^*(Cy-z)\), \(p(T)=0\). We use the representative \(u=-B^*p\), continuous in time.

\begin{theorem}\label{th:uniform}
Suppose \(S\) is finite. Consider the following property. For every \(R_0<\infty\) there exist \(K,\mu>0\) such that for every \(T>0\), every \(\snorm x\le R_0\) and every global minimizer there is \emph{one} \(a\in S_y\) satisfying
\begin{equation}\label{eq:one}
 \snorm{y(t)-a}+\snorm{u(t)-u_a}+\snorm{p(t)-p_a}
   \le K(\ee^{-\mu t}+\ee^{-\mu(T-t)}),\qquad 0\le t\le T .
\end{equation}
This property is equivalent to the conjunction of the following tests.
\begin{enumerate}
 \item \(\rho=m\) and \(\A=S_y\).
 \item \(d(a,b)+e(b)>e(a)\) for all distinct \(a,b\in S_y\).
 \item The strict frequency test holds at every \(a\in S_y\).
\end{enumerate}
The same equivalence holds with just \(\dist_H(y(t),S_y)\) on the left of \eqref{eq:one}. For uniform convergence of this distance to zero as \(\min(t,T-t)\to\infty\), tests \textup{(i)} and \textup{(ii)} are necessary and sufficient.
\end{theorem}

Tests \textup{(i)} and \textup{(iii)} together characterize a quadratic estimate towards the set. By Theorem~\ref{th:dissipation} they are equivalent to
\[
 \int_0^T\dist_{H\times U}((y(t),u(t)),S)^2\,\de t
       \le K\big(1+\norm x^2+J_T(x,u)-V_T(x)\big)
\]
for every initial state in \(H\), every horizon and every admissible input. This estimate allows an interior transition. Test \textup{(ii)} excludes it for exact optimizers.

The first two tests involve arbitrary durations. Agreement with steady operation on a finite list of periods alone does not establish them. The quantifier over bounded initial balls is essential to the converse. For one fixed bounded \(x\), a unique minimizer in \eqref{eq:expansion} already selects the corresponding steady optimum in the interior (Propositions~\ref{prop:Z} and \ref{prop:order}). If its frequency test is strict we obtain \eqref{eq:one} by Corollary~\ref{cor:single}.
\subsection{Which transitions are used?}

For a finite \(I(x)\), every member is a steady optimum. A transition from \(a\) to a different \(b\) can occur far from the ends only if
\begin{equation}\label{eq:arrow}
                       d(a,b)+e(b)=e(a).
\end{equation}
These equalities give an acyclic order. Its chains have a direct interpretation for paths of vanishing total error. For exact minimizers there is a further comparison.

Fix \(x\) with \(I(x)\) finite and take global minimizers with \(T\to\infty\). After extraction, the trajectory consists of an approach from \(x\), a finite sequence of transitions and a free exit, separated by diverging intervals near individual wells (Theorem~\ref{th:profiles}). We compare these lists using the asymptotic costs of joining their limiting trajectories. At each well the relevant linearization, in state and \emph{negative} adjoint deviations, is
\begin{equation}\label{eq:H}
                 \Hy_a=\begin{pmatrix}-A_a&\Dact\\ M_a&A_a\end{pmatrix}.
\end{equation}
Suppose the nearest spectrum to the imaginary axis consists of two simple real eigenvalues \(\pm\lambda_a\), \(\lambda_a>0\). When both adjacent trajectories have nonzero coefficients in these modes, a residence of length \(L\) contributes \(c\ee^{-\lambda_a L}\) to the leading correction to \(\rho T+W(x)\). With a nonzero departing coefficient, starting exactly at the well replaces \(\lambda_a\) by \(2\lambda_a\). The doubled exponent also occurs for certain nonconstant approaches with zero slow coefficient. In that case we solve an equation linearized along the entire approach.

For the comparison of costs and the resulting time allocation we assume strict frequency tests and simple real leading pairs at the active wells. We also require nonvanishing interactions. In the case of a nonconstant fast approach this involves a further spectral separation and a condition on the linearized equation along the approach (Assumption~\ref{ass:tails} and the condition after \eqref{eq:alpha}). Under the hypotheses of Theorem~\ref{th:selection}, each contribution \(c_j\ee^{-\alpha_j L_j}\) for a switching trajectory has \(c_j>0\). When all competing coefficients are positive, exact minimization favors the largest
\[
                   \nu=\left(\sum_j\alpha_j^{-1}\right)^{-1}
\]
and the residence fractions are \(\nu/\alpha_j\). The theorem also compares coefficients at equal \(\nu\) and gives the bounded time offsets. A negative coefficient can occur for residence at a single well. Among such alternatives the smallest exponent wins. These conclusions compare the costs of feasible paths with the costs of arbitrary global minimizers. No isolation or prescribed number of the limiting connections is needed.

For square-integrable controls with vanishing total error, the same comparison gives a lower bound at their limiting profiles, sharp at the scale of the sum of the exponentials (Theorem~\ref{th:price}). For instance, suppose the itinerary is unique up to translation and contains a transition. If the permitted total error \(\epsilon_T\to0\) has rate \(\gamma=\lim(-\log\epsilon_T)/T<\nu\), the possible fractions \(f_j\) are exactly those with \(\sum f_j=1\) and \(f_j\ge\gamma/\alpha_j\). For \(\gamma\ge\nu\) the fractions are fixed (Corollary~\ref{cor:budget}). Convergence to an optimal control in the unnormalized space-time \(L^2\) norm for every input within budget holds exactly when the budget is \(o(\ee^{-\nu T})\) (Corollary~\ref{cor:norm}).

A further question concerns infinitesimal displacements of the crossing times. Suppose the bounded solutions of the linearized equations along each limiting crossing are just its time translations to first order, and the two endpoint profiles have no bounded variations satisfying the homogeneous endpoint condition. Theorem~\ref{th:curvature} gives one small eigenvalue of the full input second variation for each crossing. After division by the common magnitude \(\kappa\ee^{-\nu T}\) of the marginal costs of time, they converge to the eigenvalues of a weighted tridiagonal matrix determined by the exponents and the crossing controls. Here \(\kappa=\prod_j(\alpha_jc_j)^{\nu/\alpha_j}\). If a single collection of such profiles wins up to translation, the finite-horizon global minimizer is eventually unique.

The following example puts both the global tests and the time allocation into the geometry of \eqref{eq:heat}. The target is chosen once before the horizon varies.

\begin{theorem}\label{th:application}
Fix any allowed \(n,r,R\), any \(K_0>0\) and any nonzero \(0\le N\in C_c^\infty(\Omega\setminus\overline\omega)\). Set
\begin{equation}\label{eq:family}
 f(s)=s+\eps(\sqrt{1+s^2}-1),\qquad
 z=-\frac{\Lambda}{\beta\eps}(-\Delta+1)N\big|_D .
\end{equation}
For all sufficiently small \(\eps>0\) and then all sufficiently small \(\beta>0\), there is a \(\Lambda=\Lambda(\eps,\beta)>0\) with the following properties.
\begin{enumerate}
 \item There are exactly two wells \(a<0\) and \(0\), with \(\snorm a<K_0\). Both have strict frequency tests and simple nearest spectrum as above. We have \(\rho=m\), \(\A=\{a,0\}\), and \eqref{eq:arrow} holds precisely in the direction \(a\to0\).
 \item For every fixed \(\snorm x\le K_0\), the global minimizer is unique for all sufficiently large horizons. We have
 \[
              W(x)=d(x,0)+W(0)\le d(x,a)+W(a).
 \]
 Strict inequality is equivalent to the existence of an admissible trajectory on \([0,\infty)\) from \(x\) with
 \begin{equation}\label{eq:attain}
           y(t)\longrightarrow0\ \text{in }H,\qquad
           J_t(x,u)-mt\longrightarrow d(x,0).
 \end{equation}
 In this strict case every global minimizer satisfies \eqref{eq:one} at zero. At equality every sufficiently long global minimizer switches from \(a\) to zero. It satisfies \eqref{eq:one} on the two successive intervals with their respective endpoints and wells. The constants may depend on \(x\), and the time \(s_T\) separating the intervals satisfies
 \begin{equation}\label{eq:share}
 s_T=\frac{\lambda_0}{\lambda_0+\iota\lambda_a}T+O(1),\qquad \iota\in\{1,2\}.
 \end{equation}
 Corollary~\ref{cor:application} locates both regimes and the exceptional exponent \(\iota=2\) by two Lipschitz graphs over the mean-zero initial data.
 \item The datum \(x=0\) satisfies \eqref{eq:attain}. The datum \(x=a\) forces switching with \(\iota=2\). For this datum the first fraction tends to \(1/3\) as the construction parameters tend to zero.
\end{enumerate}
\end{theorem}

Only the lower graph separates the two regimes. For each fixed \(x\) in the prescribed ball with mean at or below this graph, every sufficiently long minimizer switches from \(a\) to zero. At equality the exponent for the first residence doubles from \(\lambda_a\) to \(2\lambda_a\), so \(\iota=2\) in \eqref{eq:share}. Above the lower graph there is just one residence, at zero. Its exponent doubles from \(\lambda_0\) to \(2\lambda_0\) on the upper graph.

A different obstruction occurs when periodic operation improves on every steady pair.

\begin{theorem}\label{th:failure}
Let \(n=1\), \(f(s)=s^3\), \(R>0\), and \(\beta>0\). For every sufficiently small \(r>0\) there exists an even \(z\in C_c^\infty(\Omega\setminus\overline\omega)\) with exactly two wells, both satisfying the strict frequency test, and \(\rho<m\).
\end{theorem}

\subsection{Relation with earlier work}

Pighin proposes an exponential estimate for arbitrary bounded initial data and targets, allowing local control \cite[preprint v3, Conjecture 4.1, (60)]{PighinH}. Take the observation region \(\Omega\setminus\overline\omega\), equal to \(D\) up to a null set. For fixed \(x,z\) the conjecture asks for a steady optimum \((a,u_a)\) for each minimizer such that, for \(0\le t\le T\),
\[
 \snorm{y(t)-a}+\snorm{u(t)-u_a}\le K\big(\ee^{-\mu t}+\ee^{-\mu(T-t)}\big),
\]
with \(K,\mu>0\) independent of \(T\). Even allowing a new choice at each horizon and for each minimizer, the state estimate alone would give
\[
 \dist_H(y(t),S_y)\le |\Omega|^{1/2} K\big(\ee^{-\mu t}+\ee^{-\mu(T-t)}\big).
\]
By continuity in \(H\) this consequence holds at every time even if the estimate is imposed only almost everywhere.

Both constructions contradict the preprint conjecture. In Theorem~\ref{th:application} take \(x=a\). By \eqref{eq:share}, \(s_T/T\to\lambda_0/(\lambda_0+2\lambda_a)\in(0,1)\). The estimates on the two intervals give
\[
             y(s_T/2)\to a,\qquad y((T+s_T)/2)\to0\quad\text{in }H .
\]
At some time \(t_T\) between these midpoints, \(\norm{y(t_T)-a}=\norm a/2\). Hence \(\dist_H(y(t_T),\{a,0\})=\norm a/2\), whereas both distances in time to the ends grow at least linearly in \(T\). In Theorem~\ref{th:failure} take \(x=0\). Since \(\rho<m\), Theorem~\ref{th:value} gives a fixed positive fraction of the middle third of every sufficiently long horizon at a fixed positive distance from \(S_y\).

The selection question in \cite[\S5.2]{PighinJ} presupposes a turnpike. For instance, with the same target as in Theorem~\ref{th:application} but \(x=0\), the selected well is zero. The two counterexamples concern specific targets. Pighin's positive results \cite[preprint v3, Theorems 0.1 and 0.4]{PighinH} give exponential attraction for small targets and convergence of the averaged minimum to \(m\) for arbitrary bounded targets under full actuation. With partial actuation the instantaneous elliptic residual need not vanish on \(D\), a fact used in Section~\ref{sec:failure}.

Rapaport and Cartigny \cite[Fig.~4 and accompanying example]{RC} compare two approach values in a scalar discounted infinite-horizon problem. At the threshold either turnpike can be approached optimally at maximum speed. In Corollary~\ref{cor:application} the two scores agree throughout the region at and below the lower graph. At such a tie every sufficiently long minimizer has a long residence near \(a\) followed by one near zero.

Geshkovski and Zuazua \cite[\S15]{GZ} ask about selection and exponential distance to a set. They suggest the largest Hamiltonian spectral abscissa as a possible selection rule in the numerical boundary example of their Figure~9.9. Our rates \(\lambda_a\) measure the distance of the nearest spectrum to the imaginary axis. A ranking of individual steady spectra cannot describe Theorem~\ref{th:application}. Both the initial state and the free exit matter, and a single winning well need not exist. We leave the particular boundary example aside. Trélat and Zuazua \cite[\S3.4.2]{TZsurvey} also discuss several steady optima, endpoint dependence and cheaper recurrent behavior. Sakamoto and Zuazua \cite[Theorem 4 and \S5.1]{SZ} use stable and unstable manifolds for a local nonlinear turnpike and discuss paths near two steady optima in a finite-dimensional example. Zaslavski \cite{Zas} studies multiple turnpikes for linear dynamics with nonconvex costs.

Tr\'elat and Zhang \cite{TZhang} study integral and measure turnpikes for evolution equations. For connections with dissipativity, including converses, see \cite{FKJB} in continuous time and \cite{GM} in discrete time. Here the dissipation inequality towards a finite set is itself characterized by periodic returns and local quadratic forms. The discrete-time formulation of Gr\"une, Kellett and Weller \cite[\S4]{GKW} bounds the number of visits outside a neighborhood of an optimum on initial intervals, with a tolerance that may depend on the interval. Here we ask which transitions a total error budget permits and at which times.

Gilbert \cite[Example 5.5, pp.~735--736]{Gilbert} already gives two global steady minima and cheaper periodic operation. In his example
\[
       \dot x_1=x_2,\qquad \dot x_2=-x_1-x_2+u,\qquad
       \ell_G=(x_1^2-1)^2-x_2^2 .
\]
The minimum steady cost is zero at \((\pm1,0)\). To see the improvement directly, take \(\xi=h\cos(3t)\), \(x_1=1+\xi\), \(u=1+\xi+\dot\xi+\ddot\xi\), of allowed period \(2\pi/3\). Averaging \(4\xi^2+4\xi^3+\xi^4-\dot\xi^2\) gives \(-5h^2/2+3h^4/8<0\) for small nonzero \(h\). Thus a quadratic test detects the improvement. For earlier sinusoidal tests see the discussion of Test T2 in \cite[\S6, p.~738]{Gilbert}.

Bernstein and Gilbert \cite[\S VII, second example, p.~678, (7.2)--(7.6)]{BG} give a scalar system \(\dot x=-x+u\) with running cost \(2ux-x^2-(u-x)_+^3\), where \(w_+=\max\{w,0\}\). At the unique steady minimum \(x=u=0\) the quadratic multiplier \(2/(1+\nu^2)\) is positive but tends to zero as the frequency \(\nu\) increases. For \(u=h\sin(t/h)\), \(0<h\le1/(2\pi)\), the periodic state has amplitude \(h^2/\sqrt{1+h^2}\) and \(u-x\) has amplitude \(h/\sqrt{1+h^2}\). Since \(2ux-x^2=x^2+(x^2)'\), the quadratic part has mean \(O(h^4)\) as \(h\downarrow0\), while the subtracted cube has mean of order \(h^3\). Thus arbitrarily small periodic inputs improve the cost.

In Theorem~\ref{th:failure} the tracking cost is quadratic and both global steady minima have a strict gap uniform over all real frequencies. The limiting observation in \eqref{eq:signal} uses the mean cube of the time derivative of a boundary slope. Its first two variations vanish about every constant slope. We preserve the gaps for a smooth target and a distributed input on a ball of positive radius while lowering the mean cost by a periodic perturbation of finite amplitude. Lemma~\ref{lem:harmonic} derives the harmonic test for \eqref{eq:heat}. In Section~\ref{sec:converse}.3 we also deduce a strict gap from a uniform estimate on the state alone along exact optimizers.

A\v{s}kovi\'c, Tr\'elat and Zidani \cite[published Theorem 5.1]{ATZ} obtain a two-term value expansion for finite-dimensional nonlinear problems with prescribed endpoints. The correction is the sum of forward and backward costs under assumptions A1--A6, including strict dissipativity (A4). Their linear-quadratic result \cite[\S4, Theorem 2, (34)]{ATZL} already treats a free terminal state, with a forward cost and an additive constant. In \eqref{eq:expansion} the rate can be below \(m\), and the constant term requires minimization over critical states with their individual exit costs.

The return construction and the determination of \(W\) by its values on \(\A\) have antecedents in autonomous weak KAM theory \cite{Fathi,DFIZ}. For a graph theorem with constrained velocities see \cite[Corollary 5.1]{CM}. In our setting the heat flow contracts differences but need not steer exactly to a prescribed state. We obtain full convergence by stretching the control in time and using compactness at a positive-time cut. Recovering the full adjoint from a minimizing past requires observation only on the internal ball.

Exponential costs for displacing a scalar interface with prescribed ends are already explicit in Bertini, Brassesco and Buttà \cite[Theorems 2.1 and 2.2]{BBB}. Fusco \cite[Theorems 1.1 and 2.5]{Fusco} obtains inverse-rate time fractions and exponential interactions for periodic motions near a cycle of connections. Our comparison allows different ordered lists, a prescribed initial state and an optimized free exit. The signs for a list with a transition follow by joining just two adjacent profiles. The lower bound for an exact optimum requires the converse operation, separating a continuous trajectory without resetting its state.

Finite interaction matrices also appear in the spectral stability of multi-pulses. Parker, Kevrekidis and Sandstede \cite[Theorem 2]{PKS} reduce a lattice spectral problem to a finite determinant. Parker and Sandstede \cite[Theorem 5.3]{PS} treat periodic multi-pulses in Hamiltonian PDEs. In Theorem~\ref{th:curvature} the spectral problem is for the second variation in the input space of a finite-time minimizer. A prescribed state and a free endpoint fix the two ends of the matrix, and global time allocation determines its common exponential scale. For the two-well problem we also use a local reduction of bounded motions, a method with precedents in spatial dynamics \cite{Mielke}.

\paragraph{Organization.}
Sections~\ref{sec:value}--\ref{sec:transitions} prove Theorem~\ref{th:value}. Sections~\ref{sec:profiles}--\ref{sec:converse} identify the interior trajectories and characterize uniform exponential estimates and quadratic dissipation in Theorems~\ref{th:uniform} and \ref{th:dissipation}. Sections~\ref{sec:selection}--\ref{sec:reflection} compare the costs of distinct choices and compute the correction at a fast approach. Section~\ref{sec:tolerance} extends the comparison to approximate controls. Section~\ref{sec:curvature} relates timing, uniqueness and the second variation. Sections~\ref{sec:wells}--\ref{sec:tails} construct and analyze \eqref{eq:family}. Section~\ref{sec:failure} proves Theorem~\ref{th:failure}.

\paragraph{Conventions and notation.}
All spaces are real except in spectral calculations. Norms without subscripts are spatial \(L^2\) norms, or the associated product norms. We use the sum of spatial sup norms for tuples with subscript \(\infty\). For measurable functions we take essential suprema. The Dirichlet Laplacian has domain \(\Op\), and \(\lambda_D>0\) denotes the first eigenvalue of \(-\Delta\). In estimates \(c,K\) denote positive constants that may change from line to line. A time is interior along a sequence if its distances to both temporal endpoints diverge. All minima and minimizers refer to global ones unless qualified.

\section{The periodic mean and convergence of the value}\label{sec:value}

We first prove the expansion in \eqref{eq:expansion} with an as yet unidentified \(W\). The key estimate concerns intervals of fixed length in the middle of an arbitrarily long trajectory. A bound on the total cost divided by the horizon would give no such control.

\subsection{Contraction and compactness}

Let \(S_D(t)=\exp(t\Delta)\) with zero Dirichlet boundary condition on \(\Omega\). For two sets of data, the differences of the corresponding solutions satisfy
\begin{equation}\label{eq:comparison}
 |y_1(t)-y_2(t)|\le S_D(t-s)|y_1(s)-y_2(s)|
       +\int_s^t S_D(t-v)|B(u_1-u_2)(v)|\,\de v .
\end{equation}
Indeed the right side bounds both signs by the positive-part energy inequality and monotonicity of \(f\). In \(H\) the same estimate holds with the semigroup replaced by \(\ee^{-\lambda_D t}\) at the respective lags. We also use
\begin{equation}\label{eq:smooth}
 \norm{S_D(t)}_{2\to\infty}\le K(1+t^{-n/4})\ee^{-\lambda_D t/2}.
\end{equation}
This follows by domination by the free Gaussian and \(H\)-decay, each on half the interval. Both bounds hold with an additional nonnegative bounded potential, by comparison. In particular the kernel bound in \eqref{eq:smooth} is integrable in time.

For bounded inputs and data the heat majorant in \eqref{eq:comparison} against zero allows truncation of \(f\) outside a bounded range. The integral equation for the resulting Lipschitz reaction gives a unique solution by iteration. Approximation and \eqref{eq:comparison} then define \(y\in C([0,T];H)\) for every \(x\in H\), \(u\in L^2(0,T;U)\). The map over a period \(P\) is a contraction of factor \(\ee^{-\lambda_D P}\), giving the periodic response.

For clarity, put \(F(s)=\int_0^s f(v)\,\de v\) and
\(\E(y)=\norm{\nabla y}^2/2+\int_\Omega F(y)\).
We have \(0\le F(s)\le sf(s)\). Testing by \(y\) and \(y_t\) gives
\begin{align}
 \tfrac12(\norm y^2)' +\norm{\nabla y}^2+\ip{f(y)}y&=\ip{Bu}y,\label{eq:en1}\\
 \tfrac12\norm{y_t}^2+\E(y)'&\le\tfrac12\norm u^2,\label{eq:en2}\\
 \norm{y(t)}^2&\le \ee^{-\lambda_D(t-s)}\norm{y(s)}^2+
 \lambda_D^{-1}\int_s^t\ee^{-\lambda_D(t-v)}\norm{u(v)}^2\,\de v .\label{eq:statebound}
\end{align}
To justify these estimates, first take smooth bounded data with zero initial trace on the boundary. With bounded reaction the linear equation gives \(y_t,\Delta y\in L^2(0,T;H)\) by expansion in Dirichlet eigenfunctions, so the chain rule applies. For approximation of rough data use \eqref{eq:en1} to bound the integral of \(\E\) near zero. Beginning \eqref{eq:en2} at a time of controlled energy gives an \(L^\infty(\V)\) bound and an \(L^2(H)\) bound for \(y_t\) away from zero. Moreover
\[
 \norm{\Delta y}^2+\norm{f(y)}^2\le\norm{-\Delta y+f(y)}^2
                                 =\norm{Bu-y_t}^2
\]
by integration by parts. Weak compactness and almost everywhere convergence identify the reaction and the equation on every interval away from zero. Contraction from positive times and continuity at zero give uniqueness. The same tests apply on positive-time intervals. For the potential chain rule take primitives of \(f\) clipped at heights \(\pm j\). Their derivatives along the solution converge in time \(L^1\) after spatial integration by \(f(y),y_t\in L^2\), and the primitives increase to \(F\). Starting at one time of finite energy justifies passage to the limit. In \eqref{eq:en1} we can let the initial time decrease to zero by continuity in \(H\), integrability of the right side and nonnegativity of the two dissipation terms. This reasoning requires no polynomial bound on \(f\).

On a fixed interval and for fixed \(x\), weakly converging inputs give strongly converging states in \(C([0,T];H)\). Indeed the preceding bounds give compact spatial range and a common \(1/2\)-Hölder modulus away from zero. At zero compare to the uncontrolled path in \eqref{eq:comparison}, with error at most \(\sqrt t\,\norm u_{L^2(0,T;U)}\). Any limit solves the equation with the weak limit input. The direct method now proves existence of finite-horizon minimizers. For a steady input one first solves the elliptic equation with \(f\) clipped at heights \(\pm j\), by minimizing the corresponding convex energy minus \(\ip{Bu}y\). The elliptic version of the same integration by parts gives uniform \(H^2\) and reaction bounds for bounded input sets. Passing to the limit gives a unique steady state and weak-to-strong compactness into \(H\). Thus the steady minimum exists and \(S_y\) is compact. The equation and injectivity of \(B\) determine the steady input from the state.

\subsection{Bounds independent of the horizon}

Pighin \cite[preprint v3, Lemma 1.1, (14)]{PighinH} proves a horizon-independent bound for both components of every exact optimum. For \(\snorm x,\snorm z\le R_0\), including large targets, it reads
\[
 \norm{u}_{L^\infty((0,T)\times\omega)}
 +\norm{y}_{L^\infty((0,T)\times\Omega)}
 \le K_{R_0}(\snorm x+\snorm z).
\]
The proof in \cite[preprint v3, Appendix C]{PighinH} uses controllability. For existence and boundedness results for finite-horizon semilinear tracking, including boundedness of local minimizers, see also Casas and Wachsmuth \cite[Theorems 2.5 and 2.8]{CW}.

Here we fix \(z\) and allow initial data in bounded balls of \(H\). By deleting the input on an interval and averaging over its endpoints, we bound the local input energy for arbitrary inputs in terms of the total error. This controls nearly closed arcs even when the input has narrow peaks. For exact minimizers a comparison in both signs then gives a uniform input bound and a state bound after smoothing.

\begin{lemma}\label{lem:bounds}
Let \(\Delta_T=J_T(x,u)-V_T(x)\). With a constant independent of \(x,u,T\),
\begin{equation}\label{eq:local}
 \sup_{0\le t\le T}\norm{y(t)}^2+
 \sup_{\substack{I\subset[0,T]\ {\rm interval}\\ |I|\le1}}\int_I\norm u^2\,\de t
 \le K(1+\norm x^2+\Delta_T).
\end{equation}
All exact minimizing inputs are bounded in space and time uniformly on bounded initial \(H\)-balls. Their states are bounded in spatial sup norm after one unit of time, and from the start for a bounded initial \(L^\infty\)-ball.
\end{lemma}

\begin{proof}
Write \(g(v)=\norm{u(v)}^2\) and \(k(t)=\int_0^T\ee^{-\lambda_D|v-t|}g(v)\,\de v\). Remove the input on \([a,b]\) and use the original input thereafter. The new cost on this interval is at most \(K(b-a+\norm{y(a)}^2)\), while the old cost is at least \(\tfrac12\int_a^b g\). At \(b\) the state changes by at most \(\norm{y(a)}+\norm{y(b)}\). If \(b<T\), contraction and expansion of the observation square bound the increase of cost on the remaining interval by
\[
 K\left(1+\norm{y(a)}^2+\norm{y(b)}^2+
              \int_b^T\ee^{-\lambda_D(t-b)}\norm{y(t)}^2\,\de t\right).
\]
If \(b=T\) this increase is zero. Use \eqref{eq:statebound} and change the order of integration. The kernel for input time \(v\) in the last integral is bounded by \(K\ee^{-\lambda_D|b-v|}\), since the \(t\)-integral begins at \(\max(b,v)\). Comparing with the infimum gives
\begin{equation}\label{eq:delete}
 \int_a^b g\le K\big(1+\norm x^2+\Delta_T+b-a+
                         \ind_{a>0}k(a)+\ind_{b<T}k(b)\big).
\end{equation}
In particular there is no charge at a temporal boundary.

For \(L\ge1\) denote by \(G_L\) the largest integral of \(g\) over an interval of length at most \(L\). Given such an interval \([c,d]\), average \eqref{eq:delete} independently over \(a\in[c-L,c]\) and \(b\in[d,d+L]\). If one of these intervals extends beyond the horizon, use that temporal boundary instead. On any length-\(L\) interval the integral of \(k\) is at most \(2G_L/\lambda_D\), by extending \(g\) by zero and integrating translates. Hence
\[
 G_L\le K(1+\norm x^2+\Delta_T+3L)+K'G_L/L .
\]
Fix \(L>2K'+1\) and apply \eqref{eq:statebound} again.

For an exact minimizer compare the costs at \(u\pm h v\) with \(h>0\), \(v\in L^2(0,T;U)\). Equation \eqref{eq:comparison} bounds the absolute state change by \(h\) times the heat response to \(B|v|\). The squared change has time integral \(O(h^2)\) for fixed \(v\). The two signs and duality for the observation term give, as \(h\downarrow0\),
\[
 \left|\int_0^T\ip uv\,\de t\right|\le
 \int_0^T \ip{b(t)}{|v(t)|}\,\de t,\qquad
 b(t)=\beta B^*\int_t^T S_D(s-t) C^*|Cy(s)-z|\,\de s .
\]
Thus \(|u|\le b\) almost everywhere. Apply \eqref{eq:local} and \eqref{eq:smooth} to \(b\), then \eqref{eq:comparison} against zero to the state.
\end{proof}
Two consequences will be used repeatedly. For bounded initial norm and bounded error, the states at all times \(t\ge\sigma>0\) belong to a common compact subset of \(H\) and have a common local \(1/2\)-Hölder modulus. Apply \eqref{eq:en1}--\eqref{eq:en2} on sliding windows. Also, if a state stays bounded in \(H\) and the same input is used starting at \(x'\) instead of \(x\), then
\begin{equation}\label{eq:replay}
 |J_t(x',u)-J_t(x,u)|\le K\big(1+\sup_{v\le t}\norm{y(v;x,u)}
                                     +\norm{x'-x}\big)\norm{x'-x}.
\end{equation}
This follows from the difference of the observation squares and exponential contraction. In particular \(V_T\) is Lipschitz on bounded balls with a constant independent of \(T\).

\subsection{The slope and bounded changes of time}

Set \(g_T=V_T-\rho T\), with \(g_0=0\). First we prove a uniform estimate for its size and then a modulus with respect to the horizon.

\begin{lemma}\label{lem:time}
For \(x\in H\) and \(T\ge0\) we have \(|g_T(x)|\le K(1+\norm x^2)\). For each \(R_0,b_0<\infty\),
\begin{equation}\label{eq:timeshift}
 \sup_{\norm x\le R_0,\ |b|\le b_0}|g_{T+b}(x)-g_T(x)|\longrightarrow0
                       \qquad(T\to\infty).
\end{equation}
\end{lemma}

\begin{proof}
Take any periodic pair with mean \(c\le m+1\). Denote its state by \(Y\). Start at a uniformly distributed phase \(\tau\) and replay the input for time \(T\) from \(x\). The periodic cost has expectation \(cT\). The change on replay is bounded above by
\[
 K\left(d_\tau^2+d_\tau\int_0^T\ee^{-\lambda_D t}
                      (\norm{Y(\tau+t)}+\norm z)\,\de t\right),
             \qquad d_\tau=\norm{x-Y(\tau)}.
\]
By \eqref{eq:en1} over a period the phase mean of \(\norm Y^2\) is uniformly bounded. Cauchy--Schwarz in phase and integration in the lag bound the expected change by \(K(1+\norm x^2)\), independently of the period. Take the infimum over \(c\).

Conversely, for \(T\ge1\) repeat an optimal input with period \(T\). Its periodic initial state \(a\) satisfies
\(\norm a\le\norm{y(T;x,u)}+\ee^{-\lambda_D T}(\norm a+\norm x)\).
By Lemma~\ref{lem:bounds} it has norm at most \(K(1+\norm x)\). The periodic cost is at least \(\rho T\) and differs from the minimizing cost by at most \(K(1+\norm x^2)\) by \eqref{eq:replay}. Nonnegativity suffices for \(T<1\).

Now fix the initial ball and an exact optimum for \(T\ge5\). Leave \([0,1]\) unchanged and multiply the remaining duration by \(\sigma=1+\theta\in[1/2,3/2]\), using the original control at the corresponding old times. In the old time variable the new state satisfies
\[
 Y_t+\sigma(-\Delta Y+f(Y))=\sigma Bu,\qquad Y(1)=y(1).
\]
Both states are uniformly bounded in sup norm on this interval by Lemma~\ref{lem:bounds} and comparison. Put \(w=Y-y\), \(A(t)=-\Delta+f'(y(t))\). The equation
\[
 w_t+\sigma(-\Delta w+f(Y)-f(y))=\theta y_t
\]
gives \(\int_1^T\norm{\nabla w}^2\le K\theta^2 T\) by energy testing, since \(\int_1^T\norm{y_t}_{H^{-1}}^2\le KT\) by \eqref{eq:en1}, the equation and the uniform bounds. Solve
\[
 -p_t+A(t)p=\beta C^*(Cy-z),\qquad p(T)=0
\]
with zero Dirichlet trace. By \eqref{eq:smooth}, \(\sup_t\snorm{p(t)}\le K\). The backward energy estimate gives \(\int_1^T\norm{\nabla p}^2\le KT\).
Testing
\[
 w_t+A(t)w=\theta y_t-\theta A(t)w
              -\sigma\big(f(Y)-f(y)-f'(y)w\big)
\]
against \(p\) now gives
\[
 \int_1^T\beta\ip{Cy-z}{Cw}\,\de t
       =\theta\int_1^T\ip{y_t}p\,\de t+O(\theta^2 T).
\]
The potential is bounded on this interval. The \(A(t)w\) term uses the two gradient estimates and the remainder is bounded pointwise by \(K|w|^2\).

Including the Jacobian of the time change, for \(b=\theta(T-1)\) we obtain
\begin{equation}\label{eq:stretch}
 g_{T+b}(x)-g_T(x)\le b\,q+K b^2/(T-1),\qquad
 q=\frac{1}{T-1}\int_1^T(\ell(y,u)-\rho+\ip{y_t}p)\,\de t .
\end{equation}
The same \(q\) works for both signs of \(b\). Taking \(b=\pm\sqrt{T-1}\) and using the lower bound on the left gives \(|q|\le K/\sqrt{T-1}\). Apply \eqref{eq:stretch} with bounded \(b\) and again at \(T+b\) with increment \(-b\). This proves \eqref{eq:timeshift}.
\end{proof}

\subsection{Convergence at a positive-time cut}

The closed balls of \(H\) need not be compact. What we need is compactness of the states of minimizers at the time at which we compare their remaining costs.

\begin{prop}\label{prop:value}
There exists \(W:H\to\R\), Lipschitz on bounded balls, such that \(g_T\to W\) uniformly on those balls. For \(s>0\),
\begin{equation}\label{eq:dpp}
 W(x)=\min_{u\in L^2(0,s;U)}
          \{J_s(x,u)-\rho s+W(y(s;x,u))\}.
\end{equation}
\end{prop}

\begin{proof}
By separability, Lemma~\ref{lem:time} and the uniform Lipschitz estimates, some \(g_{T_j}\) with \(T_j\to\infty\) converge to \(W\) uniformly on compact sets. Fix a bounded initial ball. All states at cuts \(s\ge1\) along optimal paths from this ball lie in a common compact set \(K_0'\) by \eqref{eq:local} and positive-time compactness. Comparing the suffixes in both directions by dynamic programming gives
\[
 |g_{s+t}(x)-g_{s+v}(x)|\le\sup_{K_0'}|g_t-g_v|
                     \qquad(s\ge1,\ t,v\ge0).
\]
Set \(t=T_j\), \(v=T_k\) and send \(k\) to infinity for each fixed \(s\). By \eqref{eq:timeshift},
\[
 |g_{s+T_j}(x)-W(x)|\le\sup_{K_0'}|g_{T_j}-W|.
\]
The right side is independent of \(s\) and tends to zero. This gives convergence for the full continuous horizon on the initial ball.

For a fixed input on \([0,s]\), dynamic programming and convergence give the inequality \(W(x)\le J_s-\rho s+W(y(s))\). Extract a weakly converging sequence of minimizing prefixes for horizons \(s+T_j\), using \eqref{eq:local}. Strong state convergence, convergence on the ball of cut states and lower semicontinuity give equality at the limiting prefix.
\end{proof}

\section{Returns and the cost of a visit}\label{sec:transitions}

The free end fixes the additive constant of \(W\). We now express this function in terms of \eqref{eq:costs} and identify the states at which an unbounded amount of time can be spent. Define on any admissible segment
\begin{equation}\label{eq:defect}
 L_{s,t}=\int_s^t(\ell(y,u)-\rho)\,\de v,\qquad
 \mathcal R_{s,t}=L_{s,t}+W(y(t))-W(y(s)).
\end{equation}
We refer to elements of \(\A\) as critical states. A sequence of critical loops at \(a\in\A\) means periodic pairs with periods at least one, starting states converging to \(a\) and total excesses converging to zero. The defect \(\mathcal R\) is additive and nonnegative by \eqref{eq:dpp}. For bounded initial norm and bounded total error \(\Delta_T\), all defects are bounded, by \eqref{eq:local} and Lemma~\ref{lem:time}. In addition,
\begin{equation}\label{eq:prefix}
 \mathcal R_{0,t}\le \Delta_T+g_T(x)-W(x)+W(y(t))-g_{T-t}(y(t))
                  \le \Delta_T+o(1)\quad\text{as }T-t\to\infty .
\end{equation}
The first inequality uses the minimum possible suffix cost. The second is uniform by Proposition~\ref{prop:value}. With \(T-t\) bounded the last error in \eqref{eq:prefix} need not be small.

\subsection{Joining and closing}

The costs \(d\) in \eqref{eq:costs} may be negative. It will also be useful to work with the nonnegative quantity
\[
                         D_W(v,w)=d(v,w)+W(w)-W(v).
\]
Nonnegativity follows from \eqref{eq:defect} by taking the limit in the endpoint.

\begin{lemma}\label{lem:close}
The function \(d\) is jointly lower semicontinuous, satisfies the triangle inequality and has \(d(v,v)=0\). For segments of arbitrary duration from \(v_j\to v\) to \(w_j\to w\),
\begin{equation}\label{eq:lsc}
                         \liminf_j L_{0,t_j}\ge d(v,w).
\end{equation}
If \(t_j\ge1\), \(w=v\) and \(L_{0,t_j}\to0\), then \(v\in\A\). The set \(\A\) is compact. For \(a\in\A\), \(d(x,a)<\infty\) at every \(x\in H\), and \(e(a)=W(a)\).
\end{lemma}

\begin{proof}
For \eqref{eq:lsc} it suffices to consider bounded-above excess along a subsequence. By Lemma~\ref{lem:time} the errors are bounded and \eqref{eq:local} applies. Replaying from \(v\) costs \(o(1)\) in total by \eqref{eq:replay}, and the endpoint still tends to \(w\). Approximate hits and a diagonal choice give lower semicontinuity. The same argument allows us to join a fixed number of bounded-excess segments with bounded initial norms and successive mismatches \(o(1)\). All state and cost errors are \(o(1)\), independently of their lengths. This proves the triangle inequality. Time zero and nonnegativity of \(D_W\) give \(d(v,v)=0\).

For a return, repeat the input. The periodic starting point differs from \(v_j\) by at most \(\norm{w_j-v_j}/(1-\ee^{-\lambda_D t_j})\), so its excess tends to zero by \eqref{eq:replay}. The whole repeated segment is shadowed with a uniform \(o(1)\) error in state. Thus limits at any other phases of these segments are critical as well.

For periodic pairs with period at least one and excess at most one, the mean control energy is bounded. By \eqref{eq:en1} some phase has bounded norm. Starting there and using \eqref{eq:local} bounds all phases and local input energies. Applying positive-time compactness on two copies gives a common compact range after closure and a common time modulus. This proves compactness of \(\A\) by a diagonal choice. Any sequence defining \(a\) can be taken with periods tending to infinity by repeating sufficiently slowly that the repeated total excess still tends to zero. Replaying those loops from \(x\) gives bounded excess and endpoints tending to \(a\). Starting at \(a\) itself costs \(o(1)\) above \(\rho\) times the duration. Append an optimal suffix of any fixed length \(s\). Continuity of \(V_s\) and Proposition~\ref{prop:value} give \(W(a)\le g_s(a)\), while \(\inf_s g_s(a)\le W(a)\).
\end{proof}

\subsection{Time in a neighborhood and time in transit}

Fix \(x\in H\) and let \(T_j\to\infty\) with \(\limsup_j\Delta_{T_j}\le\delta<\infty\). We first prove that for every open neighborhood \(O\) of \(I_\delta(x)\),
\begin{equation}\label{eq:badtime}
             |\{t\in[0,T_j]:y_j(t)\notin O\}|=O(1).
\end{equation}
If these measures diverge on a subsequence, discard end strips of slowly diverging length. A maximal family of one-separated times in the remaining bad set covers it by intervals of length two, so the number of times tends to infinity. The vectors
\((y_j(t),\mathcal R_{0,t})\) at these times lie in a common compact set. Two of them, at \(p_j<q_j\), must be at distance tending to zero by finite covering. Extract a common limit \(a\notin O\) of their states. Additivity gives \(\mathcal R_{p_j,q_j}\to0\), hence \(L_{p_j,q_j}\to0\). By Lemma~\ref{lem:close}, \(a\in\A\), and \eqref{eq:lsc} and \eqref{eq:prefix} give \(D_W(x,a)\le\delta\), a contradiction.

Taking exact minimizers with \(\delta=0\) rules out \(I(x)=\varnothing\) by using the empty open set. The representation in \eqref{eq:expansion} follows from \(e=W\) on \(\A\) and \(D_W\ge0\). The sets \(I_\delta(x)\) are compact by lower semicontinuity. To see necessity of the inclusion in Theorem~\ref{th:value}, take \(a\in I_\delta(x)\setminus K\). Follow a segment approaching \(a\) at excess \(d(x,a)+o(1)\). Then repeat \(j\) times a period starting within \(1/j\) of \(a\), with period at least one and total excess at most \(j^{-2}\). Use one continuous replay for all repetitions. Its mismatch costs \(o(1)\) by \eqref{eq:replay}, and a positive amount of time in every copy stays away from \(K\) by the common modulus. Append an exit approaching \(e(a)\) in excess. The exit can have bounded error by Lemma~\ref{lem:time}. Lemma~\ref{lem:close} and \eqref{eq:expansion} give \(\limsup\Delta_{T_j}\le\delta\) for the joined paths.

The test for a single interior visit retains two more transitions. Define
\begin{equation}\label{eq:Zset}
 \begin{split}
 \mathcal Z_\delta(x)=\{v\in H:\ &\exists a,b\in\A,\quad
       D_W(x,a)+D_W(a,v)+D_W(v,b)\le\delta\}.
 \end{split}
\end{equation}

\begin{prop}\label{prop:Z}
The set \(\mathcal Z_\delta(x)\) consists exactly of the limits of interior states on sequences from \(x\) with \(\limsup\Delta_{T_j}\le\delta\).
\end{prop}

\begin{proof}
Given an interior visit converging to \(v\), choose cuts before and after it with both cut states at distance tending to zero from \(I_\delta(x)\), using \eqref{eq:badtime} for slowly shrinking tubes. The cuts can be interior. Extract limits \(a,b\) and apply \eqref{eq:lsc} to the three segments up to \(b\), using \eqref{eq:prefix}. Conversely approximate each of the three transitions in \eqref{eq:Zset}, insert diverging critical loops at \(a,b\), and append a free exit at \(b\). Lemma~\ref{lem:close} gives the required cost and visit. In particular the construction only needs a fixed number of junctions.
\end{proof}
\subsection{When time dependence improves the mean}

We finish Theorem~\ref{th:value} by considering a possible continuum of steady optima. In this case it would be insufficient to exclude staying near any one of them.

The map \(a\mapsto u_a\) on \(S_y\) is continuous in the indicated \(L^2\) spaces. Indeed the static compactness argument identifies any weak limit of the inputs along converging states, and equality of the steady costs gives convergence of norms. The states are then continuous in \(H^2\) by the elliptic equation and their uniform \(L^\infty\) bound. In particular \(\E\) is bounded on \(S_y\).

On any arc lying entirely in \(S_y\), \(\dot y=B(u-u_y)\), where \(u_y\) denotes the steady input at the current state. Since \(B\) is an isometry, expansion of the input square yields
\begin{equation}\label{eq:staticarc}
 L_{s,t}=(m-\rho)(t-s)+\E(y(t))-\E(y(s))+
                              \tfrac12\int_s^t\norm{\dot y}^2\,\de v .
\end{equation}
The cross term is \(\ip{-\Delta y+f(y)}{\dot y}\). The chain rule follows by spectral approximation for the gradient energy and boundedness of the states for the potential.

For bounded initial norm and bounded error, \(|L_{s,t}|\le M\) on every subinterval by \eqref{eq:defect} and \eqref{eq:local}. If \(\rho<m\), take a fixed length \(l\) with \((m-\rho)l>M+\osc_{S_y}\E\). Every length-\(l\) window after time one must spend at least a fixed positive time outside some fixed tube of \(S_y\). Otherwise there would be windows with time outside the \(1/j\)-tube less than \(1/j\). Extract a uniformly convergent state sequence and a weak input limit on that window. The limiting arc lies entirely in \(S_y\), with excess at most \(M\) by lower semicontinuity, contradicting \eqref{eq:staticarc}. Packing disjoint windows proves the last assertion of Theorem~\ref{th:value}.

\subsection{The order for a finite active set}

A transition with \(D_W(a,b)=0\) will be called tight. On \(\A\) this is equality in \eqref{eq:arrow}. We write \(a\prec b\) for a tight transition between distinct members of \(I(x)\).

\begin{prop}\label{prop:order}
If \(I(x)\) is finite, then \(\rho=m\), \(I(x)\subset S_y\), and \(\prec\) is a strict partial order. A list of distinct members of \(I(x)\) can be visited in that order, with errors in state tending to zero and visit times receding from one another and both ends on paths with \(\Delta_T\to0\), if and only if it is a chain in increasing order. More precisely, fix a nonempty increasing chain \(a_1,\ldots,a_k\) and numbers \(\theta_j\ge0\) with \(\sum_j\theta_j=1\). For every sufficiently large real \(T\) one can choose a path from \(x\) with \(\Delta_T\to0\) and successive intervals \(I_{j,T}\subset[0,T]\) with disjoint interiors such that
\[
 \begin{gathered}
 |I_{j,T}|\to\infty,\qquad |I_{j,T}|/T\to\theta_j,\qquad
 u=u_{a_j}\quad\text{a.e.\ on }I_{j,T},\\
 \max_{1\le j\le k}\ \sup_{t\in I_{j,T}}\norm{y(t)-a_j}\to0 .
 \end{gathered}
\]
\end{prop}

\begin{proof}
For \(a\in I(x)\) take critical loops based near \(a\). Every limit of any choice of phases belongs to \(\A\) by rotation and is active by \eqref{eq:lsc}, since each partial defect is at most the whole excess. By compactness all phases approach the finite set \(I(x)\), hence by connectedness they approach \(a\) uniformly. On the first unit of time the excess tends to zero by \eqref{eq:defect}. The limit state is constant and a weak input limit gives a steady cost at most \(\rho\). Thus \(a\in S_y\) and \(\rho=m\).

Transitivity for different endpoints follows from the triangle inequality. A directed cycle could be approximated by a fixed number of transitions, with a unit steady wait at the start. Their excess sums to \(o(1)\) and the endpoint mismatch tends to zero. Closing by Lemma~\ref{lem:close} would produce critical loops visiting two distinct members, contrary to the connectedness argument.

Necessity of the chain follows by cutting at the visits and using \eqref{eq:prefix} and \eqref{eq:lsc}. Conversely, for each integer \(q\ge1\) choose nominal segments approximating \(d(x,a_1)\), each \(d(a_j,a_{j+1})\) and \(e(a_k)\), with excesses within \(1/q\) of these numbers. For each arrival cost in \eqref{eq:costs}, take a tolerance below \(1/q\) for which the infimum is within \(1/(2q)\) of its limit, then approximate that infimum within \(1/(2q)\). The exit has a free endpoint. The sum of the limiting excesses is
\[
 d(x,a_1)+\sum_{j<k}d(a_j,a_{j+1})+e(a_k)
          =d(x,a_1)+e(a_1)=W(x)
\]
by tightness and activity. Let \(b_q\) be the sum of the segment durations. Choose strictly increasing thresholds \(T_q\ge q(1+b_q)\). For \(T_q\le T<T_{q+1}\) we have \(b_q/T\le1/q\). After each approximate arrival use \(u_{a_j}\) on an interval \(I_{j,T}\) of length
\[
              \sqrt T+\theta_j(T-b_q-k\sqrt T).
\]
For large \(T\) these lengths are at least \(\sqrt T\) and sum to \(T-b_q\). Even a zero limiting fraction gives a diverging sublinear interval.

We replay all inputs from the actual successive states. If such an interval starts at time \(s\) with \(y(s)=a_j+h\), then \eqref{eq:comparison} gives
\[
 \norm{y(s+t)-a_j}\le\ee^{-\lambda_D t}\norm h,\qquad 0\le t\le |I_{j,T}|.
\]
The input cost agrees with the steady one. Since \(m=\rho\), expansion of the observation square and integration give
\[
 \left|\int_{I_{j,T}}(\ell(y,u)-\rho)\,\de t\right|
 \le \frac{\beta}{\lambda_D}\norm{Ca_j-z}\norm h
           +\frac{\beta}{4\lambda_D}\norm h^2 .
\]
The nominal segments have bounded initial norms and bounded excess. By Lemma~\ref{lem:close} and \eqref{eq:replay}, each replay from a mismatch \(o(1)\) changes its cost and terminal state by \(o(1)\), uniformly in its duration. Induction over the fixed number of segments thus gives \(h=o(1)\) at each arrival and total excess \(W(x)+o(1)\). By \eqref{eq:expansion}, \(\Delta_T\to0\). The midpoints of the intervals give the required visits.
\end{proof}

One useful consequence is that if \(I(x)\) is finite and has no tight transition between distinct members, then \(\mathcal Z_0(x)=I(x)\). Indeed both witnesses in \eqref{eq:Zset} are active and must agree. Closing the tight round trip through \(v\) after a unit steady wait then gives \(v\in\A\), hence \(v\in I(x)\). This argument also applies when \(I(x)\) is a singleton.

\section{Minimizing paths and their temporal limits}\label{sec:profiles}

The transition tests describe possible visits at a prescribed error. To pass to exact minimizers we need a uniqueness property. A state reached along a history of positive duration with zero defect has a unique continuation of zero defect, even though the control reveals only a restriction of the adjoint.

\subsection{A path with zero defect}

We use the normalization of \(W\) fixed by Proposition~\ref{prop:value} on all time intervals, including those without a free endpoint.

\begin{definition}\label{def:calibrated}
A path is \emph{calibrated} if \(\mathcal R_{s,t}=0\) on every compact subinterval of its domain. A ray is a calibrated path on \([0,\infty)\). A complete path is defined on \(\R\). Boundedness of a path means boundedness of its state in \(H\).
\end{definition}

By concatenating unit arcs attaining \eqref{eq:dpp} we obtain a ray from every \(x\in H\). Additivity and nonnegativity of the defect justify the assertion on all subintervals and also allow forward extension of any calibrated segment.

\begin{lemma}\label{lem:rays}
Rays from a bounded \(H\)-ball have common bounds for the state in \(H\) and for the input in space-time sup norm. The state is bounded in sup norm from time one, or from zero on a bounded initial \(L^\infty\)-ball. On rays and on exact minimizers the equations
\begin{equation}\label{eq:adj}
 -p_t-\Delta p+f'(y)p=\beta C^*(Cy-z),\qquad
 p|_{\partial\Omega}=0,\qquad u=-B^*p
\end{equation}
hold, with boundedness in the future on rays and \(p(T)=0\) on exact minimizers. For \(x\in H\) the adjoint and control equations are understood away from time zero in both problems.
\end{lemma}

\begin{proof}
First, \(W(x)\ge-K(1+\norm x)\). Indeed for an optimum of length \(T\ge s\ge1\), \eqref{eq:delete} on \([0,s]\), with the remaining charge estimated by \eqref{eq:local} on unit pieces, gives
\[
 \int_0^s(\norm u^2+\norm y^2)\,\de t\le K(1+s+\norm x^2).
\]
We used \eqref{eq:statebound} for the state integral. At some cut in this interval the squared norm is at most \(K(1+\norm x^2/s)\). Use nonnegativity of the original prefix cost and Lemma~\ref{lem:time} at the cut to get \(g_T(x)\ge-K(1+s+\norm x^2/s)\). Take \(s=1+\norm x\) and \(T\to\infty\).

A calibrated prefix ending at \(t\) has excess \(W(x)-W(y(t))\), hence error at most \(K(1+\norm x^2+\norm{y(t)})\). Equation \eqref{eq:local} bounds \(\norm{y(t)}^2\) by a constant times this last expression. Absorption gives the asserted \(H\)-bound and uniform local input energies.

On a ray, perturb the input on a bounded time interval and keep the same input thereafter. Comparing defects up to a late time yields a cost increase bounded below by \(W(y(t))-W(\widetilde y(t))\), tending to zero by contraction. The cost difference converges absolutely on the tail. We can therefore repeat the two-sign argument of Lemma~\ref{lem:bounds} with the upper limit \(\infty\), first on compactly supported input variations. This gives the same sup bounds.

For the adjoint on a ray, integrate backwards with zero terminal data at successively later times. Comparison, \eqref{eq:smooth} and contraction of the homogeneous equation give a unique bounded limit on every interval away from zero. For bounded initial data the potential is bounded also up to time zero. To obtain the control equation take a bounded variation \(v\) of compact time support in the bounded-state region. The state change \(w\) for increment \(h v\) satisfies \(\int\norm w^2\le K h^2\int\norm v^2\) by \eqref{eq:comparison}. Pair the difference equation with \(p\). The reaction remainder has integral against \(p\) of order \(h^2\) by Taylor's formula, and the final pairing vanishes at a free end or in the limit along a ray. The cost change is \(h\int\ip{u+B^*p}v+O(h^2)\). Both signs give \eqref{eq:adj}. The same calculation for steady inputs, using the elliptic equation, gives \(u_a=-B^*p_a\) in \eqref{eq:test}.
\end{proof}

On time windows with bounded data, \eqref{eq:heat} and \eqref{eq:adj} give compactness also in space. To see this, write each heat formula in its own time direction, with all lower order terms on the right. At a distance at least \(\sigma>0\) from the starting end of that equation, split the formula at a lag \(0<\tau<\sigma\). The recent integral is \(O(\tau)\) in sup norm. The earlier term lies in a relatively compact family in \(C_0(\overline\Omega)\) by positive-time smoothing. Here \(C_0\) denotes continuous functions vanishing on the boundary. Strong continuity of the semigroup on this compact closure gives a common time modulus. The same argument applies at an end with zero data. At the initial time the state may only be bounded measurable. For fixed \(x\), uniform convergence of inputs there implies uniform convergence of the states by \eqref{eq:comparison}. In particular the optimal control has the continuous representative in Theorem~\ref{th:uniform}. For translated windows we use either fixed end data or a positive margin in the appropriate time direction.

\subsection{Recovery of the full adjoint}

We give the two uniqueness arguments needed below. The first is an internal observation argument for a homogeneous heat equation. We include a weight adapted to the concentric balls. For general background on this method and on logarithmic convexity see \cite{Yamamoto,AN}.

\begin{lemma}\label{lem:unique}
Suppose \(v\) is a continuous \(H\)-valued mild solution of \(v_t-\Delta v+qv=0\) with zero Dirichlet data on an open time interval, \(q\) bounded, and \(v\) vanishes on \(\omega\) there. Then \(v=0\). The same holds backwards in time. Also, two space-time bounded state-adjoint pairs solving \eqref{eq:heat}, \eqref{eq:adj} and agreeing at one time agree throughout their common interval of boundedness.
\end{lemma}

\begin{proof}
For the first assertion write \(\varrho=|\xi|\) for the spatial radius. On \(r/2<\varrho<R\) take
\(\varphi=\varrho^{-1}-K(t-t_0)^2\), where \(t_0\) lies in the interval. Let \(\chi\) be a compactly supported smooth time cutoff equal to one near \(t_0\). For \(w=\ee^{\tau\varphi}\chi v\) the conjugated heat operator is \(S_\tau+A_\tau\) with
\[
 S_\tau=-\Delta-\tau^2|\nabla\varphi|^2-\tau\varphi_t,\qquad
 A_\tau=\partial_t+2\tau\nabla\varphi\cdot\nabla+\tau\Delta\varphi .
\]
Using space-time integrals, integration by parts gives
\begin{align*}
 2\ip{S_\tau w}{A_\tau w}
 &=4\tau\int D^2\varphi(\nabla w,\nabla w)
   +4\tau^3\int D^2\varphi(\nabla\varphi,\nabla\varphi)w^2\\
 &\quad+\tau\int(\varphi_{tt}-\Delta^2\varphi)w^2
   -2\tau\int_{\partial}\partial_{\boldsymbol n}\varphi\,
                                  |\partial_{\boldsymbol n}w|^2 .
\end{align*}
The boundary term is nonnegative because \(w\) vanishes near the inner boundary and \(\partial_{\boldsymbol n}\varphi<0\) on the outer one. For these integrations, the heat equation gives local \(H^1_t L^2\cap L^2_t H^2\) regularity by the estimates in Section~\ref{sec:value} for bounded linear potentials. Smooth time approximation followed by Dirichlet spectral truncation on the annulus gives the identity by convergence in these norms, including convergence of the normal traces. The sign is taken after passage to the limit.

With \(h=3\varrho^{-3}\), add the inequality
\[
 \norm{S_\tau w}^2\ge 2\tau\ip{S_\tau w}{h w}-\tau^2\norm{h w}^2 .
\]
This adds \(2\tau h\) to the gradient coefficient and subtracts \(2\tau^3 h|\nabla\varphi|^2\) from the coefficient of \(w^2\), up to a loss \(K_1(\tau+\tau^2)\norm w^2\) for fixed \(K\). The radial Hessian eigenvalue is \(2\varrho^{-3}\) and the tangential ones are \(-\varrho^{-3}\). Thus the gradient coefficient is positive and the remaining cubic term is \(2\tau^3\varrho^{-3}|\nabla\varphi|^2\). Absorbing the bounded potential for large \(\tau\) yields
\[
 c\tau^3\int \ee^{2\tau\varphi}|\chi v|^2
              \le K_2\int\ee^{2\tau\varphi}|\chi'v|^2 .
\]
Choose \(K\) so that \(\max_{\supp\chi'}\varphi\), maximized over space as well, is strictly below the spatial minimum at \(t_0\). The separation persists on a smaller central time interval. Let \(\tau\to\infty\) and vary \(t_0\). Time reversal gives the backward assertion.
For the second assertion put \(Z=(\delta y,\delta p)\), \(\mathcal D_0=\operatorname{diag}(\Delta,-\Delta)\) on \(\Hi=H\times H\). Then \(Z'=\mathcal D_0 Z+F_0\) with \(\norm{F_0}\le K\norm Z\) on the common bounded range. On a component where \(\norm Z>0\), set \(N_0=\ip{\mathcal D_0 Z}Z/\norm Z^2\). Self-adjointness gives
\[
 N_0'=
 \frac{2\norm{(\mathcal D_0-N_0)Z}^2+2\ip{(\mathcal D_0-N_0)Z}{F_0}}
      {\norm Z^2}\ge-K^2/2,\qquad
 |(\log\norm Z)'-N_0|\le K .
\]
The quadratic differentiation follows by spectral projection and local \(H^1_t\Hi\cap L^2_t D(\mathcal D_0)\) regularity. From any interior point with finite \(N_0\) the first inequality bounds \(N_0\) above to its left and below to its right on bounded intervals. The second precludes \(\norm Z\to0\) at either finite end of the component, including an endpoint of continuity. The proof also applies to linear systems with the same diagonal and bounded lower order terms.
\end{proof}

If two rays share a state and input history of positive duration, their adjoint difference on that history solves a homogeneous backward equation and vanishes on \(\omega\) by \eqref{eq:adj}. Lemma~\ref{lem:unique} first identifies the entire adjoint there, then both trajectories thereafter. Any ray from the endpoint of a calibrated history can be appended to the history. Consequently there is a unique ray from every state with such a past. In particular a constant steady ray, when \(\rho=m\), is the only ray starting at its well.

\subsection{Interior limits of genuine minimizers}

Let \(\K\) denote the states at time zero on bounded complete calibrated paths. State convergence below is in \(H\) unless a stronger norm is specified.

\begin{theorem}\label{th:interior}
The set \(\K\) is compact and equals
\begin{equation}\label{eq:K}
         \{v:\exists a,b\in\A,\quad D_W(a,v)+D_W(v,b)=0\}.
\end{equation}
It contains \(\A\). Through each \(v\in\K\) there is just one such complete path with its bounded adjoint. These triples form precisely the possible limits on compact time windows about interior times of exact global minimizers with \(\sup_j\snorm{x_j}<\infty\). Every such sequence has a subsequence converging uniformly in space and time on compact windows. The realizing initial ball in the converse may depend on the path.
\end{theorem}

\begin{proof}
Take an exact sequence as stated. Compactness of the state and adjoint on translated windows gives a subsequence and a bounded complete limit. All its subarcs have zero defect by \eqref{eq:prefix} and additivity. The same argument on initial windows from a fixed bounded \(x\) gives a ray with its unique bounded adjoint. At a point with calibrated past, all exact minimizers therefore converge to that ray on every fixed initial window.

All bounded complete calibrated paths have common bounds. For each such path its mean cost on long intervals tends to \(\rho\) uniformly in the location by \eqref{eq:defect}, since \(W\) is bounded on its state range. By \eqref{eq:en1} it has arbitrarily early points with \(H\)-norm bounded by a constant independent of the path. Indeed the average of the squared state norm is bounded by a constant times the average control energy plus an initial charge divided by the length. Apply Lemma~\ref{lem:rays} from those points. Window compactness gives compactness of \(\K\) even in \(C_0(\overline\Omega)\). A point in \(\K\) has a calibrated past, so all future rays agree. The future determines the adjoint by boundedness, and Lemma~\ref{lem:unique} then gives uniqueness also in the past.

Conversely, given such a complete path, start the finite problem at its state at time \(-j\). For this fixed initial point all minimizers approach the translated ray on \([0,2j]\). Choose \(T_j\ge3j\) so large that the uniform error there in the triple is at most \(1/j\), and center at \(j\). This proves exact realization with varying bounded initial data.

For a path through \(v\in\K\), choose sequences of times tending to \(-\infty\) and \(+\infty\), one-separated on each side, with states converging to \(a,b\), respectively. Intervals between successive times on the same side have excess tending to zero. Lemma~\ref{lem:close} gives \(a,b\in\A\). Applying \eqref{eq:lsc} on the two sides of zero proves the condition in \eqref{eq:K}. Conversely that condition gives \(v\in \mathcal Z_0(a)\). Realize it by Proposition~\ref{prop:Z} and extract a limit on compact windows by \eqref{eq:local}, with weak input convergence. Lower semicontinuity, \eqref{eq:prefix} and nonnegative defect give a bounded complete calibrated path. Taking \(a=b=v\in\A\) proves the inclusion.
\end{proof}

\subsection{Profiles at a fixed initial state}

We now keep \(x\) fixed and bounded and suppose \(I(x)\) is finite. In particular \(\rho=m\). We record the paths that can occur next to a long residence. All asymptotic limits in the following definition concern the state.

\begin{definition}\label{def:profiles}
An \emph{entry} is a ray from \(x\) tending to an active well in \(I(x)\). A \emph{crossing} is a bounded nonconstant complete calibrated path tending at its two ends to active wells. An \emph{exit} is a bounded path on \((-\infty,0]\) tending to an active well in the past, such that every suffix \([t,0]\) minimizes the free-terminal problem from its state at \(t\). An \emph{itinerary} consists of an entry, zero or more crossings and an exit with matching successive limits. Denote the profiles by \(Z_0,\ldots,Z_k\) in this order, and the common well of \(Z_{j-1}\) and \(Z_j\) by \(a_j\) for \(1\le j\le k\). Each crossing has an arbitrary fixed time origin.
\end{definition}

Every crossing has distinct end wells ordered by \(\prec\). Indeed calibration and \eqref{eq:lsc} give tightness. If the limits coincided, closing increasingly long central pieces would make each phase critical by Lemma~\ref{lem:close}. Each would be active by tightness from the starting well. A continuous path in the finite set would be constant. In particular \(k\le |I(x)|\). The excesses of the entry, crossings and exit are respectively
\begin{equation}\label{eq:telescope}
           W(x)-W(a_1),\quad W(a_j)-W(a_{j+1}),\quad W(a_k).
\end{equation}
These are limits over the infinite ends, by calibration and by \eqref{eq:expansion} on the suffixes of the exit. All profiles carry adjoints, bounded in the future for entries and crossings and with terminal value zero for exits. For exits use Lemma~\ref{lem:bounds} from arbitrarily early bounded initial states. At an infinite end, convergence of the state implies convergence of the full triple in sup norm to the steady triple. Translate to that end and use compactness and uniqueness of the bounded adjoint on the entire limiting constant state.

For Theorem~\ref{th:profiles} we assume that the active set \(I(x)\) of the fixed bounded datum \(x\) is finite. The extraction applies to all controls with vanishing total error.
\begin{theorem}\label{th:profiles}
Every sequence from fixed bounded \(x\) with \(T\to\infty\) and \(\Delta_T\to0\) admits a subsequence, an itinerary and times
\begin{equation}\label{eq:lengths}
     0=t_0<t_1<\cdots<t_k=T,\qquad L_j=t_j-t_{j-1}\longrightarrow\infty ,
\end{equation}
with the following properties. On fixed windows at \(t_j\) the states converge in \(C(H)\) and the controls in time \(L^2(U)\) to profile \(Z_j\). In each gap, at times receding from its two ends the state approaches \(a_j\). For exact optimizers the convergence on windows and in the interiors of gaps holds for the full triple in spatial sup norm. Conversely any itinerary with any prescribed lengths as in \eqref{eq:lengths} can be realized in state and control with \(\Delta_T\to0\).
\end{theorem}

\begin{proof}
First take initial and terminal limits. On any fixed window one can extract strong state and weak input limits by Section~\ref{sec:value}, including at the fixed initial datum. For initial or interior windows the limits are calibrated by \eqref{eq:prefix}. For terminal windows the suboptimality on a suffix is at most \(\Delta_T\), since we can replace that suffix. The finite value is continuous at the starting state, so the limit is optimal there. In all cases the costs converge by the defect or suffix equality, so convergence of the input norms gives strong convergence. Use a diagonal sequence of windows. For exact minimizers compactness of \eqref{eq:adj} gives the stronger convergence.

Each infinite end of a limiting window path tends to one active well. For every fixed radius, the measure bound \eqref{eq:badtime} passes to the limit on arbitrarily long windows by first taking a smaller radius. A uniform time modulus then implies convergence in distance to \(I(x)\), and separation selects one well on that end.

If some interior times stay a fixed positive distance from \(I(x)\), extract an entire profile at those centers. It is a crossing. Continue whenever such times can be chosen receding also from all previous centers. To see that this terminates, order any finite list of chosen centers chronologically after extraction. Choose cuts on both sides of each at slowly diverging offsets, close to its limiting wells and still ordered. The wells within each crossing are strictly ordered by \(\prec\). The wells between crossings are either equal or ordered by \(\prec\), by \eqref{eq:lsc} and \eqref{eq:prefix}. Thus at most \(|I(x)|-1\) centers can occur. On the final subsequence, times receding from adjacent centers in a gap approach the finite set. If different wells occurred in that gap, continuity would supply another center. Taking slowly diverging offsets from the two ends shows that both tails match the same well. This proves \eqref{eq:lengths}. For exact optimizers, translated triple limits in each such gap have constant state and the unique bounded adjoint, as for the profile tails.

For the converse, cut each gap at its midpoint. Use the indicated translated profile inputs between successive cuts, starting at \(x\). The mismatches of the reference states at the cuts tend to zero. Contraction and \eqref{eq:replay} give the claimed convergence and an excess tending to the sum in \eqref{eq:telescope}, namely \(W(x)\). Apply Proposition~\ref{prop:value}.
\end{proof}

For later use, every ray from this \(x\) tends to a member of \(I(x)\). One can follow increasingly long prefixes and then use an increasingly long optimal suffix. By \eqref{eq:expansion} the errors tend to zero. The argument with \eqref{eq:badtime} just given applies to the ray. In particular, if no well admits both an entry and an exit, every sufficiently long exact minimizer must make an interior passage, in the sense of \eqref{eq:lengths}. The converse construction in Theorem~\ref{th:profiles} alone gives no preferred lengths.

\section{From a frequency gap to exponential residence}\label{sec:frequency}

Once an optimizer is known to be close to one well, the linearized equations there become relevant. An indefinite multiplier \(M_a\) can still give decay, since the allowed state variations depend on frequency.

\subsection{Steady and periodic variations}

In this section write \(A=A_a\), \(M=M_a\), \(Q=Q_a\) at a specified well. The operator \(A\ge\lambda_D I\) is self-adjoint. We use \(H^2(\Omega)\hookrightarrow L^\infty(\Omega)\) for \(n\le3\), in particular for \(p_a\). Since \(Q(\nu)-I\) is compact, is norm continuous in \(\nu\) and has norm at most \(\norm M/(\lambda_D^2+\nu^2)\), strict positivity on every nonzero vector at every frequency is equivalent to a common strict gap.

\begin{lemma}\label{lem:harmonic}
The steady Hessian on the input space is \(Q(0)\). If \(\rho=m\), then \(Q(\nu)\ge0\) for every real \(\nu\) at every well. In particular a negative direction of a single harmonic form implies \(\rho<m\).
\end{lemma}

\begin{proof}
The elliptic implicit function theorem into \(\Op\) gives first and second state variations \(w=A^{-1}Bv\) and \(\xi=-A^{-1}(f''(a)w^2)\). Pair the latter equation with \(p_a\) to obtain the Hessian. At \(\nu>0\) use the periodic input \(u_a+\eta\Rea(\ee^{\ii\nu t}v)\), initially with \(v\) bounded and complex. The first state variation is \(w(t)=\Rea(\ee^{\ii\nu t}K_a(\nu)v)\). The second satisfies \(\xi_t+A\xi=-f''(a)w^2\) periodically. These differentiations follow in bounded periodic functions by inverting \(\partial_t+A\) by convolution from the infinite past. This inverse is bounded by heat comparison, and the nonlinear remainder in the state equation has zero derivative at zero. The implicit solution is the periodic response by uniqueness.

The first cost derivative has mean zero. Pairing the second state equation with \(p_a\) over a period gives mean second derivative \(\tfrac12\ip{Q(\nu)v}v\). Density and conjugation give the test for all complex vectors and all frequencies. A strictly negative direction therefore yields a periodic input of mean less than \(m\).
\end{proof}

\subsection{An estimate on every subinterval}

We will use the next estimate on full optimal trajectories, on their limiting profiles and on translated intervals. Its smallness condition involves only the state.

\begin{lemma}\label{lem:tube}
At a well with strict frequency test there exist \(h,\mu>0\) with the following property. On any interval \([l,r']\) of a solution of \eqref{eq:heat}, \eqref{eq:adj} with a common sup bound on the triple, if \(\snorm{y(t)-a}\le h\) throughout, then
\begin{equation}\label{eq:tube}
 \snorm{(y,u,p)(t)-(a,u_a,p_a)}
       \le K(\ee^{-\mu(t-l)}+\ee^{-\mu(r'-t)}) .
\end{equation}
Constants are independent of the interval. If \(y(l)=a\), the first exponential may be omitted.
\end{lemma}

\begin{proof}
Set \(w=y-a\), \(r_1=p_a-p\), \(v=u-u_a=B^*r_1\). With this sign convention,
\begin{equation}\label{eq:dev}
 w'=-Aw+Bv+F_1,\qquad r_1'=Ar_1+Mw+F_2,
 \qquad
 \norm{F_1}+\norm{F_2}\le Kh(\norm w+\norm{r_1}).
\end{equation}
Indeed \(F_1=-f(a+w)+f(a)+f'(a)w\) and
\[
 F_2=(f'(a+w)-f'(a))r_1
       -(f'(a+w)-f'(a)-f''(a)w)p_a .
\]
For \(b<c\) in the interval put
\[
 E(t)=\norm{w(t)}^2+\norm{r_1(t)}^2,\quad
 X=\int_b^c E,\qquad U_0=\int_b^c\norm v^2,\qquad D_0=E(b)+E(c).
\]
When \(w(b)=0\) take \(D_0=E(c)\). Forward convolution for \(w\) and backward convolution for \(r_1\) give
\begin{equation}\label{eq:stable}
                        X\le K(D_0+U_0).
\end{equation}
In fact the two time \(L^2\) norms are bounded successively by
\(K(\norm{w(b)}+\sqrt{U_0}+h\sqrt X)\) and
\(K(\norm{r_1(c)}+\norm w_{L^2_t H}+h\sqrt X)\). Choose \(h\) small.

Extend \(v\) by zero to the line and let \(w_0(t)=\int_{-\infty}^t\ee^{-(t-s)A}Bv(s)\,\de s\).
Plancherel and the strict test give
\[
 \gamma U_0\le U_0+\int_\R\ip{Mw_0}{w_0}\,\de t
\]
for some \(\gamma>0\). On \([b,c]\) the difference \(w-w_0\) has time \(L^2\) norm and final \(H\)-norm at most \(K(\sqrt{D_0}+h\sqrt X)\). The absolute value of the quadratic integral beyond \(c\) is at most \(K(D_0+h^2 X)\), since \(w_0(c)\) decays freely thereafter. This term must be retained for indefinite \(M\). Comparing the two quadratic integrals on \([b,c]\), for each \(\eta>0\) we obtain
\[
 \gamma U_0\le\int_b^c(\norm v^2+\ip{Mw}w)\,\de t
                          +K_\eta D_0+(\eta+Kh)X .
\]
On the other hand, by \eqref{eq:dev},
\[
 \int_b^c(\norm v^2+\ip{Mw}w)\,\de t
 =[\ip{r_1}w]_b^c-\int_b^c(\ip{r_1}{F_1}+\ip{F_2}w)\,\de t
 \le D_0+KhX .
\]
Together with \eqref{eq:stable}, taking \(\eta\) and then \(h\) small gives
\begin{equation}\label{eq:interval}
                          \int_b^c E\le K_1 D_0 .
\end{equation}

For \(I(s)=\int_{l+s}^{r'-s}E\), \eqref{eq:interval} gives \(I\le-K_1 I'\). Also \(I(0)\) is bounded by the end norms. When \(w(l)=0\) use \(I(s)=\int_l^{r'-s}E\) and the one-sided form of \eqref{eq:interval}. In both cases \(I(s)\le K\ee^{-s/K_1}\). At a time with unit margins choose a point of small \(E\) by averaging in each adjacent unit interval. Propagate \(w\) forward and \(r_1\) backward to the given time, using \eqref{eq:dev} and Cauchy--Schwarz. This gives the claimed exponent, possibly reduced, for the pointwise \(H\)-norms. With one more unit of margin the heat formulas and \eqref{eq:smooth} upgrade these bounds to sup norms, using the pointwise \(H\)-bounds on the sources. In the one-sided case use \(w(l)=0\) for the first units. The remaining end strips are covered by the original bounds.
\end{proof}
\subsection{Application to the active wells}

The cost of adding or removing even a long part of an optimal trajectory is exponentially small in excess if the cuts are deep in the same residence. We record the resulting estimate on the value.

\begin{cor}\label{cor:single}
Let \(x\) be fixed and bounded, \(I(x)\) finite, with strict frequency tests at all its members. The profiles of Definition~\ref{def:profiles} have exponential tails. For every extraction of exact minimizers as in Theorem~\ref{th:profiles}, \eqref{eq:tube} holds on each \([t_{j-1},t_j]\) at \(a_j\), with common constants for that sequence. Moreover
\begin{equation}\label{eq:valrate}
                       |V_T(x)-mT-W(x)|\le K\ee^{-\mu T}.
\end{equation}
If there are no tight transitions within \(I(x)\) between different wells, every global optimizer satisfies \eqref{eq:one} at some \(a\in I(x)\), with common constants. In particular a singleton selects the same well for all minimizers.
\end{cor}

\begin{proof}
For each profile apply Lemma~\ref{lem:tube} on its tails, sending one endpoint to infinity. For the extracted sequence, the state stays in the tube on each gap except within fixed margins by Theorem~\ref{th:profiles}. Increase \(K\) to cover the margins. In the absence of tight transitions, \(\mathcal Z_0(x)=I(x)\). Proposition~\ref{prop:Z} and compactness give proximity of all optimal states to the union of arbitrarily small disjoint tubes, outside fixed end margins. This also holds in sup norm by compactness there. State continuity selects one tube throughout the middle. Lemma~\ref{lem:tube} and the uniform bounds give \eqref{eq:one}, including short horizons.

For \eqref{eq:valrate} we need uniform constants before taking a subsequence. On \([1,T-1]\) the time outside fixed sup norm tubes about \(I(x)\) is bounded by \eqref{eq:badtime} and compactness in \(C_0(\overline\Omega)\). Choose disjoint outer balls of radius \(2h\) within the range of Lemma~\ref{lem:tube}, with closed inner balls of radius \(h\). Keep the closures of the time components in outer balls that meet an inner ball. Except possibly for the last component, each spends a fixed positive time outside the inner balls before reaching the outer radius, by the common time modulus. Thus at most \(N_0\) intervals suffice, with omitted length at most \(K_0'\), and \eqref{eq:tube} holds on each.

Compare \(T'\ge T\) for large \(T\). In an optimizer of length \(T\) the midpoint of a longest retained interval is exponentially close in \(T\) to a well. Insert its steady input for \(T'-T\), then replay the suffix. Both excess errors are \(O(\ee^{-cT})\) by \eqref{eq:replay}. Conversely, in an optimizer of length \(T'\), reserve \(T/(4N_0)\) at each end of each retained interval, or the whole interval if shorter than the two margins together. The remaining middle portions have total length at least \(T'-K_0'-T/2\ge T'-T\). Delete at most one subinterval of each middle portion so as to remove exactly \(T'-T\). The two endpoints of each deletion are exponentially close in \(T\) to the same well. The removed excess is at least \(W(y_{\rm left})-W(y_{\rm right})\ge-K\ee^{-cT}\) by \eqref{eq:defect}. Replay the retained pieces continuously. The bounded number of mismatches costs \(O(\ee^{-cT})\) by contraction and \eqref{eq:replay}. Hence \(|g_{T'}(x)-g_T(x)|\le K\ee^{-cT}\). Let \(T'\to\infty\).
\end{proof}

\section{A converse for exact optimizers on bounded initial balls}\label{sec:converse}

We prove Theorem~\ref{th:uniform} and determine which of its tests characterize quadratic dissipation towards the steady set. The qualitative comparison uses complete calibrated trajectories. For the frequency test we will need an additional uniqueness statement for the linearized equations even when the quadratic form has no strict gap.

\subsection{Excluding transit between different steady optima}

Uniform interior convergence of the state distance to \(S_y\) on every bounded \(L^\infty\)-ball is equivalent to \(\K\subset S_y\), by Theorem~\ref{th:interior} and compactness. This implies \(\rho=m\) by Theorem~\ref{th:value}. All wells are then critical by constant periods, and \(\A=S_y\) since \(\A\subset\K\). If there were a tight transition between two different wells, approximately minimizing segments from the first to the second would have defect tending to zero. They cross a fixed positive distance from the finite set by continuity. The states at such cuts are precompact in \(H\) by \eqref{eq:local} and the fixed start. Any limit belongs to \(\K\) by \eqref{eq:lsc} and \eqref{eq:K}, a contradiction.

Conversely, under tests (i) and (ii) the witnesses in \eqref{eq:K} must be the same well. Closing through \(v\) after a steady wait gives \(v\in\A\), so \(\K=S_y\). The complete paths there are constant. Theorem~\ref{th:interior} gives uniform interior convergence of the triples in sup norm. For sufficiently small disjoint tubes there is a common \(L\) on the initial ball such that \([L,T-L]\) lies in one tube for each optimizer with \(T>2L\). If test (iii) holds, Lemma~\ref{lem:tube} gives \eqref{eq:one} by absorbing the two fixed strips and short horizons into the constant.

\subsection{Uniqueness on the half-line at a nonnegative quadratic form}

For this argument use the ordinary adjoint deviation \(q\). We allow a time-dependent multiplier, since the same lemma will apply to an approach to a steady optimum.

\begin{lemma}\label{lem:halfline}
Let \(A=-\Delta+q_0\) with \(0\le q_0\in L^\infty(\Omega)\) and zero Dirichlet boundary condition. Let \(M(t)\) be a uniformly bounded measurable family of self-adjoint operators on \(H\) for \(t\in\R\). Put \(X_V(t)=\int_{-\infty}^t\ee^{-(t-s)A}BV(s)\,\de s\) and assume
\begin{equation}\label{eq:nonneg}
 \cQ(V)=\int_\R(\norm V^2+\ip{M(t)X_V}{X_V})\,\de t
             \ge0\qquad \big(V\in L^2(\R;U)\big).
\end{equation}
Two bounded \(H\times H\) solutions on \([0,\infty)\) of
\begin{equation}\label{eq:linear}
 w'=-Aw+Bv,\qquad -q'+Aq=M(t)w,\qquad v=-B^*q
\end{equation}
with the same initial state coincide.
\end{lemma}

\begin{proof}
Subtract the two solutions, so \(w(0)=0\). Take \(\chi=1\) up to time \(L\), zero after \(2L\), smooth with \(|\chi'|\le K/L\), \(L\ge1\). Set \(V_L=\chi v\) on the half-line and zero before. On positive times \(X_{V_L}=\chi w+\eta\) where
\[
 \eta'+A\eta=-\chi'w,\qquad \eta(0)=0,\qquad
                   \norm\eta_{L^2_tH}\le K L^{-1/2}.
\]
The last estimate follows by stable convolution. We have
\begin{align*}
 (\ip wq)'&=-\norm v^2-\ip{M(t)w}w,\\
 \int_0^\infty\chi\ip{M(t)w}\eta\,\de t
     &=\int_0^\infty\big(\chi'\ip q\eta-\chi\chi'\ip qw\big)\,\de t .
\end{align*}
In \(\cQ(V_L)\) the contributions with \(\chi\chi'\ip qw\) therefore cancel, and the remaining terms are \(O(1/L)\) by Cauchy--Schwarz. The identities hold by parabolic energy testing, taking limits from positive times at the initial endpoint.

The bilinear form associated with \(\cQ\) satisfies Cauchy--Schwarz even if it has a kernel. Pair \(V_L\) with a fixed \(V\) supported in \([-1,0]\). The pairing tends to zero. Since \(X_V(t)=\ee^{-tA}X_V(0)\) for \(t\ge0\), it also tends to
\[
 \int_0^\infty\ip{M(t)w(t)}{\ee^{-tA}X_V(0)}\,\de t
                 =\ip{q(0)}{X_V(0)}.
\]
The equality follows by the backward formula and boundedness of \(q\). Varying \(V\) gives \(B^*\ee^{-sA}q(0)=0\) for \(0<s<1\). Lemma~\ref{lem:unique} gives \(q(0)=0\) and then uniqueness for the pair.
\end{proof}

At a well with \(\rho=m\), \eqref{eq:nonneg} follows from Lemma~\ref{lem:harmonic} by Plancherel. The absence of a uniform lower bound on \(\cQ\) causes no difficulty in Lemma~\ref{lem:halfline}.

\subsection{Passing a uniform estimate to the linear problem}

Assume now only the bound in Theorem~\ref{th:uniform} for \(\dist_H(y(t),S_y)\). We already have tests (i) and (ii). Fix \(a\in S_y\) and \(h\in L^\infty(\Omega)\). Starting at \(a+\eta h\), \(\eta>0\) small, take an initial-window limit of exact optimizers on diverging horizons. The resulting ray satisfies
\(\dist_H(y_\eta(t),S_y)\le K\ee^{-\mu t}\).
Every such choice converges to the constant triple at \(a\) on fixed windows as \(\eta\downarrow0\). Indeed compactness, calibration and uniqueness from a steady past identify all limits, using \eqref{eq:comparison} also at time zero. Thus the well is \(a\) for all sufficiently late times with a common starting time, since the disjoint small tubes cannot be exchanged. Enlarging \(K\) on the fixed initial window gives
\(\norm{y_\eta(t)-a}\le K\ee^{-\mu t}\) for every \(t\ge0\).

Put \(Z_\eta=(y_\eta-a,p_a-p_\eta)\). The backward equation with operator \(A_a\) has a source bounded in \(H\) by \(K\norm{y_\eta-a}\), using boundedness of the full adjoint. The same exponential bound follows for the adjoint. Unit-window smoothing by \eqref{eq:smooth}, together with convergence on fixed windows, gives
\begin{equation}\label{eq:linearize}
 \norm{Z_\eta(t)}\le K\ee^{-\mu t},\qquad
 Z_\eta'=\Hy_a Z_\eta+F_\eta,\qquad
 \norm{F_\eta(t)}\le o(1)\norm{Z_\eta(t)}
\end{equation}
uniformly in \(t\), by \eqref{eq:dev}. To linearize the exponential bound we must recover a factor \(\eta\), absent from the hypothesis.

The complexification of \(\Hy_a\) is a self-adjoint diagonal operator with compact resolvent plus a bounded perturbation. For large \(|\Ima s|\) the resolvent \((s-\Hy_a)^{-1}\) exists and is \(O(1/|\Ima s|)\) by the Neumann series about the diagonal. It is compact, so the spectrum consists of isolated eigenvalues of finite algebraic multiplicity, finitely many in each vertical strip of finite width. On any vertical line \(\Rea s=\sigma\) disjoint from the spectrum the resolvent is uniformly bounded. In particular
\begin{equation}\label{eq:line}
 Z'=\Hy_a Z\ \text{on }\R,\quad
 \sup_{t\in\R}\ee^{-\sigma t}\norm{Z(t)}<\infty
                           \quad\Longrightarrow\quad Z=0 .
\end{equation}
Indeed cut off \(\ee^{-\sigma t}Z\) smoothly on \([-2L,2L]\), keeping it unchanged on \([-L,L]\), with derivative of the cutoff bounded by \(K/L\). Plancherel for \(\partial_t-\Hy_a+\sigma I\) bounds the \(L^2\) norm by \(K L^{-1/2}\) from the cutoff derivative. The two heat equations give the required local strong regularity. Send \(L\) to infinity.
Choose \(0<\alpha<\mu\) with \(\sigma=-\alpha\) as in \eqref{eq:line}. We claim
\begin{equation}\label{eq:scaling}
             D_\eta=\max_{t\ge0}\ee^{\alpha t}\norm{Z_\eta(t)}=O_h(\eta).
\end{equation}
If \(D_\eta/\eta\to\infty\) along a sequence, take maximizing times \(s_\eta\). For bounded times, divide by \(D_\eta\) and extract on fixed windows. A limit has zero initial state, norm one in the weighted norm at a limiting maximum, and solves the homogeneous linearized system. This contradicts Lemma~\ref{lem:halfline} with the second component negated. For \(s_\eta\to\infty\) translate by \(s_\eta\) and divide by \(\norm{Z_\eta(s_\eta)}\). The limit is entire, has norm one at zero and is bounded by \(\ee^{-\alpha t}\), contrary to \eqref{eq:line}.

For both extractions the normalized sources in the two heat equations with the diagonal terms on the left are locally bounded in \(H\) by \eqref{eq:linearize}. The heat formulas on slightly smaller windows give compactness in \(C(H)\), by splitting at small positive lags as in Section~\ref{sec:profiles}. In the first case use convergence of the normalized initial states at the initial endpoint. The relative remainder in \eqref{eq:linearize} tends to zero locally after normalization. This proves \eqref{eq:scaling}. Dividing now by \(\eta\) and extracting gives an exponentially decaying linearized solution with initial state \(h\), for every bounded \(h\).

If the strict frequency test failed, compactness and the high-frequency bound in Section~\ref{sec:frequency} would give a real \(\nu\) and \(v_0\ne0\) with \(Q_a(\nu)v_0=0\). Then
\[
 w_0=(A_a+\ii\nu)^{-1}Bv_0,\qquad
 q_0=(A_a-\ii\nu)^{-1}M_a w_0,\qquad v_0=-B^*q_0 .
\]
The real part of \(\ee^{\ii\nu t}(w_0,q_0)\) solves \eqref{eq:linear}. Choose the phase to make its initial state nonzero, possible by injectivity of \(B\). The state is bounded in space by elliptic regularity. This nondecaying bounded solution and the decaying solution with the same initial state contradict Lemma~\ref{lem:halfline}, also for \(\nu=0\). This completes the proof of Theorem~\ref{th:uniform}.

\subsection{Quadratic dissipation towards the steady set}\label{sec:dissipation}

Under test \textup{(i)} of Theorem~\ref{th:uniform}, test \textup{(ii)} excludes even a single optimal passage between wells far from the ends. If we retain only \textup{(i)} and \textup{(iii)}, we can bound the integrated squared distance to the steady set while allowing such passages. For an admissible path put
\[
                \mathfrak D_{s,t}=\int_s^t
                \dist_{H\times U}((y(v),u(v)),S)^2\,\de v .
\]
We use a storage function in the sense of a dissipation inequality on all admissible segments. The supremum of the negative integrated supply over free durations is the classical available storage construction, as in \cite[(13), Theorem 1 and Remark 3]{FKJB}.

\begin{theorem}\label{th:dissipation}
Suppose \(S\) is finite. The following properties are equivalent.
\begin{enumerate}
 \item \(\rho=m,\ \A=S_y\), and the strict frequency test holds at all wells.
 \item For some \(\alpha>0\), every periodic pair of any period \(P>0\) satisfies
 \begin{equation}\label{eq:perall}
                 \int_0^P(\ell-m)\,\de t\ \ge\ \alpha\mathfrak D_{0,P}.
 \end{equation}
 \item For some \(K\), every \(x\in H,\ T>0\) and every admissible input satisfy
 \begin{equation}\label{eq:quantall}
            \mathfrak D_{0,T}\le K\big(1+\norm x^2+J_T(x,u)-V_T(x)\big).
 \end{equation}
 \item There exist \(\alpha,K>0\) and \(S_0:H\to[0,\infty)\), Lipschitz on bounded balls with \(S_0(x)\le K(1+\norm x^2)\), such that for every admissible path
 \[
         S_0(y(T))-S_0(x)+\alpha\mathfrak D_{0,T}\le J_T(x,u)-mT .
 \]
\end{enumerate}
In \textup{(iii)} it suffices to assume the estimate for all inputs and horizons at one initial state.
\end{theorem}

\begin{proof}
\textbf{(i) \(\Rightarrow\) (ii).}
We first estimate arbitrary arcs close to one well. We then count returns away from all wells for bounded periodic inputs. A second minimization will remove the input bound.

\textbf{Step 1. Cost in a tube.}
Let \(\snorm{y-a}\le h\) on \([l,r']\) and put \(w=y-a,\ v=u-u_a\),
\(X=\int_l^{r'}\norm w^2,\ U_0=\int_l^{r'}\norm v^2,\ D_0=\norm{w(l)}^2+\norm{w(r')}^2\).
By \eqref{eq:comparison}, \(X\le K(D_0+U_0)\). The first equation of \eqref{eq:dev} holds for this arbitrary input. Thus the comparison with the whole-line linear response in Lemma~\ref{lem:tube}, up to the use of the adjoint equation for the trajectory, gives
\[
 \int_l^{r'}(\norm v^2+\ip{M_a w}w)\,\de t
      \ge c U_0-K_\eta D_0-(\eta+Kh)X
\]
for every \(\eta>0\). Testing the state equation against the steady adjoint gives
\[
 \int_l^{r'}(\ell-m)\,\de t
  =-[\ip{p_a}w]_l^{r'}+\tfrac12\int_l^{r'}(\norm v^2+\ip{M_a w}w)\,\de t+O(hX).
\]
Indeed \(u_a=-B^*p_a\) and the reaction remainder after its quadratic term is bounded by \(Kh|w|^2\). Taking \(\eta\) and then \(h\) small, we get
\begin{equation}\label{eq:arcdiss}
               \mathfrak D_{l,r'}\le X+U_0\le K(1+\mathcal R_{l,r'}),
\end{equation}
since the two boundary pairings and endpoint values of \(W\) are bounded. The constants work at every well by finiteness.

\textbf{Step 2. Arbitrary durations with bounded inputs.}
Fix a space-time sup bound on periodic inputs. Their periodic states have common sup bounds by \eqref{eq:comparison} from the infinite past. They range in a common compact subset of \(C_0(\overline\Omega)\) with a common time modulus by the heat formula of Section~\ref{sec:profiles}. Take disjoint open sup norm balls of radius \(2d\le h\) about the wells, with inner balls of radius \(d\). Call a time bad if the state is outside all open inner balls.

There exist \(\eta_0,\eta_1>0\) such that two bad times separated by at least one unit, with states within \(\eta_0\) in \(H\), enclose a defect at least \(\eta_1\). Otherwise we could take two such states converging in sup norm to the same bad state and the defect tending to zero. The excess tends to zero by continuity of \(W\). Lemma~\ref{lem:close} would put the common limit in \(\A=S_y\).

On any interval \([0,L]\) take a maximal one-separated family of bad times. Cover the compact set of possible bad states, including its limit points, by finitely many sets of \(H\)-diameter smaller than \(\eta_0\). Within each set the number of chosen visits is at most \(1+\mathcal R_{0,L}/\eta_1\) by additivity and nonnegativity. Thus the total bad time is \(O(1+\mathcal R_{0,L})\) by maximality. As in Corollary~\ref{cor:single}, each component in an outer ball meeting an inner ball spends a fixed positive time at bad states before leaving, except possibly at the right end. There are \(O(1+\mathcal R_{0,L})\) such components. Apply \eqref{eq:arcdiss} on their closures. The omitted part consists of bad times, with bounded integrand in \(\mathfrak D\). Summation gives
\(\mathfrak D_{0,L}\le K(1+\mathcal R_{0,L})\).
Use \(L=NP\), divide by \(N\) and let \(N\to\infty\). This proves \eqref{eq:perall} for the prescribed input bound, with a constant depending on it.

\textbf{Step 3. All periodic inputs.}
For \(0<\tau\le\tau_0\) minimize the integral of
\[
           j_\tau(y,u)=\ell(y,u)-m-\tau\dist_{H\times U}((y,u),S)^2
\]
over periodic pairs of fixed period \(P\). The constants below are independent of \(\tau,P\). We have
\[
 j_\tau(y,u)\ge (1/2-2\tau)\norm u^2-K-2\tau\norm y^2,\qquad
 |j_\tau(Y,u)-j_\tau(y,u)|\le K(1+\norm y+\norm Y)\norm{Y-y}.
\]
Integration of \eqref{eq:en1} over a period gives \(\int\norm y^2\le K\int\norm u^2\), so small fixed \(\tau_0\) gives coercivity. At fixed \(P\), bounded input sets give precompact periodic states in \(C(H)\) by \eqref{eq:statebound} from the past and positive-time compactness over two copies. The limit is identified by weak convergence of the inputs as in Section~\ref{sec:value}. For fixed state, \(j_\tau\) is a maximum of finitely many convex quadratics in the input. Its integral is norm continuous and convex, hence weakly lower semicontinuous. The state estimate just given proves existence of a minimizer.

For such a minimizer put \(g(t)=\norm{u(t)}^2\), \(k(t)=\int_\R\ee^{-\lambda_D|s-t|}g(s)\,\de s\), with periodic extension. Delete the input on \([a,b]\) of length at most \(P\) and all its periodic translates. Use the modified periodic state \(Y\). Both squared state norms are bounded by \(K k(t)\) by \eqref{eq:statebound} from the past. On \([a,b]\) the original integrated price is at least
\[
                 c\int_a^b g-K(b-a+k(a))
\]
by integration of \eqref{eq:statebound} on this interval and small \(\tau_0\). The modified integral is at most \(K(b-a+k(a))\) by zero-input decay. On \([b,a+P]\) the state difference is bounded in \(H\) by \(K\sqrt{k(b)}\ee^{-\lambda_D(t-b)}\). The integrated price changes there by at most \(K(1+k(b))\), since
\[
 \int_b^\infty\ee^{-\lambda_D(t-b)}(\norm{Y(t)}^2+\norm{y(t)}^2)\,\de t\le K k(b)
\]
by the kernel calculation of \eqref{eq:delete}. Optimality therefore gives
\(\int_a^b g\le K(1+b-a+k(a)+k(b))\).
For \(P\ge3L\), average the two cuts over the adjacent length-\(L\) intervals about an interval of length \(L\). If \(G_L=\sup_t\int_t^{t+L}g\), each averaged \(k\) is at most \(2G_L/(\lambda_D L)\). As in Lemma~\ref{lem:bounds} choose \(L\) large and fixed to obtain a uniform \(G_L\) and hence a uniform state bound in \(H\).

We need only these large periods. For a bounded periodic variation \(v\), compare both signs of the change \(u\pm s v\), \(s>0\). At the old state each quadratic in the maximum changes by at most
\[
 \pm (1-2\tau)s\ip uv+K s\norm v_{L^1(\omega)}+K s^2\norm v^2
\]
since every \(u_a\) is bounded. For the state change \(\xi\), the absolute changes in the state terms of the maximum are at most
\[
              \ip{b(t)}{|\xi|}+K\norm{\xi}^2,\qquad
 b(t)=\beta C^*|Cy-z|+2\tau\sum_{a\in S_y}|y-a| .
\]
Here \(\sup_t\norm{b(t)}\le K\). Comparison from the past, duality and time translation modulo \(P\) give
\[
 \int_0^P\ip b{|\xi|}\,\de t
    \le s\int_0^P\!\!\int_0^\infty
              \ip{B^* S_D(l)b(t+l)}{|v(t)|}\,\de l\,\de t
    \le K s\norm v_{L^1((0,P)\times\omega)}
\]
by \eqref{eq:smooth}. The squared changes integrate to \(O(s^2\norm v_{L^2_tU}^2)\) by stable convolution on periodic functions. Letting \(s\downarrow0\) with both signs gives a common sup bound on \(u\) by duality.

Take \(\tau>0\) below the constant from Step 2 for this common bound and at most \(\tau_0\). A violation of \eqref{eq:perall} at \(\alpha=\tau\) would, by repetition, give a negative integral of \(j_\tau\) for a period \(P\ge3L\). Its minimizer has just been shown to satisfy the bound of Step 2, a contradiction.

\textbf{(ii) \(\Rightarrow\) (i).}
The period inequality gives \(\rho=m\). The common time modulus of critical loops implies \(\A\subset S_y\), and the steady periods give equality. Use small harmonic perturbations at a well as in Lemma~\ref{lem:harmonic}. They stay near the same pair for each bounded direction and small amplitude. The squared input distance alone on the right of \eqref{eq:perall} gives a strict lower bound for the frequency form after division by the squared amplitude. This lower bound is independent of frequency, including the static test. Use density to pass to all directions.

\textbf{(ii) \(\Rightarrow\) (iii).}
Write \(D_*=1+\norm x^2+\Delta_T\). For \(T\ge1\) repeat the input with period \(T\). By \eqref{eq:local} and contraction, the periodic initial state has norm \(O(\sqrt{D_*})\), and the cost on a period changes by \(O(D_*)\) by \eqref{eq:replay}. Since \(\rho=m\), its excess is \(O(D_*)\) by Lemma~\ref{lem:time}. Apply \eqref{eq:perall} and transfer back using the time \(L^2(H)\) norm of the state change, at most \(K\sqrt{D_*}\). Indeed the difference of square roots of the distance integrals is at most this norm. For \(T<1\) use \eqref{eq:local} directly.

\textbf{(iii) \(\Rightarrow\) (ii).}
Assume \eqref{eq:quantall} at even one fixed \(x\). Theorem~\ref{th:value} on exact optimizers excludes \(\rho<m\). Replay any fixed periodic input from \(x\) for \(N\) periods. By \eqref{eq:replay} and Lemma~\ref{lem:time} its error is \(N\int_0^P(\ell-m)\,\de t+O(1)\), with the integral on the periodic pair. Its integrated squared distance divided by \(N\) tends to \(\mathfrak D_{0,P}\) of that pair, by the same square-root estimate. Divide \eqref{eq:quantall} by \(N\) and pass to the limit.

\textbf{(iii) \(\Rightarrow\) (iv).}
For small \(\alpha>0\) take
\[
                  S_0(x)=\sup_{T\ge0,u}\{mT-J_T(x,u)+\alpha\mathfrak D_{0,T}\}.
\]
By \(\rho=m\), \eqref{eq:quantall} on all data and Lemma~\ref{lem:time}, the expression is at most \(K(1+\norm x^2)-\Delta_T/2\). Time zero gives nonnegativity. On bounded initial balls one may thus take a common error bound when approximating the supremum. Replay those inputs from a second initial point in the ball. Equation \eqref{eq:replay} gives the cost estimate. The distance integrands differ by at most \(K\norm{y-Y}\) on the bounded state range because the input is unchanged. Contraction gives the asserted Lipschitz bound, and concatenation gives the storage inequality.

\textbf{(iv) \(\Rightarrow\) (ii).}
On periodic pairs the storage increment is zero.
\end{proof}

\section{Selection by the costs of adjacent profiles}\label{sec:selection}

With several active wells, the linear term \(mT\) and the constant term \(W(x)\) are common to every itinerary. To compare exact minimizers we compute how the cost changes when two infinite tails are replaced by a long finite residence. The result below permits more than one entry, crossing or exit. It also allows a nonconstant entry that approaches a well faster than its slowest linear mode.

\subsection{Linear modes and the two ends of a residence}

Fix bounded \(x\) with finite \(I(x)\), and assume the strict frequency test at every active well. In Sections~\ref{sec:selection}--\ref{sec:reflection} assume also that the eigenvalues of \(\Hy_a\) nearest the imaginary axis are exactly an algebraically simple real pair \(\pm\lambda_a\), \(\lambda_a>0\), at each such well. Except in the comparison of several wells, we suppress the subscript \(a\). A profile near the well will be written in deviations
\[
 Z=(w,r_1)=(y-a,p_a-p),\qquad v=u-u_a=B^*r_1 .
\]
We use the skew form
\begin{equation}\label{eq:sym}
 \om(Z_1,Z_2)=\ip{r_1}{w_2}-\ip{r_2}{w_1},
                     \qquad Z_i=(w_i,r_i).
\end{equation}
It is constant on pairs of solutions of \(Z'=\Hy Z\). Indeed
\(\om(\Hy X,Y)+\om(X,\Hy Y)=0\) on the operator domain. Write \(P_\pm\) for the spectral projections of \(\Hy\) at \(\pm\lambda\). The restriction of \(\om\) between the two eigenspaces is nondegenerate. To see this, extend bilinearly and move the resolvent across \(\om\), replacing \((s-\Hy)^{-1}\) by \((s+\Hy)^{-1}\). Integration around a small circle gives \(\om(P_- X,Y)=\om(X,P_+Y)\). Now use nondegeneracy on the full space.

We specify the tail coefficients and their relation to the middle of a finite residence. They are vectors, so no normalization of eigenfunctions is needed. Distances from the two profile origins are measured in the original time.

\begin{lemma}\label{lem:tails}
Choose \(b\) with \(\lambda<b<2\lambda\) so that the closed strip \(|\Rea s|\le b\) contains no further spectrum. A tail tending to the well has one of the expansions, in spatial sup norm,
\begin{equation}\label{eq:tails}
 Z^l(t)=\ee^{-\lambda t}L+O(\ee^{-bt}),\qquad
 Z^r(-t)=\ee^{-\lambda t}R+O(\ee^{-bt})\qquad(t\to\infty),
\end{equation}
where \(L\in\ran P_-\) for the left profile and \(R\in\ran P_+\) for the right profile. The letters \(L,R\) here denote vectors at this well, distinct from lengths \(L_j\) and the spatial radius.

Consider a gap of duration \(D_1\to\infty\) on an extracted sequence of exact minimizers in Theorem~\ref{th:profiles}, translated to \([0,D_1]\). Then
\begin{align}
 \snorm{Z(t)}&\le K(\ee^{-\lambda t}+\ee^{-\lambda(D_1-t)}),\label{eq:sharp}\\
 Z(D_1/2)&=\ee^{-\lambda D_1/2}(L_{D_1}+R_{D_1})
                        +O_{\Hi}(\ee^{-bD_1/2}),\label{eq:middle}
\end{align}
where \(L_{D_1}\in\ran P_-\), \(R_{D_1}\in\ran P_+\) converge to the two adjacent coefficients in \eqref{eq:tails}. No rate of convergence of those coefficients is required.
\end{lemma}

\begin{proof}
We detail the inverse on the whole time axis, since \(\Hy\) contains heat equations in opposite directions. On the imaginary axis, solving the two diagonal equations reduces invertibility to that of
\[
             I+B^*(A-s)^{-1}M(A+s)^{-1}B,\qquad s=\ii\nu ,
\]
which is \(Q(\nu)\). Thus \(\partial_t-\Hy\) has a bounded inverse on \(L^2(\R;\Hi)\) by Fourier transform. The resolvent estimates used in \eqref{eq:line} also give bounded multipliers for the time derivative and for \(\Hy\) applied to the inverse. Its operator convolution kernel satisfies, for \(t>0\),
\begin{equation}\label{eq:kernel}
 \cG(t)=\ee^{-\lambda t}P_-+O(\ee^{-bt}),\qquad
 \cG(-t)=-\ee^{-\lambda t}P_++O(\ee^{-bt}).
\end{equation}
In fact subtract the resolvent of \(\operatorname{diag}(-A-c_0,A+c_0)\) for \(c_0>b\). The difference is \(O((1+|\Ima s|)^{-2})\) on the lines of real part \(0,\pm b\) by the resolvent identity. Shift the inverse transform to \(-b\) for \(t>0\) and to \(b\) for \(t<0\). The two simple residues have opposite contour signs. The subtracted heat kernels already have the requisite faster decay. This proves \eqref{eq:kernel}, also for a larger \(b\) if the strip remains clear.

By \eqref{eq:dev} write \(Z'=\Hy Z+\cF(Z)\), with
\(\norm{\cF(Z)}\le K\snorm Z\norm Z\).
Multiply by a smooth time cutoff \(\chi\) which vanishes near each finite end and is one at distances at least one from the ends. Use fixed translated cutoffs and extend by zero. The source for the inverse is
\[
                       G=\chi\cF(Z)+\chi' Z .
\]
By Corollary~\ref{cor:single} there is an initial exponential bound of the form \eqref{eq:sharp} with some rate \(\mu>0\), using one term for a half-line. Convolution with \eqref{eq:kernel} improves the rate to any positive number below \(\min(2\mu,\lambda)\) and to \(\lambda\) itself if \(2\mu>\lambda\). This follows by integrating the squared envelopes and the sources on the fixed end strips. First estimate in \(\Hi\), then use the heat formulas on adjacent units as in Lemma~\ref{lem:tube} for sup norms. Finitely many iterations give \eqref{eq:sharp}.

For the two half-lines the coefficients are
\begin{equation}\label{eq:coeff}
 L=\int_0^\infty\ee^{\lambda t} P_-G^l(t)\,\de t,\qquad
 R=-\int_{-\infty}^0\ee^{-\lambda t}P_+G^r(t)\,\de t .
\end{equation}
Indeed after the leading terms are removed, the convolution with the faster kernel is \(O(\ee^{-bt})\) by \(b<2\lambda\), and the omitted leading integral over the remaining tail is \(O(\ee^{-2\lambda t})\). Heat smoothing on the difference gives \eqref{eq:tails} in sup norm. At a finite midpoint the two coefficients are given by the same integrals restricted to the adjacent half intervals, with the actual source \(G\) in the coordinates of the respective ends. On each half the bound for the source is \(K\ee^{-2\lambda t}\) in the distance \(t\) from its own end. Thus the same remainder estimate proves \eqref{eq:middle}, and dominated convergence on the two halves gives convergence of the coefficients.
\end{proof}
\subsection{A reflected coefficient at the initial end}

The ordinary leading interaction is \(\om(L,R)\). It vanishes if the left profile reaches the well without its slow component. When that profile is the entry, a boundary condition on the linearized state gives another coefficient.

For an entry with triple \((Y,U_\ell,P)\) tending to \(a\), define
\begin{equation}\label{eq:jac}
 A_\ell(t)=-\Delta+f'(Y(t)),\qquad M_\ell(t)=\beta C^*C-f''(Y(t))P(t),\qquad
 \Hy_\ell(t)=\begin{pmatrix}-A_\ell(t)&\Dact\\ M_\ell(t)&A_\ell(t)\end{pmatrix}.
\end{equation}
We call a solution of \(J'=\Hy_\ell(t)J\) a Jacobi field along the entry. The first component \(J_y\) is the state variation, and \(J_r\) is the variation of the negative adjoint. The equations are read in the two heat directions on compact subintervals, with continuous values in \(\Hi\).

For the cost comparison we use Assumption~\ref{ass:tails} together with one extra condition in case \textup{(ii)}, stated after \eqref{eq:alpha}. We first need the hypotheses that determine the reflected coefficient.

\begin{assumption}\label{ass:tails}
In addition to the finite active set, strict tests and simple leading pairs, impose the following requirements on the profiles that occur in itineraries.
\begin{enumerate}
 \item At every residence the right coefficient \(R\) is nonzero. The left coefficient \(L\) is nonzero except possibly at the first residence.
 \item If \(L=0\) at the first residence and the entry is nonconstant, the strip \(|\Rea s|\le6\lambda\) contains no further spectrum. The only bounded Jacobi field with \(J_y(0)=0\) is zero.
\end{enumerate}
\end{assumption}

We call an entry with \(L=0\) a fast entry, including the constant entry. For each such entry we will prove in Lemma~\ref{lem:reflection} that there is a unique Jacobi field with
\begin{equation}\label{eq:reflect}
 J_y(0)=0,\qquad
 J(t)=\ee^{\lambda t} R+\ee^{-\lambda t}S_\ell(R)+o_{\Hi}(\ee^{-\lambda t}),
                          \quad S_\ell(R)\in\ran P_- .
\end{equation}
In particular the growing coefficient here is prescribed to be the one from the right profile. The reflected coefficient \(S_\ell(R)\) can depend on the whole entry.

For an itinerary, let \(L^{(j)},R^{(j)}\) be its two tail vectors at residence \(j\). Define the exponent and coefficient at that residence by
\begin{equation}\label{eq:alpha}
 (\alpha_j,c_j)=
 \begin{cases}
 (2\lambda_{a_1},\tfrac12\om(S_\ell(R^{(1)}),R^{(1)})),
                           &j=1,\ L^{(1)}=0,\\
 (\lambda_{a_j},\om(L^{(j)},R^{(j)})),&\text{otherwise}.
 \end{cases}
\end{equation}
In Assumption~\ref{ass:tails}\textup{(ii)} the separation factor \(6\) suffices for the construction of \eqref{eq:reflect}. For the cost comparison we require, in addition, that
\[
 S_\ell(R^{(1)})\ne0\qquad\text{for every nonconstant fast entry and its adjacent right profile.}
\]
This tests the coefficient at the actual departing mode. For a constant entry Lemma~\ref{lem:reflection} gives \(c_1>0\) without any further hypothesis.

\subsection{Comparison of itineraries}

The following two inequalities are the reason that the coefficient for an exact optimizer can be computed from limiting profiles. They allow different residence lengths to diverge at unrelated rates.

\begin{prop}\label{prop:join}
Under the hypotheses just stated, for each fixed itinerary and arbitrary lengths in \eqref{eq:lengths}, there are admissible paths with these limiting profiles such that
\begin{equation}\label{eq:upper}
 J_T-mT-W(x)=\sum_{j=1}^k c_j\ee^{-\alpha_j L_j}
                       +o\left(\sum_{j=1}^k\ee^{-\alpha_j L_j}\right).
\end{equation}
On every extracted sequence of exact minimizers in Theorem~\ref{th:profiles}, with its actual lengths and limiting profiles,
\begin{equation}\label{eq:lower}
 V_T(x)-mT-W(x)\ge\sum_{j=1}^k c_j\ee^{-\alpha_j L_j}
                       +o\left(\sum_{j=1}^k\ee^{-\alpha_j L_j}\right).
\end{equation}
If \(k\ge2\), all \(c_j\) are strictly positive.
\end{prop}

The proof occupies Sections~\ref{sec:interaction} and \ref{sec:reflection}. We first give the selection argument, which only needs the two comparisons for fixed profiles or along extracted sequences.

\begin{theorem}\label{th:selection}
Fix \(x\in L^\infty(\Omega)\). Suppose \(I(x)\) is finite, the strict frequency tests hold there, the leading pairs are simple and real, and Assumption~\ref{ass:tails} and the extra nonvanishing condition after \eqref{eq:alpha} hold. Use all itineraries of Definition~\ref{def:profiles}, with the numbers \eqref{eq:alpha}.
\begin{enumerate}
 \item If any coefficient is negative, consider the single-residence itineraries with \(c_1<0\). Among them take the smallest \(\alpha_*=\alpha_1\), then the least \(c_*=c_1\) at that exponent. The least coefficient is attained, and
 \[
              V_T(x)-mT-W(x)=(c_*+o(1))\ee^{-\alpha_*T}.
 \]
 Every limiting itinerary of exact minimizers is a single residence with these two numbers.
 \item Otherwise, for each itinerary set
 \begin{equation}\label{eq:weights}
 \nu=\left(\sum_j\frac1{\alpha_j}\right)^{-1},\qquad
 \kappa=\prod_j(\alpha_j c_j)^{\nu/\alpha_j},\qquad A_*^{\rm it}=\kappa/\nu .
 \end{equation}
 Take the largest \(\nu=\nu_*\) and then the smallest \(A_*^{\rm it}=A_*\) at that exponent. This positive minimum is attained and
 \begin{align}
 V_T(x)-mT-W(x)&=(A_*+o(1))\ee^{-\nu_* T},\label{eq:win}\\
 L_j&=\frac{\nu_*}{\alpha_j}T+
         \frac{1}{\alpha_j}\log\frac{\alpha_j c_j}{\kappa}+o(1).
                                                         \label{eq:offset}
 \end{align}
 Every limiting itinerary of exact optimizers has the winning numbers. Formula \eqref{eq:offset} uses its profiles and time origins, along the extracted sequence.
\end{enumerate}
If the winning ordered list of wells is unique, let \(\pi_j=\nu_*/\alpha_j\) in case \textup{(ii)} and \(\pi_1=1\) in case \textup{(i)}. For every bounded continuous \(g:H\times U\to\R\), along the full family of global minimizers,
\begin{equation}\label{eq:occupation}
              \frac1T\int_0^T g(y(t),u(t))\,\de t
                      \longrightarrow\sum_{j=1}^k\pi_j g(a_j,u_{a_j}).
\end{equation}
At a tie of the winning numbers the rule gives necessary conditions for exact selection.
\end{theorem}

\begin{proof}
\textbf{(i)} By Proposition~\ref{prop:join} the negative coefficient must occur in a single residence. Its upper bound is negative for all large \(T\), excluding any all-positive extracted itinerary by \eqref{eq:lower}. On an extracted negative singleton the choice \(L_1=T\) and both bounds give the same asymptotic equivalent. Comparing with every fixed negative singleton proves minimality of the exponent and then of its coefficient. This proves attainment without assuming compactness of the individual profile families. Every sequence has such an extraction, proving the full value assertion.

\textbf{(ii)} For a fixed itinerary with positive coefficients the strictly convex sum in \eqref{eq:upper}, subject to \(\sum L_j=T\), has its minimum at
\[
 L_j^*=\frac{\nu T+\log(\alpha_j c_j/\kappa)}{\alpha_j}.
\]
These numbers sum to \(T\) and give the common marginal derivative \(-\kappa\ee^{-\nu T}\). All lengths diverge and the minimum is \((\kappa/\nu)\ee^{-\nu T}\). Only finitely many exponent lists occur, since no well repeats and the first exponent has at most two choices at each well. Apply \eqref{eq:upper} at this minimum to every fixed competitor. On any extracted sequence, \eqref{eq:lower} is bounded below by \((\kappa/\nu-o(1))\ee^{-\nu T}\), because the finitely many coefficients of this extraction are strictly positive. The comparison proves the claimed optimization and attainment. This also proves \eqref{eq:win} along the full horizon.

The ratio of the sum at the actual lengths to its minimum must tend to one. With \(h_j=L_j-L_j^*\) this ratio is
\[
                    \sum_j\frac{\nu}{\alpha_j}\ee^{-\alpha_j h_j},
                          \qquad \sum_j h_j=0 .
\]
It tends to infinity at infinity on the indicated hyperplane and has a unique minimum of one at zero. Hence all \(h_j\to0\). Shifting the origin of one crossing by \(s\) increases one length and reduces the next by \(s\). The corresponding coefficients acquire factors \(\ee^{\alpha_j s}\) and \(\ee^{-\alpha_{j+1}s}\), respectively, by \eqref{eq:tails} and linearity of \eqref{eq:reflect}. Thus \(\kappa\) is unchanged. 

If only one list wins, its fractions are fixed, since in case \textup{(ii)} the number \(\nu_*\) and the exponents from the second residence onward determine the first exponent as well. On any extraction in Theorem~\ref{th:profiles}, discard sublinear but diverging strips at the ends of each gap. On the remainder the state and input converge uniformly to the corresponding steady pair. This gives \eqref{eq:occupation} on the extraction, hence for the full family.
\end{proof}

\section{Joining and separating two tails}\label{sec:interaction}

We prove Proposition~\ref{prop:join} at the residences with the ordinary exponent \(\lambda\). In the upper comparison one input is assembled from the two limiting profiles. In the lower comparison we construct two independent paths from a single exact minimizer. We specify the controls in both constructions and estimate the actual solutions of the state equation.

\subsection{Boundary terms and propagated errors}

For a fixed well \(a\) define the quadratic cost and the running cost with a total derivative added by
\begin{align}
 q_a(w,v)&=\tfrac12(\norm v^2+\ip{M_a w}w),\nonumber\\
 \cL_a(y,u)&=\ell(y,u)-m+\ip{p_a}{\dot y}
        =q_a(y-a,u-u_a)+O(\snorm{y-a}\norm{y-a}^2).
                                                        \label{eq:rot}
\end{align}
Use the state equation tested against \(p_a\) to evaluate the derivative. The steady adjoint and \(u_a=-B^*p_a\) cancel all linear terms. For a feasible change \((\xi,\upsilon)\) from a reference triple solving \eqref{eq:heat}, \eqref{eq:adj}, on any segment \([l,r']\) we have
\begin{equation}\label{eq:change}
 \int_l^{r'}\!\big(\ell(y+\xi,u+\upsilon)-\ell(y,u)\big)\,\de t
    =-[\ip p\xi]_l^{r'}+\int_l^{r'}q_{y,p}(\xi,\upsilon)\,\de t+\mathcal E_3,
\end{equation}
where
\[
 q_{y,p}(\xi,\upsilon)
    =\tfrac12\big(\norm\upsilon^2+\ip{(\beta C^*C-f''(y)p)\xi}\xi\big),
     \qquad
 |\mathcal E_3|\le K\int_l^{r'}\snorm\xi\norm\xi^2\,\de t .
\]
Indeed pairing the state difference equation with \(p\) leaves the exact reaction term \(-\ip p{f(y+\xi)-f(y)-f'(y)\xi}\). Taylor's formula gives \eqref{eq:change}. One can integrate first away from an initial endpoint of low regularity and pass to it by continuity in \(H\). The estimate holds uniformly on bounded ranges.

At an interior cut near \(a\) we account for the boundary term of \eqref{eq:rot} on each adjacent piece. Thus the variation at that cut involves \(r_1=p_a-p\), with a plus sign at a right endpoint and a minus sign at a left endpoint. For example, when two reference states \(y_l,y_r\) at a cut are changed to a common state \(y_*\), the terms with \(p_a\) in \eqref{eq:change} sum to
\[
              -\ip{p_a}{y_*-y_l}+\ip{p_a}{y_*-y_r}
                              =\ip{p_a}{y_l-y_r}.
\]
This is exactly the sum of the steady boundary terms in the two tails removed from those references. For a separation the same identity has the reverse sign, with the tails appended. We may therefore use \(\cL_a\) on tails and use the deviation \(r_1\) at the corresponding cut. Different wells at the two ends of one piece cause no conflict, since \eqref{eq:change} uses the actual adjoint along that piece. There is no variation term at the initial datum or at the free end where \(p(T)=0\).

We will repeatedly use the following estimate. If a proposed state has residual \(g\) in the state equation for the prescribed input, and mismatches \(e_i\) at finitely many cuts (including any initial mismatch), then the actual continuous solution differs from it by at most
\begin{equation}\label{eq:propagate}
          K\left(\norm g_{L^2_tH}+\sum_i\norm{e_i}\right)
                \quad\text{in } L^\infty_t H\text{ and }L^2_t H.
\end{equation}
For the space-time sup norm one may use \(K(\snorm g+\sum_i\snorm{e_i})\). These assertions follow from \eqref{eq:comparison} with extra forcing and stable convolution. The sup-to-sup heat bound is integrable by contraction at small times and \eqref{eq:smooth} at large times. The estimates also apply to extensions from the infinite past with limiting state \(a\), by starting at \(a\) successively earlier. Bounded inputs give bounded states and contraction gives the unique bounded past response. For a tail with exponentially decaying input deviation the corresponding state approaches the well at its infinite end.

\subsection{The controlled segments at one ordinary residence}

Use local times \(0\le t\le D_1\), with \(s=D_1/2\) and \(h=\ee^{-\lambda s}\). The left and right profiles have deviations \(Z^l(t)\) and \(Z^r(t-D_1)\) from the same well. Superscripts on input deviations have the same meaning. The corrections in the finite interval are supported on \([s/2,3s/2]\). Figure~\ref{fig:cut} shows the two comparisons. The short vertical marks indicate the boundaries of the corrections and the cut at \(s\). The top row changes the reference input at \(s\), with the same sum on the two central pieces.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
   time/.style={-Latex,thin},leftp/.style={inkblue,line width=1.35pt},
   rightp/.style={ochre,line width=1.35pt,densely dashed}]
 \foreach \p/\lab in {0/0,2.6/{D_1/4},5.2/{s=D_1/2},7.8/{3D_1/4},10.4/{D_1}}{
  \draw[black!35,thin] (\p,-0.25)--(\p,3.4);
  \node[above] at (\p,3.43){\(\lab\)};
 }
 \node[anchor=east] at (-0.18,2.84){Join};
 \draw[leftp] (0,2.84)--(5.2,2.84);
 \draw[rightp] (5.2,2.84)--(10.4,2.84);
 \foreach \p in {2.6,5.2,7.8} \draw (\p,2.73)--(\p,2.95);
 \node at (1.3,3.17){\(v^l\)};
 \node at (9.1,3.17){\(v^r\)};
 \node[fill=white,inner sep=1pt] at (5.2,3.17){\(v^l+v^r\)};
 \node[anchor=east] at (-0.18,1.53){Separate};
 \draw[thin] (0,1.53)--(5.2,1.53);
 \draw[leftp,-Latex] (5.2,1.53)--(10.91,1.53);
 \draw (2.6,1.42)--(2.6,1.64);
 \draw (5.2,1.42)--(5.2,1.64);
 \node at (1.3,1.89){\(v\)};
 \node at (3.9,1.89){\(v-v_r\)};
 \node[fill=white,inner sep=1pt] at (7.8,1.89){\(v_l\) to \(+\infty\)};
 \draw[time] (5.2,0.32)--(10.91,0.32);
 \draw[rightp] (-0.5,0.32)--(5.2,0.32);
 \draw (5.2,0.21)--(5.2,0.43);
 \draw (7.8,0.21)--(7.8,0.43);
 \node[fill=white,inner sep=1pt] at (2.6,0.67){\(v_r\) from \(-\infty\)};
 \node at (6.5,0.67){\(v-v_l\)};
 \node at (9.1,0.67){\(v\)};
\end{tikzpicture}
\caption{Input deviations for a single join and the two independent paths after separation.}\label{fig:cut}
\end{figure}

For the upper bound take the left input up to \(s\) and the right one thereafter. Add \(v^r\) on \([s/2,s]\), and \(v^l\) on \([s,3s/2]\). Thus the input in the central window is \(u_a+v^l+v^r\). Propose the same addition of state deviations. The two sums at \(s\) agree. The added tail on each half has spatial sup norm and time \(L^2(H)\) norm \(O(h)\). The jump at its outer edge is \(O(h^{3/2})\). On both halves the reference deviation is \(O(h^{1/2})\) in sup norm, so the Taylor estimate for the state residual is \(O(h^{3/2})\) in both norms by boundedness of \(f''\). By \eqref{eq:propagate} the actual state change on each piece is the proposed correction up to \(O(h^{3/2})\) in \(L^\infty_t H\) and \(L^2_tH\). The sup norm of the change is \(O(h)\).
In the quadratic integral of \eqref{eq:change} we may replace the actual change by the added tail and \(q_{y,p}\) by \(q_a\), with error \(O(h^{5/2})\) by Cauchy--Schwarz and the sup bounds. The cubic remainder is \(O(h^3)\). By \eqref{eq:rot} the two resulting quadratic integrals agree with the costs in \(\cL_a\) of the two missing tails up to \(o(h^2)\). Indeed the parts beyond the window edges contribute \(O(h^3)\). The remaining terms at \(s\) are
\begin{equation}\label{eq:plus}
 \ip{r^l(s)}{w^r(-s)}-\ip{r^r(-s)}{w^l(s)}+o(h^2)
                   =h^2\om(L,R)+o(h^2)
\end{equation}
by \eqref{eq:tails}. Here the superscripts on \(r^l,r^r\) indicate the two negative adjoint deviations.

For the lower bound let \(Z\) be the exact trajectory in deviations on this residence. Use the \emph{linear} tails
\[
  Z_l(t)=\ee^{-\lambda t}L_{D_1},\quad t\ge0,\qquad
  Z_r(t)=\ee^{\lambda(t-D_1)}R_{D_1},\quad t\le D_1 ,
\]
with the actual coefficients in \eqref{eq:middle}. Their input deviations are \(v_l=B^*r_l\), \(v_r=B^*r_r\), where \(Z_i=(w_i,r_i)\) for \(i=l,r\). Make two separate competitors.
\begin{itemize}
 \item On the preceding piece use the actual input up to \(s\), subtracting \(v_r\) on \([s/2,s]\). Continue from \(s\) to infinity with input \(u_a+v_l\).
 \item On the following piece start in the infinite past with input \(u_a+v_r\) up to \(s\). Then use the actual input, subtracting \(v_l\) on \([s,3s/2]\).
\end{itemize}
Use \(-w_r\), \(-w_l\) for the proposed changes on the two original half-windows and use \(w_l,w_r\) as deviations on the two new tails. The residuals on the half-windows are bounded by \(K(\snorm Z+\snorm{Z_i})\snorm{Z_i}\) in sup norm, and by \(K(\snorm Z+\snorm{Z_i})\norm{Z_i}\) in \(H\), for the subtracted \(Z_i\). By \eqref{eq:sharp} their norms are \(O(h^{3/2})\) in space-time sup and time \(L^2(H)\). On an appended linear tail the residual has both norms \(O(h^2)\). The mismatches at \(s\) are \(O(\ee^{-bs})=o(h)\) in \(H\) by \eqref{eq:middle}, and \(O(h)\) in sup norm by \eqref{eq:sharp}. The spectral vectors are bounded in space by elliptic regularity. Thus \eqref{eq:propagate} gives errors \(o(h)\) in both \(H\)-based norms and \(O(h)\) in space-time sup norm. Quadratic integrals again have errors \(o(h^2)\), and this estimate includes the cost on the entire appended tails.

Write \(I_l=\int_s^\infty q_a(w_l,v_l)\,\de t\), \(I_r=\int_{-\infty}^s q_a(w_r,v_r)\,\de t\). For linear solutions the derivative of \(\ip{r_i}{w_i}\) is \(2q_a(w_i,v_i)\). Suppressing time \(s\) in the endpoint pairings,
\[
                2I_l=-\ip{r_l}{w_l},\qquad 2I_r=\ip{r_r}{w_r}.
\]
In \eqref{eq:change}, the preceding piece gives \(-\ip{r_1}{w_r}+I_r\) on the original interval and \(I_l\) on the appended tail, up to \(o(h^2)\). The following piece gives \(\ip{r_1}{w_l}+I_l\) and \(I_r\), respectively. The change of the sum of their costs, separated minus original, is therefore
\begin{align}
 \ip{r_1}{w_l-w_r}+2I_l+2I_r+o(h^2)
   &=-\om(Z_l(s),Z_r(s))+o(h^2)\nonumber\\
   &=-h^2\om(L,R)+o(h^2).\label{eq:minus}
\end{align}
The first equality uses \(r_1=r_l+r_r+o_H(h)\) from \eqref{eq:middle}. In particular the opposite signs in \eqref{eq:plus} and \eqref{eq:minus} follow from two costs for each linear tail on separation, one on an original portion and one on an extension.

\subsection{Several cuts and the sign of the interaction}

Perform the modifications at all ordinary residences, on disjoint windows. Put \(h_j=\ee^{-\lambda_{a_j}L_j/2}\) there and let \(h_*=\max_j h_j\) over these residences. With a bounded number of cuts, the sum of residual and mismatch errors in \eqref{eq:propagate} is \(o(h_*)\) in the \(H\)-based estimates and the sup error is \(O(h_*)\). Each quadratic replacement consequently costs \(o(h_*^2)\). In the boundary terms only the adjoint deviations, of size \(O(h_j)\), multiply the remaining errors. All these terms are \(o(\sum h_j^2)\) in total, without a factor of \(T\). This argument uses the time \(L^2\) estimate in \eqref{eq:propagate} even for a small error propagated into a very long gap.

For a join, the reference costs telescope to \(W(x)\) by \eqref{eq:telescope}. We add \eqref{eq:plus} at every cut. For a separation the first piece has excess at least \(d(x,a_1)\), each complete intermediate piece has excess at least \(d(a_i,a_{i+1})\), and the final piece has excess at least \(W(a_k)\). Indeed take increasingly long finite truncations, using \eqref{eq:lsc} on approaches and transitions and \eqref{eq:expansion} on exits. The extended pieces have convergent excess integrals by \eqref{eq:rot}, stability and their decaying inputs. The sum of the lower bounds is \(W(x)\). Subtracting \eqref{eq:minus} now gives \eqref{eq:lower} when all residences are ordinary.

For the sign, suppose the itinerary has a crossing. Join only the two profiles adjacent to a given residence. At least one outer end is infinite. When both outer ends are infinite with limits \(b,c\), the new excess is at least \(d(b,c)=W(b)-W(c)\). With initial point \(x\) and right limit \(c\) the bound is \(d(x,c)=W(x)-W(c)\). With left limit \(b\) and a free end the bound is \(W(b)\). In each case the bound is the sum of the two original excesses. This follows from tightness and the same truncation argument. Applying \eqref{eq:plus} at arbitrarily large separation gives \(\om(L,R)\ge0\). Nonzero vectors in the two simple opposite eigenspaces have nonzero pairing by \eqref{eq:sym}. Thus the coefficient is positive. The same comparison will apply to the replacement join for a fast first entry.

\section{The cost of a fast entry}\label{sec:reflection}

Suppose \(L=0\) at the first residence. At the accuracy of \eqref{eq:plus} the interaction then disappears. To find the smaller term we impose the fixed initial state in the equation linearized along the entry. We first solve this equation, then identify its two leading modes on the actual finite interval and compare costs at a cut before the midpoint.

\subsection{An equation with prescribed growing component}

For a fast entry write \(V(t)=\Hy_\ell(t)-\Hy\), a bounded multiplication operator on \(\Hi=H\times H\). Under Assumption~\ref{ass:tails},
\begin{equation}\label{eq:rapid}
                     \snorm{Z^l(t)}+\norm{V(t)}\le K\ee^{-6\lambda t}.
\end{equation}
For a constant entry both terms vanish. Otherwise use \eqref{eq:kernel} with \(b=6\lambda\). Since \(L=0\), the \(P_-\) integral from the past can be replaced by the negative integral from the future, by \eqref{eq:coeff}. For a known decay exponent \(\gamma>\lambda\), the latter integral is \(O(\ee^{-2\gamma t})\). The remaining convolution gives every exponent below \(\min(2\gamma,6\lambda)\), including \(6\lambda\) when \(2\gamma>6\lambda\). Iteration from \eqref{eq:tails} and smoothing prove \eqref{eq:rapid}. The argument works up to any fixed larger exponent separated from further spectrum by the same strip condition.

\begin{lemma}\label{lem:reflection}
Under Assumption~\ref{ass:tails}, for each \(R\in\ran P_+\) there is a unique field satisfying \eqref{eq:reflect}. It depends linearly on \(R\), and \(\snorm{J(t)}\le K\ee^{\lambda t}\norm R\). For a constant entry and \(R\ne0\),
\(\om(S_\ell(R),R)>0\).
\end{lemma}

\begin{proof}
First consider the asymptotics of any Jacobi field with \(\norm{J(t)}=O(\ee^{\lambda t})\), without the initial condition. With a time cutoff \(\chi\) rising from zero to one inside \((0,1)\), the source in the constant equation for \(\chi J\) is
\(G=\chi'J+\chi VJ=O_{\Hi}(\ee^{-5\lambda t})\) for \(t\ge0\). It vanishes before zero. Inverting on \(\Rea s=b\) with \(b\) as in Lemma~\ref{lem:tails} and shifting to \(-b\) gives
\begin{equation}\label{eq:jacexp}
 J(t)=\ee^{\lambda t}R'+\ee^{-\lambda t}S'+O_{\Hi}(\ee^{-bt}),
 \quad R'=\int_0^\infty\ee^{-\lambda t}P_+G(t)\,\de t,\quad
 S'=\int_0^\infty\ee^{\lambda t}P_-G(t)\,\de t .
\end{equation}
Indeed \(\ee^{-bt}\chi J\in L^2\), so the original inversion follows from Plancherel. On the new line the product of the resolvent and the transform of \(G\) is integrable by Cauchy--Schwarz. The horizontal integrals vanish by the large-frequency resolvent bound and weighted \(L^1\) of \(G\). For zero initial state variation, \(R'=0\) therefore implies \(J=0\) by the hypothesis on bounded fields, or by Lemma~\ref{lem:halfline} in the constant case.

We construct \(J=\ee^{\lambda t}R+Z_0\) with \(Z_0=(w,r_1)\in L^2(0,\infty;\Hi)\). The equation for \(Z_0\) is
\[
 w'=-A_\ell w+Bv+g_1,\qquad r_1'=A_\ell r_1+M_\ell w+g_2,\qquad
 v=B^*r_1,\quad w(0)=-R_y ,
\]
where \(g=V(t)\ee^{\lambda t}R\) and \(R=(R_y,R_r)\).
Let \(\cT_\ell v\) be the forward response to \(Bv\) from zero with operator \(A_\ell(t)\). Write \(w=w_f+\cT_\ell v\), with \(w_f\) the solution for \(v=0\). Both heat inverses with zero data at their respective ends act boundedly on time \(L^2(H)\) by comparison. The backward formula from infinity gives
\begin{equation}\label{eq:Fred}
        (I+\cT_\ell^* M_\ell\cT_\ell)v=-\cT_\ell^*(M_\ell w_f+g_2).
\end{equation}
With \(A,M\) constant at the well the operator on the left is coercive by extension by zero to negative times, Plancherel and \eqref{eq:test}. The difference is compact. Indeed \(\cT_\ell\) is locally compact into time \(L^2(H)\) on each finite interval by the energy estimate and compact spatial embedding. Multiplication by \(A-A_\ell\) or \(M_\ell-M\) after \(\cT_\ell\) is thus compact on the half-line by \eqref{eq:rapid}. The difference of the two forward input operators is the constant heat inverse applied to \((A-A_\ell)\cT_\ell\).

An element of the kernel in \eqref{eq:Fred} gives a homogeneous field with zero initial state. It is bounded in \(\Hi\) by the stable formulas applied to \(L^2\) sources, so it is zero. The Fredholm alternative gives \(v\) and hence the desired \(Z_0\). This correction is bounded in \(\Hi\), so \eqref{eq:jacexp} gives \(R'=R\) and \eqref{eq:reflect}. The uniqueness just proved gives linearity. Smoothing on unit intervals, with \(J_y(0)=0\) at the first end, gives the sup bound.

For a constant entry, \(Z_0\) solves the homogeneous equation. By \eqref{eq:sym} and \eqref{eq:reflect},
\[
 \om(S_\ell(R),R)=\om(Z_0(0),R)=\ip{r_1(0)}{R_y}+\ip{R_r}{R_y}.
\]
On \(t<0\) use the pair \(-\ee^{\lambda t}R\) and on \(t>0\) use \(Z_0\), with inputs obtained by applying \(B^*\) to the second components. The state is continuous at zero. Integrating the derivative of the state--second-component pairing on each half shows that the last sum equals \(\cQ\) of this input in \eqref{eq:nonneg}. It is strictly positive for \(R\ne0\). Indeed \(B^*R_r=0\) would give \((A+\lambda)R_y=0\), then \(AR_r=\lambda R_r\) and \(R_r=0\) by Lemma~\ref{lem:unique}.
\end{proof}
\subsection{Two different orders of magnitude at a cut}

Write \(D_1\) for the first length and put \(d_1=\ee^{-\lambda D_1}\). For a nonconstant fast entry choose \(b=7\lambda/4\), \(\theta=1/4\). For a constant entry choose any \(b\) as in Lemma~\ref{lem:tails} and then choose \(\theta>0\) small. In both cases
\begin{equation}\label{eq:smallcut}
 \begin{gathered}
 s=\theta D_1,\quad h=d_1\ee^{\lambda s},\quad k_1=d_1\ee^{-\lambda s},
 \quad hk_1=d_1^2,\qquad
 3\theta<1,\quad b(1-\theta)>\lambda(1+\theta),\\
      h^2=o(k_1),\qquad h^3=o(d_1^2),\qquad
      \snorm{Z^l(s)}+\ee^{-b(D_1-s)}=o(k_1).
 \end{gathered}
\end{equation}
In particular \eqref{eq:tails} gives \(Z^r(s-D_1)=hR+o(k_1)\). To prove the lower bound \eqref{eq:lower} in Proposition~\ref{prop:join}, we need both orders \(h,k_1\) on the actual trajectory. In Lemma~\ref{lem:finiteJ} we take the extraction in Theorem~\ref{th:profiles} from a sequence of exact global minimizers.

\begin{lemma}\label{lem:finiteJ}
On an extracted sequence with this fast entry let \(z_1=Z-Z^l\) on the first residence. Then
\begin{align}
 \snorm{z_1(t)}&\le Kd_1\ee^{\lambda t},\qquad 0\le t\le D_1,
                                                      \label{eq:fastbound}\\
 Z(s)&=hR_{D_1}+k_1 S_\ell(R)+o_{\Hi}(k_1),\quad
                 R_{D_1}\in\ran P_+,\qquad R_{D_1}\longrightarrow R .
                                                      \label{eq:twosizes}
\end{align}
\end{lemma}

\begin{proof}
We obtain \eqref{eq:fastbound} by two maximizations, and then compute the projections at \(s\). The equation for \(z_1\) has zero initial state component and
\begin{equation}\label{eq:diffJ}
 z_1'=\Hy z_1+Vz_1+F_1,\qquad
            \norm{F_1(t)}\le K\snorm{z_1(t)}\norm{z_1(t)}
\end{equation}
by Taylor expansion along the entry. The difference tends to zero in sup norm on compact initial windows and at times receding from both ends, by the profile convergence and \eqref{eq:sharp}.

\textbf{Step 1. A bound below the first exponent.}
For \(\lambda/2<\gamma<\lambda\) consider
\(B_\gamma=\max_{0\le t\le D_1}\ee^{\gamma(D_1-t)}\norm{z_1(t)}\).
If \(B_\gamma\to\infty\) on a subsequence, its maximizing times \(t_*\) satisfy \(D_1-t_*\to\infty\). At bounded maximizing times divide by \(\norm{z_1(t_*)}\) and pass to a limit on initial windows. At diverging maximizing times use the same normalization and translate by \(t_*\). These are the compactness arguments of \eqref{eq:scaling}, using the zero initial state component in the first case and \eqref{eq:rapid} in the second. The relative remainder in \eqref{eq:diffJ} vanishes on the windows in question. The first limit is a nonzero field of growth at most \(K\ee^{\gamma t}\), impossible by \eqref{eq:jacexp} and uniqueness. The second is a nonzero whole-line solution at the well bounded by \(\ee^{\gamma t}\), contrary to \eqref{eq:line}. Thus \(B_\gamma\) is bounded. Unit-window smoothing, using the original bound on the final unit, gives the sup estimate at exponent \(\gamma\). In particular \(\norm{F_1(t)}\le K\ee^{-2\gamma(D_1-t)}\).

\textbf{Step 2. The endpoint exponent.}
If \(B_\lambda\to\infty\), put \(m_1=B_\lambda d_1\). Projecting \eqref{eq:diffJ} backwards gives
\begin{align}
 \ee^{-\lambda t}P_+ z_1(t)
 &=d_1P_+ z_1(D_1)-\int_t^{D_1}\ee^{-\lambda v}P_+(V z_1+F_1)(v)\,\de v ,
                                                      \label{eq:backproj}\\
 \norm{\ee^{-\lambda t}P_+z_1(t)/m_1}
 &\le K/B_\lambda+K\ee^{-6\lambda t}.\nonumber
\end{align}
Indeed \(2\gamma>\lambda\) bounds the \(F_1\) integral by \(K d_1\), and \(\norm{z_1(v)}\le m_1\ee^{\lambda v}\) suffices in the \(V\) integral. For bounded maximizing times use \(z_1/m_1\). The limit has zero growing coefficient by \eqref{eq:backproj} and hence vanishes. For diverging maximizing times translate and divide by \(\norm{z_1(t_*)}\). The limit has zero \(P_+\) projection. Apply \eqref{eq:line} with \(\sigma=\lambda\) on the invariant complement of \(P_+\), where the pole has been removed. In either case this contradicts normalization. Smoothing as in Step 1 proves \eqref{eq:fastbound}.

\textbf{Step 3. The growing and decaying coefficients.}
Any initial-window limit of \(z_1/d_1\) solves the Jacobi equation and has growth at most \(K\ee^{\lambda t}\). In \eqref{eq:backproj} divided by \(d_1\), the term with \(V\) is dominated by \(K\ee^{-6\lambda v}\). In the coordinate \(\tau=v-D_1\) the integrand with \(F_1\) is bounded by \(K\ee^{\lambda\tau}\) and tends to \(\ee^{-\lambda\tau}P_+\cF(Z^r(\tau))\). Consequently for a limit \(J_*\),
\[
 \ee^{-\lambda t}P_+J_*(t)
 =P_+Z^r(0)-\int_{-\infty}^0\ee^{-\lambda\tau}P_+\cF(Z^r(\tau))\,\de\tau
           -\int_t^\infty\ee^{-\lambda v}P_+V(v)J_*(v)\,\de v .
\]
The first two terms together are \(R\), by projection of the right profile equation and \eqref{eq:tails}. Thus \(J_*=J\) of \eqref{eq:reflect} by Lemma~\ref{lem:reflection}. Taking \(t=s\) directly in \eqref{eq:backproj} gives \(R_{D_1}:=P_+ z_1(s)/h\to R\).

Cut off \(z_1\) at both ends as in Lemma~\ref{lem:tails}. Its whole-line source \(G_1=\chi'z_1+\chi(Vz_1+F_1)\) is bounded on \([0,D_1]\) by
\[
           K\big(d_1\ee^{-5\lambda t}+d_1^2\ee^{2\lambda t}\big).
\]
By projection,
\[
 P_-z_1(s)/k_1=\int_0^s \ee^{\lambda t}P_- G_1(t)/d_1\,\de t
                       \longrightarrow S_\ell(R).
\]
In fact the second bound contributes at most \(Kd_1\ee^{3\lambda s}=o(1)\). The remaining integral converges by the initial-window limit and \eqref{eq:jacexp}. On the complement of both modes, \eqref{eq:kernel} bounds the convolution at \(s\) by
\[
 K\big(d_1\ee^{-bs}+\ee^{-b(D_1-s)}+d_1^2\ee^{2\lambda s}\big)=o(k_1).
\]
Together with \eqref{eq:smallcut} this proves \eqref{eq:twosizes}. Replacing \(R_{D_1}\) by its limit in the vector expansion would require a rate that is not available here.
\end{proof}
\subsection{Comparison at the earlier cut}

We finish the proof of Proposition~\ref{prop:join}. Write \(S'=S_\ell(R)\). In the join, on \([0,s]\) use the input \(U_\ell+d_1B^*J_r\). The state change from \(Y\) is \(d_1 J_y\) up to \(O(h^2)\) in space-time sup, \(L^\infty_t H\) and \(L^2_tH\). Indeed \(d_1J\) is bounded by \(K d_1\ee^{\lambda t}\) in sup norm, so the quadratic residual has these bounds by \eqref{eq:propagate}. In the separation we compare the actual initial segment to the entry, using the change \(z_1\) of Lemma~\ref{lem:finiteJ}.

In both comparisons we compute the cost of this initial segment minus the entire entry excess, adding the boundary correction \(\ip{p_a}{y(s)-a}\) for the segment. The remaining entry tail in \(\cL_a\) has cost \(o(d_1^2)\) by \eqref{eq:rapid} and \eqref{eq:smallcut}, and the deviation of its adjoint at the cut is \(o_H(k_1)\). Thus \eqref{eq:change} leaves the integral of \(q_{Y,P}\) up to \(o(d_1^2)\). For the join we may use \(d_1 J\) in this integral at cost \(O(h^3)\). For the separation we use \(z_1\). The derivative of the pairing of the two components equals twice this quadratic integrand, exactly for \(d_1J\), and up to \(K(d_1\ee^{\lambda t})^3\) for \(z_1\) by \eqref{eq:diffJ}. The initial pairing is zero. By \eqref{eq:reflect} and \eqref{eq:twosizes}, the corrected excess difference is therefore
\begin{equation}\label{eq:firstcost}
 \frac{h^2}{2}\ip{R'_r}{R'_y}
 +\frac{d_1^2}{2}\left(\ip{R'_r}{S'_y}+\ip{S'_r}{R'_y}\right)
 +o(d_1^2),
\end{equation}
with \(R'=R\) in the join and \(R'=R_{D_1}\) in the separation. In particular the \(h^2\) term must cancel at its actual coefficient.

For the join, keep the right input from \(s\) onwards. The discarded past of the right profile has \(\cL_a\)-cost
\(\tfrac12 h^2\ip{R_r}{R_y}+o(d_1^2)\).
Indeed one integrates the pairing derivative as above, with cubic error of integral \(O(h^3)\) and terminal vector \(hR+o(k_1)\). The new initial state of the right piece differs from its reference by \(k_1S'_y+o_H(k_1)\). By \eqref{eq:change} the contribution at that boundary is \(-d_1^2\ip{R_r}{S'_y}+o(d_1^2)\), with quadratic error \(O(k_1^2)\) by \eqref{eq:propagate}. Combining with \eqref{eq:firstcost}, the change from the two full profiles is
\begin{equation}\label{eq:refcost}
                   \tfrac12 d_1^2\om(S',R)+o(d_1^2).
\end{equation}

For the separation take the full entry as the first independent path. On the following piece prescribe the past input
\[
                  u_a+h\ee^{\lambda(t-s)}B^*R'_r,\qquad t\le s,
                       \qquad R'=R_{D_1}.
\]
The bounded state differs from \(a+h\ee^{\lambda(t-s)}R'_y\) by \(O(h^2)\) in the three norms used above. This follows again from the quadratic residual. Hence this past costs \(\tfrac12 h^2\ip{R'_r}{R'_y}+o(d_1^2)\) in \(\cL_a\). From \(s\) onward keep the original input up to any later modifications. By \eqref{eq:twosizes} the mismatch at \(s\) relative to the original state is \(-k_1 S'_y+o_H(k_1)\), so the boundary change is now \(+d_1^2\ip{R_r}{S'_y}+o(d_1^2)\). Subtracting \eqref{eq:firstcost} gives the negative of \eqref{eq:refcost} for the change from the actual solution to the separated pieces.

Later modifications of the input do not affect the state at \(s\). In both comparisons the additional error propagated after this cut is \(O(k_1)=o(d_1)\) in the two \(H\)-based norms, and \(o(1)\) in sup norm. Thus, with \(h_*\) as in Section~\ref{sec:interaction} or zero if there is no later cut, the extra quadratic and later boundary errors are \(o(d_1^2+h_*^2)\) by Cauchy--Schwarz. The same is true of the integrated cubic remainders. The telescoping bounds in Section~\ref{sec:interaction} now prove \eqref{eq:upper} and \eqref{eq:lower} in full. Joining only the first two profiles when there is a crossing gives \(\om(S',R)\ge0\). The nonvanishing hypothesis and \eqref{eq:sym}, or Lemma~\ref{lem:reflection} at a constant start, give strict positivity. This completes the proof of Proposition~\ref{prop:join}.

\section{The precision needed to select residence times}\label{sec:tolerance}

Proposition~\ref{prop:order} permits arbitrary limiting fractions along an increasing chain at vanishing total error. Theorem~\ref{th:selection} selects specific fractions at zero error. We now determine the cost of prescribing other lengths. In particular, the rate at which the error tends to zero matters even if the limiting profiles are unique.

\subsection{A lower bound without the optimality equations}

Keep the hypotheses of Theorem~\ref{th:selection}. For an itinerary with the specified origins and lengths \eqref{eq:lengths} let
\begin{equation}\label{eq:sumprice}
      G_T=\sum_{j=1}^k\ee^{-\alpha_j L_j},\qquad
      P_T=\sum_{j=1}^k c_j\ee^{-\alpha_j L_j}.
\end{equation}
The following bound applies to arbitrary \(L^2\) controls. The coefficient for a single residence can have either sign.

\begin{theorem}\label{th:price}
Under the hypotheses of Theorem~\ref{th:selection}, on every extraction as in Theorem~\ref{th:profiles} with \(\Delta_T\to0\),
\begin{equation}\label{eq:arbprice}
           \liminf_{T\to\infty}\frac{J_T(x,u)-mT-W(x)-P_T}{G_T}\ge0 .
\end{equation}
For every fixed itinerary and every choice of diverging lengths summing to \(T\), there are paths with those limiting profiles and lengths for which the quotient tends to zero.
\end{theorem}

The upper construction is \eqref{eq:upper}. For the lower bound the controls need not have any pointwise regularity. We approximate them by minimizers of a penalized problem. The penalty is added to the scale \(G_T\) in all estimates and recovered with a positive sign at the end.

\begin{lemma}\label{lem:penalty}
For every extraction in Theorem~\ref{th:price} there exist controls \(\widetilde u\), numbers \(p_T^{\rm pen}\ge0\) tending to zero and adjoints \(\widetilde p\) solving the backward equation with zero terminal data at \(\widetilde y=y(\cdot;x,\widetilde u)\), such that
\begin{align}
 J_T(x,\widetilde u)+p_T^{\rm pen}&\le J_T(x,u),&
                    \norm{\widetilde u-u}_{L^2_tU}&=o(1),\label{eq:penprice}\\
 b_T&=\widetilde u+B^*\widetilde p,&
 \varpi^2&=G_T+p_T^{\rm pen},\nonumber\\
       \snorm{b_T}&\le K\varpi^{3/2},&
       \norm{b_T}_{L^2_tU}&\le K\varpi^{7/4}.\label{eq:resid}
\end{align}
Here \(\snorm{b_T}\) is the space-time sup norm. The modified triple is uniformly bounded in that norm and converges to the same profiles in the same time coordinates, in sup norm on fixed windows and in the interiors of the gaps.
\end{lemma}

\begin{proof}
Clip \(u\) pointwise to a fixed interval \([-K_2,K_2]\) to obtain \(\bar u\), and put \(g=u-\bar u\). For \(0<s<1\) compare \(u-sg\) with \(u\). By \eqref{eq:comparison} the time \(L^2(H)\) norm of the state change is at most \(Ks\norm g_{L^2_tU}\). The cross term in the observation cost is bounded above by \(K_3s\norm g_{L^1((0,T)\times\omega)}\) by the estimate for \(b\) in Lemma~\ref{lem:bounds}, using \eqref{eq:local} for the given sequence. Since \(ug=g^2+K_2|g|\), we have
\[
 -\Delta_T\le J_T(x,u-sg)-J_T(x,u)
   \le -s(K_2-K_3)\norm g_{L^1}
                 +(-s+Ks^2)\norm g_{L^2_tU}^2 .
\]
Fix \(K_2>K_3\) and then \(s\) small. Hence \(r_T=\norm g_{L^2_tU}=o(1)\).

Minimize over \(v\) the functional
\[
             J_T(x,v)+\big(\norm{v-\bar u}_{L^2_tU}-r_T\big)_+^8 .
\]
The added term is convex and weakly lower semicontinuous. The direct method applies as in Section~\ref{sec:value}. At a minimizer \(\widetilde u\) write \(p_T^{\rm pen}\) for its penalty. The original \(u\) has zero penalty, so \(p_T^{\rm pen}\le\Delta_T\) and \(\norm{\widetilde u-u}_{L^2_tU}\le 2r_T+(p_T^{\rm pen})^{1/8}\). The derivative of the penalty there is \(a_T(\widetilde u-\bar u)\) with
\[
  0\le a_T\le8(p_T^{\rm pen})^{3/4},\qquad
      a_T\norm{\widetilde u-\bar u}_{L^2_tU}=8(p_T^{\rm pen})^{7/8}.
\]
Take \(a_T=0\) when the penalty vanishes. The two-sign argument of Lemma~\ref{lem:bounds} now bounds \((1+a_T)\widetilde u-a_T\bar u\) in space-time sup norm. This bounds the control and hence the state and adjoint. Differentiation on bounded directions gives \(b_T=a_T(\bar u-\widetilde u)\), proving \eqref{eq:resid}.

Contraction gives uniform \(H\)-closeness of the two states. By heat compactness the modified state and adjoint have sup norm limits on translated windows, using the fixed datum at zero. On a window meeting time zero one first extracts the adjoint and uses \eqref{eq:resid} for the input. The limiting equations and the bounded future or zero terminal condition identify the adjoint of the given profile. At times receding from the profile origins the state limit is a well and the entire adjoint is steady. This proves the stated convergence.
\end{proof}

One consequence is a global approximation in the original input norm. On each gap \([t_{j-1},t_j]\), use the state and input of the closer profile, translated to its specified origin, with either choice at the midpoint. Denote the resulting functions by \(y^{\rm ref},u^{\rm ref}\). These are reference functions only, with no matching condition at the midpoints. Then
\begin{equation}\label{eq:profileLtwo}
 \norm{u-u^{\rm ref}}_{L^2(0,T;U)}+
             \norm{y-y^{\rm ref}}_{L^2(0,T;H)}\longrightarrow0 .
\end{equation}
Indeed it suffices to prove this for the modified path, by \eqref{eq:penprice}, \eqref{eq:comparison} and stable convolution. On each gap remove strips of length \(l\) at the ends. Multiply \(Z=(\widetilde y-a,p_a-\widetilde p)\) by a cutoff \(\chi\) supported on the remainder, equal to one outside the first and last units of the remainder, with derivative bounded independently of \(T,l\). Invert \(\partial_t-\Hy_a\) on the line as in Lemma~\ref{lem:tails}. By \eqref{eq:dev} we obtain
\[
 \norm{\chi Z}_{L^2_t\Hi}\le
 K\big(\norm{\chi'Z}_{L^2_t\Hi}+\norm{b_T}_{L^2_tU}
         +\sup_{\supp\chi}\snorm Z\,\norm{\chi Z}_{L^2_t\Hi}\big).
\]
By Lemma~\ref{lem:penalty} the sup factor and the cutoff derivative term tend to zero as first \(T\) and then \(l\) tend to infinity, using a limsup for the first limit. Absorb the last term. Since \(\widetilde u-u_a=B^*(p_a-\widetilde p)+b_T\), this controls the full middle of the gap in time \(L^2\). On the strips use convergence on fixed windows. The reference deviations on the remaining portions have arbitrarily small time \(L^2\) tails by Corollary~\ref{cor:single}. This proves \eqref{eq:profileLtwo}.

\subsection{The perturbed equations at the cuts}

We prove Theorem~\ref{th:price} by carrying out the separations with \(\varpi\) of Lemma~\ref{lem:penalty}. In a gap of length \(D_1\) use \(Z=(\widetilde y-a,p_a-\widetilde p)\). Its equation is
\[
         Z'=\Hy_a Z+\cF(Z)+(Bb_T,0),\qquad
               \norm{\cF(Z)}\le K\snorm Z\norm Z .
\]
Write \(\zeta=\varpi^{3/2}\). In \eqref{eq:change} for the modified trajectory the extra term is \(\int\ip{b_T}\upsilon\,\de t\).

\paragraph{Ordinary residences.}
With \(p_\gamma(t)=\ee^{-\gamma t}+\ee^{-\gamma(D_1-t)}\) we have
\begin{equation}\label{eq:perturb}
 \snorm{Z(t)}\le K(p_\lambda(t)+\zeta),\qquad
 Z(D_1/2)=\ee^{-\lambda D_1/2}(L+R)+o_{\Hi}(\varpi).
\end{equation}
Indeed cut off near the two ends as in Lemma~\ref{lem:tails}. Outside fixed end strips the nonlinear source is bounded by an arbitrarily small multiple of \(\norm Z\) by Lemma~\ref{lem:penalty}. Convolve with \eqref{eq:kernel} and divide by \(p_{3\lambda/4}+\zeta\). Convolution by \(\ee^{-\lambda|t|}\) preserves this envelope up to a fixed factor, so we can absorb the small multiple in the weighted supremum. The sources on the end strips contribute at most \(Kp_\lambda\). Smoothing on adjacent units gives the same intermediate bound in sup norm. The nonlinear source is now bounded by \(K(p_{3\lambda/2}+\zeta^2)\). A second convolution and smoothing give the first assertion in \eqref{eq:perturb}.

For the second, let \(h_j=\ee^{-\lambda D_1/2}\le\varpi\). When \(h_j/\varpi\to0\) use the first bound directly. Otherwise pass to a subsequence with \(h_j/\varpi\) bounded below. The source apart from the cutoff derivative is bounded by \(K(p_{2\lambda}+\zeta)\). At the midpoint the contribution of the constant error bound to the convolution is \(O(\zeta)=o(h_j)\). For the other bound, the integrals on each half beyond distance \(l\) from its own end are \(O(h_j\ee^{-\lambda l})\) by \eqref{eq:kernel}. On the fixed end windows use profile convergence and then let \(l\to\infty\), as in \eqref{eq:coeff}. This proves \eqref{eq:perturb}.

Use the separation of Section~\ref{sec:interaction} with linear vectors \(L,R\). The middle mismatches in \(H\) are \(o(\varpi)\) by \eqref{eq:perturb}, and the state residuals have time \(L^2(H)\) norm \(O((h_j^{1/2}+\zeta)h_j)\) on the half-windows. This uses the same input change relative to \(\widetilde u\), so \(b_T\) cancels in the state difference. The additional cost term in \eqref{eq:change} is \(O(\varpi^{7/4}h_j)\). Hence \eqref{eq:minus} holds with error \(o(\varpi^2)\).
\paragraph{Fast entry.}
If the first residence is much longer than the others, the control error can exceed the size of both modes at the cut of Section~\ref{sec:reflection}. With \(d_1=\ee^{-\lambda D_1}\le\varpi\), we therefore move the cut to
\begin{equation}\label{eq:cutomega}
 D^\circ=\lambda^{-1}\log(1/\varpi)\le D_1,\qquad
 s=\theta D^\circ,\qquad h=\varpi\ee^{\lambda s},\qquad
 k_1=\varpi\ee^{-\lambda s}.
\end{equation}
Use \(\theta,b\) from \eqref{eq:smallcut}. All the inequalities there hold with \(D^\circ,\varpi\) in place of \(D_1,d_1\). In particular
\[
     hk_1=\varpi^2,\qquad h^2+\zeta=o(k_1),\qquad
                         \snorm{Z^l(s)}=o(k_1).
\]
After extraction put \(\sigma_*=\lim d_1/\varpi\in[0,1]\). We show
\begin{equation}\label{eq:penreflect}
 \begin{gathered}
    \snorm{z_1(t)}\le K(d_1\ee^{\lambda t}+\zeta),\qquad z_1=Z-Z^l,\\
    Z(s)=hR'+k_1 S_\ell(\sigma_*R)+o_{\Hi}(k_1),\qquad
                  R'=P_+z_1(s)/h\longrightarrow\sigma_* R .
 \end{gathered}
\end{equation}
We give the changes to the three estimates of Lemma~\ref{lem:finiteJ}. The source in \eqref{eq:diffJ} now includes \((Bb_T,0)\).

First use the maximum of \(\norm{z_1(t)}/p(t)\), with
\(p(t)=\ee^{-\gamma(D_1-t)}+\zeta\), \(\lambda/2<\gamma<\lambda\).
Suppose the maximum tends to infinity at times \(t_*\). Then \(D_1-t_*\to\infty\) by boundedness, and the added source divided by \(\norm{z_1(t_*)}\) tends to zero, since \(p\ge\zeta\). In translated time the bound for the normalized solution is \(p(t_*+t)/p(t_*)\le\max(1,\ee^{\gamma t})\). A bounded sequence of maximizing times is excluded by \eqref{eq:jacexp} and uniqueness as before. A whole-line limit with this bound is zero. Indeed cut off at \(\pm l\) and convolve the two cutoff derivatives with \eqref{eq:kernel}. At fixed time the contributions are \(O(\ee^{-\lambda l})\) and \(O(\ee^{-(\lambda-\gamma)l})\). Thus the maximum is bounded. Smoothing as before gives \(\snorm{z_1}\le Kp\).

Next put \(p(t)=d_1\ee^{\lambda t}+\zeta\) and \(M_1=\max\norm{z_1(t)}/p(t)\). The backward projection gives
\[
            \norm{P_+z_1(t)}\le K(1+M_1\ee^{-6\lambda t})p(t).
\]
In fact the quadratic term is bounded by \(K(\ee^{-2\gamma(D_1-t)}+\zeta^2)\), so its backward convolution and that of the added source cost at most \(Kp(t)\). For \(Vz_1\) use \eqref{eq:rapid} and \(M_1 p\). If \(M_1\) were unbounded, the initial-window limit at bounded maximizing times would have zero growing coefficient. At unbounded maximizing times the translated limit has zero \(P_+\) projection. In the latter case the right cutoff contribution is now \(O(\ee^{-(b-\lambda)l})\) by \eqref{eq:kernel}, since the \(P_+\) term vanishes. Both alternatives again contradict normalization. Smoothing proves the first bound in \eqref{eq:penreflect}.

Finally divide \eqref{eq:backproj}, including the added source, by \(\varpi\). The added integral is \(O(\zeta/\varpi)\). The integrand from \(V\) is bounded by \(K\ee^{-6\lambda t}\). That from the nonlinear remainder is bounded by
\[
           K\big((d_1/\varpi)\ee^{\lambda(t-D_1)}
                              +(\zeta^2/\varpi)\ee^{-\lambda t}\big).
\]
For \(t\) fixed or \(t=s\) we therefore have
\[
 \frac{d_1}{\varpi}P_+z_1(D_1)-
        \frac1{\varpi}\int_t^{D_1}\ee^{-\lambda v}P_+F_1(v)\,\de v
                                  \longrightarrow \sigma_*R .
\]
Here \(F_1\) is the quadratic remainder in \eqref{eq:diffJ}. Translate by \(D_1\) and use the right profile as in Step 3 of Lemma~\ref{lem:finiteJ}. The first term of the integrand bound is integrable in this translated variable, and the second tends to zero in \(L^1\). This gives \(R'\to\sigma_*R\) at the cut, and on fixed initial windows \(z_1/\varpi\) tends to the Jacobi field with this growing coefficient. Its initial state component is zero. For the other projections, the source after cutoff has bound
\[
         K\big(\varpi\ee^{-5\lambda t}+d_1^2\ee^{2\lambda t}+\zeta\big).
\]
The new constant term adds \(O(\zeta/k_1)=o(1)\) to the scaled \(P_-\) integral. The quadratic term adds \(O(\varpi\ee^{3\lambda s})=o(1)\). Consequently the initial-window limit gives \(S_\ell(\sigma_*R)\) in that projection. On the complement the bound is
\[
 K\big(\varpi\ee^{-bs}+\ee^{-b(D_1-s)}+h^2+\zeta\big)=o(k_1).
\]
This proves \eqref{eq:penreflect}, including the possibility \(\sigma_*=0\).

On \([0,s]\) the state and negative adjoint changes from the entry are \(O(h)\) in sup and time \(L^2\) norms by \eqref{eq:penreflect}, since \(\zeta\sqrt{s}=o(h)\). The same holds for the input change. In evaluating the quadratic cost by the component pairing, the additional terms involving \(b_T\) have integral \(O(h\varpi^{7/4}+\varpi^{7/2})=o(\varpi^2)\) by \eqref{eq:resid}. The cubic error is \(O(h^3)=o(\varpi^2)\). Hence \eqref{eq:firstcost} holds with \(d_1^2\) replaced by \(\varpi^2\), with \(R'\) from \eqref{eq:penreflect} and \(S'=S_\ell(\sigma_*R)\). Append the linear past with this actual \(R'\) on the right side of the cut as in Section~\ref{sec:reflection}. The \(h^2\) terms cancel before passage to the limit. The separated cost minus the modified cost at this cut is
\[
       -\tfrac12\varpi^2\om(S_\ell(\sigma_*R),\sigma_*R)
                   +o(\varpi^2)=-c_1d_1^2+o(\varpi^2).
\]
Here we used linearity of the field and \(d_1/\varpi\to\sigma_*\).

At all cuts together the remaining errors in the two \(H\)-based bounds of \eqref{eq:propagate} are \(o(\varpi)\) after the respective local changes, including the \(O(k_1)\) mismatch propagated from the first cut. The sup errors tend to zero. Thus the same quadratic estimates as for \eqref{eq:minus} apply on all remaining pieces, and their summed errors are \(o(\varpi^2)\). The separated paths have total excess at least \(W(x)\). We conclude from \eqref{eq:penprice} that
\[
      J_T(x,u)-mT-W(x)-P_T
         \ge p_T^{\rm pen}+o(G_T+p_T^{\rm pen}).
\]
For every \(\eta>0\) small the right side is bounded below by \(-\eta G_T+(1-\eta)p_T^{\rm pen}\) eventually. This proves \eqref{eq:arbprice}, since the argument applies on a further extraction of every subsequence. The eighth power in Lemma~\ref{lem:penalty} ensures \(\snorm{b_T}=o(k_1)\) at the scale \eqref{eq:cutomega}, even when the limiting reflected vector there is zero.
\subsection{Fractions and bounded displacements}

Suppose all coefficients in Theorem~\ref{th:selection} are positive. Fix an itinerary with \(k\ge2\), and let
\[
     L_j^*(T)=\frac{\nu T+\log(\alpha_j c_j/\kappa)}{\alpha_j},
        \qquad F_T=V_T(x)-mT-W(x).
\]
The exponents and \(\kappa,\nu\) refer to this itinerary, which need not win the exact comparison. We consider budgets \(\epsilon_T>0\) tending to zero. A limit is attainable here if there are paths with \(\Delta_T\le\epsilon_T\) realizing these profiles in the sense of Theorem~\ref{th:profiles} and giving that limit. The statements can also be used along any prescribed sequence of horizons.

\begin{cor}\label{cor:budget}
Under these hypotheses the following assertions hold.
\begin{enumerate}
 \item Suppose \(-T^{-1}\log\epsilon_T\to\gamma\in[0,\infty]\). For \(\gamma<\nu\) the attainable limits of \((L_j/T)_j\) are exactly
 \begin{equation}\label{eq:simplex}
            \left\{f\in\R^k:\ \sum_j f_j=1,\quad
                                f_j\ge\gamma/\alpha_j\ \text{for all }j\right\}.
 \end{equation}
 For \(\gamma\ge\nu\) the only possible limit is \((\nu/\alpha_j)_j\).
 \item Suppose \(\ee^{\nu T}(F_T+\epsilon_T)\to B_0<\infty\). The displacements \(l_j=L_j-L_j^*(T)\) are bounded on every such extraction, and their limits satisfy
 \begin{equation}\label{eq:offsetset}
               \sum_j l_j=0,\qquad
           \kappa\sum_j\frac{\ee^{-\alpha_j l_j}-1}{\alpha_j}
                                     \le B_0-\kappa/\nu .
 \end{equation}
 If \(B_0>\kappa/\nu\), every point of this set is attainable.
\end{enumerate}
If the itinerary is the only one up to translation, the balanced fraction vector is always attainable. In this case \eqref{eq:offsetset} gives exactly the attainable limits also at \(B_0=\kappa/\nu\).
\end{cor}

\begin{proof}
\textbf{(i)} By \eqref{eq:arbprice}, \(P_T\le(1+o(1))(F_T+\epsilon_T)\), since \(P_T\ge cG_T\) on this itinerary. Also \(0<F_T\le K\ee^{-\nu T}\) eventually by \eqref{eq:win} and \eqref{eq:upper}. Taking logarithms in the bound for each positive summand gives
\(\liminf L_j/T\ge\min(\gamma,\nu)/\alpha_j\). The lower bounds sum to one when \(\gamma\ge\nu\).

For \(\gamma<\nu\) and \(f\) in \eqref{eq:simplex}, at least one inequality is strict. Start with lengths \(f_jT\). For each equality replace that length by
\((-\log\epsilon_T+\sqrt T)/\alpha_j\), compensating the total \(o(T)\) change in one strict coordinate. All lengths tend to infinity and \(P_T=o(\epsilon_T)\). Use \eqref{eq:upper} and \(F_T>0\) to realize the limits within budget.

\textbf{(ii)} The bound for \(P_T\) gives
\[
         \ee^{\nu T}P_T=\kappa\sum_j\alpha_j^{-1}\ee^{-\alpha_j l_j}
                                   \le B_0+o(1).
\]
On the hyperplane \(\sum l_j=0\) this is a coercive strictly convex function with minimum \(\kappa/\nu\) at zero. This proves boundedness and \eqref{eq:offsetset}. Strict inequality in \eqref{eq:offsetset} permits \eqref{eq:upper} with the prescribed constant offsets. If \(B_0>\kappa/\nu\), approximate any boundary point by points on the open segment to zero. A diagonal choice of horizons gives convergence to the boundary point with the budget respected. In the unique case use exact minimizers and \eqref{eq:offset} for the assertions about the balanced allocation, including equality at the minimum.
\end{proof}

For two residences the displacement vector is \((l,-l)\). Subtract \(mT+W(x)+(\kappa/\nu)\ee^{-\nu T}\), the balanced cost through the first correction for this itinerary. By Theorem~\ref{th:price} the remaining cost on the scale \(\kappa\ee^{-\nu T}\) has lower envelope
\[
        \frac{\ee^{-\alpha_1 l}-1}{\alpha_1}
                       +\frac{\ee^{\alpha_2 l}-1}{\alpha_2}.
\]
For equal exponents \(\alpha\) this is \(2(\cosh(\alpha l)-1)/\alpha\), the same functional dependence as in the constrained scalar interface problem of \cite[Theorem 2.2]{BBB}. Theorem~\ref{th:price} compares costs on the scale \(G_T\). For displacements tending to zero it gives no relative estimate on the smaller incremental cost.

\subsection{Accuracy in the full input norm}

The cost of moving a crossing quantifies the precision required to approximate an optimal control over the whole time interval. Here uniqueness of an itinerary includes all its profiles, up to translation at the crossings. A winning itinerary means one attaining the extremal comparison in Theorem~\ref{th:selection}.

\begin{cor}\label{cor:norm}
Assume the hypotheses of Theorem~\ref{th:selection}, with a unique winning itinerary up to translation and \(k\ge2\) residences in it. Use its \(\kappa,\nu,\alpha_j\), let \(u_T^*\) be any choice of global minimizers, and let \(\epsilon_T\ge0\) tend to zero. Put
\[
    D_T=\sup\{\norm{u-u_T^*}_{L^2(0,T;U)}^2:
                               J_T(x,u)\le V_T(x)+\epsilon_T\}.
\]
Then
\begin{equation}\label{eq:robust}
                  D_T\to0\quad\Longleftrightarrow\quad
                              \epsilon_T=o(\ee^{-\nu T}).
\end{equation}
If this is the only itinerary and \(\ee^{\nu T}\epsilon_T\to b_0<\infty\), then
\begin{equation}\label{eq:robustcost}
 D_T\longrightarrow
 \max_{l\in K(b_0)}
    \sum_{i=1}^{k-1}\int_\R
              \norm{u_i(t-l_1-\cdots-l_i)-u_i(t)}^2\,\de t ,
\end{equation}
where \(u_i\) is the input on crossing \(i\), and \(K(b_0)\) is the set in \eqref{eq:offsetset} with \(B_0=b_0+\kappa/\nu\).
\end{cor}

\begin{proof}
Two sequences with the same profiles and crossing times differing by bounded amounts \(s_i+o(1)\) have squared input distance tending to
\[
                  \sum_{i=1}^{k-1}\int_\R\norm{u_i(t-s_i)-u_i(t)}^2\,\de t .
\]
Indeed use \eqref{eq:profileLtwo} for both and take fixed windows about the first set of centers. The integrals off the windows are bounded by the squared tails about the same wells, tending to zero as the windows grow. Each integral is finite and continuous in \(s_i\) by the exponential tails and continuity on compact intervals. For \(s_i\ne0\) the integral is positive, since a periodic crossing input with limits at infinity would be constant, whereas its limiting inputs are distinct.

For sufficiency in \eqref{eq:robust}, every sequence under the indicated budget has an extraction with a limiting itinerary. Since a switching itinerary wins, all coefficients are positive. By \eqref{eq:arbprice} its price \(P_T\) is at most \((\kappa/\nu+o(1))\ee^{-\nu T}\), with the numbers of the winner on the right. The minimization in Theorem~\ref{th:selection} shows that the extracted itinerary must win and its length offsets relative to \(L_j^*(T)\) must tend to zero. Thus its crossing times agree to \(o(1)\) with those of \(u_T^*\) on a common extraction, after aligning the profiles. The distance formula gives the result by contradiction. For necessity, if along a subsequence the rescaled budget is bounded below by \(c>0\), choose a nonzero \(l\) with \(\sum l_j=0\) and left side of the inequality in \eqref{eq:offsetset} strictly below \(c\). The paths of \eqref{eq:upper} with lengths \(L_j^*(T)+l_j\) satisfy the budget there by \eqref{eq:win}. Some partial sum of the \(l_j\) is nonzero, so the limiting distance is positive.

For \eqref{eq:robustcost}, apply Corollary~\ref{cor:budget} to a sequence approaching the supremum and use the distance formula for the common profiles. This gives the upper bound by the maximum over the compact set \(K(b_0)\). Each maximizing vector is attainable by that corollary when \(b_0>0\), giving the reverse bound. For \(b_0=0\) use \eqref{eq:robust}. The conclusion is independent of all choices of the optimizers \(u_T^*\).
\end{proof}

\section{Uniqueness and the spectrum of the second variation}\label{sec:curvature}

Corollary~\ref{cor:norm} describes displacements of order one in time. It leaves a question about variations much smaller than one time unit. For example, two different exact minimizers might converge to the same profiles with the same offsets. We now give conditions excluding this possibility. The same argument computes the spectrum near zero of the second variation on the full time-dependent input space.

\subsection{The quadratic expansion in the input norm}

For a triple \((y,u,p)\) write \(Z=(y,-p)\) in this section, using deviations from the well when specified. A Jacobi field \(J=(w,r_1)\) solves \(J'=\Hy_Z J\) with \(\Hy_Z\) given by \eqref{eq:jac} using \(y,p\). We say that an itinerary is \emph{nondegenerate} if the following conditions hold in \(\Hi\).
\begin{itemize}
 \item On the entry the only bounded field with \(w(0)=0\) is zero. On the exit the only bounded field with \(r_1(0)=0\) is zero.
 \item On each crossing \(Z_i\), \(1\le i<k\), the bounded fields on \(\R\) are exactly the multiples of \(\dot Z_i\).
\end{itemize}
Thus the time origins of the crossings are allowed to vary independently in this condition.

For an exact minimizer define \(\cT_T v=w\) by \(w'+A_Z w=Bv\), \(w(0)=0\), where \(A_Z=-\Delta+f'(y)\). Put
\begin{equation}\label{eq:hess}
           \cQ_T=I+\cT_T^* M_Z\cT_T,\qquad M_Z=\beta C^*C-f''(y)p
              \quad\text{on the state component}.
\end{equation}
The operator is bounded and self-adjoint by stability, and \(\cQ_T-I\) is compact at each finite \(T\) by the compactness argument for \eqref{eq:Fred}. For comparison, Casas, Kunisch and Tr\"oltzsch \cite[author version, Theorem 4.2]{CKT} obtain local quadratic growth in the \(L^2\) distance for an infinite-horizon problem, under a positivity hypothesis and in a neighborhood imposing additional time integrability. Here we prove a uniform expansion on the whole \(L^2\) input ball of radius one. Smallness in this norm alone need not provide a space-time sup bound for the state change.

\begin{lemma}\label{lem:taylor}
On each bounded initial \(L^\infty\)-ball, for every \(T>0\), every global minimizer \(u\) and every \(v\in L^2(0,T;U)\) with \(d=\norm v_{L^2_tU}\le1\),
\begin{equation}\label{eq:uniformtaylor}
 \left| J_T(x,u+v)-V_T(x)-\tfrac12
              \ip{\cQ_T v}v_{L^2_tU}\right|\le K d^3 ,
\end{equation}
with \(K\) independent of \(x,T,u,v\) on the indicated sets. In particular \(\cQ_T\ge0\).
\end{lemma}

\begin{proof}
First take bounded \(v\). Write \(z_1=y(\cdot;x,u+v)-y\), \(w=\cT_T v\), and use space-time norms in this proof. Both \(|z_1|\) and \(|w|\) are bounded by the zero-initial heat response \(g\) to \(B|v|\), by \eqref{eq:comparison}. Testing its equation by \(g\) and \(g_t\) gives
\[
 \sup_{t\le T}\norm{\nabla g(t)}^2+\int_0^T\norm{\nabla g(t)}^2\,\de t
               \le K d^2,\qquad
                \norm g_{L^j}\le K d\quad(2\le j\le6).
\]
For the second bound use \(\V\hookrightarrow L^6(\Omega)\) and interpolation. By domination the space-time \(L^j\) bounds also hold for the linearized heat response to any \(L^2\) source with its corresponding norm.

Put \(E_1=\{|z_1|>1\}\) on the cylinder. By monotonicity,
\begin{equation}\label{eq:highabs}
 \int_{E_1} |f(y+z_1)-f(y)|\le\int_{E_1} |Bv|\le d |E_1|^{1/2}\le K d^4 .
\end{equation}
Indeed test the difference equation by \(\operatorname{sign}(z_1)\min\{1,j(|z_1|-1)_+\}\) and let \(j\to\infty\). The test function is nondecreasing in \(z_1\), so the spatial gradient term is nonnegative. Its primitive vanishing at zero is nonnegative, so the time term is nonnegative as well. At this stage both states are bounded for each \(v\), and \(z_1\) has zero initial data, so the tests follow also by the strong heat estimates.

Let \(r=f(y+z_1)-f(y)-f'(y)z_1\). Since \(\int_{E_1}(|z_1|+|z_1|^2)\le 2\norm{z_1}_{L^6}^6\), \eqref{eq:highabs} and Taylor expansion on the complement give
\[
  \norm{r\ind_{E_1}}_{L^1}\le Kd^4,\quad
  \norm{r\ind_{E_1^c}}_{L^2}\le Kd^2,\quad
  \norm{r-\tfrac12 f''(y)z_1^2}_{L^1}\le Kd^3 .
\]
The constants use only the common sup bound for the reference state enlarged by one. Split \(z_1-w\) into the linearized responses to the two parts of \(-r\). The response from \(E_1^c\) has \(L^2\) and \(L^6\) norms at most \(Kd^2\). The response from \(E_1\) has \(L^1\) norm at most \(Kd^4\), since the \(L^1\)-operator norm of the Dirichlet heat semigroup is integrable by duality and \eqref{eq:smooth}. Its \(L^6\) norm is at most \(Kd\) by subtraction. Interpolation gives an \(L^2\) bound \(Kd^{11/5}\) on this part. Thus \(\norm{z_1-w}_{L^2}\le Kd^2\).

Pairing the exact difference equation with \(p\) as in \eqref{eq:change} gives
\[
       J_T(x,u+v)-V_T(x)
          =\tfrac12 d^2+\tfrac\beta2\norm{Cz_1}_{L^2}^2
                                     -\int_0^T\ip p r\,\de t .
\]
The uniform adjoint bound and the estimates on \(r,z_1-w\) give \eqref{eq:uniformtaylor}. Approximation by bounded inputs at each fixed horizon and \eqref{eq:comparison} extend the estimate to the stated class. Nonnegativity follows by scaling a direction to zero.
\end{proof}

By the second variation on \(L^2(0,T;U)\) we mean the polarization of the quadratic term in \eqref{eq:uniformtaylor}, with the factor \(1/2\) removed. Indeed, writing \(\Phi(v)=J_T(x,u+v)\), we have for arbitrary \(v,w\) in that space
\[
 \lim_{\tau\to0}
 \frac{\Phi(\tau(v+w))-\Phi(\tau v)-\Phi(\tau w)+\Phi(0)}{\tau^2}
      =\ip{\cQ_T v}w_{L^2_tU}.
\]
The three remainders divided by \(\tau^2\) are \(O(|\tau|)\) for fixed directions. The spectral argument uses this expansion at the minimizer and requires no continuous second Fr\'echet derivative on an \(L^2\) neighborhood.

\subsection{The matrix for the crossing times}

The following result uses uniqueness of a whole itinerary, including the profiles, only for the last assertion. We use the same convention on translations and winning profiles as in Corollary~\ref{cor:norm}.

\begin{theorem}\label{th:curvature}
Under the hypotheses of Theorem~\ref{th:selection}, consider any extraction of exact minimizers as in Theorem~\ref{th:profiles} with nondegenerate limiting itinerary. Let \(k\) be its number of residences.
If \(k=1\), \(\cQ_T\) has a uniform positive lower bound along the extraction for large \(T\).
If \(k\ge2\), put \(d_0=d_k=0\) for \(d\in\R^{k-1}\), and define
\begin{equation}\label{eq:matrix}
 \begin{gathered}
 d^\top \mathsf L d=\sum_{j=1}^k\alpha_j(d_j-d_{j-1})^2,\qquad
 \mathsf M=\operatorname{diag}(m_i^c)_{i=1}^{k-1},\qquad
 m_i^c=\int_\R\norm{\dot u_i}^2\,\de t,\\
 0<\eta_1<\cdots<\eta_{k-1}\quad
      \text{the eigenvalues of }\mathsf M^{-1/2}\mathsf L\mathsf M^{-1/2}.
 \end{gathered}
\end{equation}
Here \(u_i\) is the input on crossing \(i\). Exactly \(k-1\) eigenvalues of \(\cQ_T\) tend to zero, counted with multiplicity. They satisfy, in increasing order,
\begin{equation}\label{eq:eig}
           \delta_i(T)=(\eta_i+o(1))\kappa\ee^{-\nu T},
                          \qquad 1\le i<k ,
\end{equation}
where \(\kappa,\nu\) are from \eqref{eq:weights}. The rest of the spectrum stays bounded away from zero.

Two distinct global minimizers at each of a sequence of common horizons tending to infinity cannot have the same nondegenerate limiting itinerary. In particular, if there is just one winning itinerary and it is nondegenerate, then for this fixed \(x\) the global minimizer is unique for all sufficiently large horizons and its second variation is coercive.
\end{theorem}

The matrix \(\mathsf L\) is the Hessian of the left side of \eqref{eq:offsetset} at zero when \(l_j=d_j-d_{j-1}\), divided by \(\kappa\). Equivalently it is the Hessian of \(P_T\) in \eqref{eq:sumprice} in the crossing times at their constrained minimum, divided by \(\kappa\ee^{-\nu T}\). The theorem requires an analysis of the actual variations. The little-oh in \eqref{eq:upper} gives no derivative estimate. We will obtain the matrix by comparing the variation of a conserved quantity on the two sides of each crossing.

\subsection{Energy and its variation}

For the state and negative adjoint \((y,r_0)\), the conserved energy is
\begin{equation}\label{eq:energy}
 \mathsf E(y,r_0)=m+\tfrac12\norm{B^*r_0}^2-\tfrac\beta2\norm{Cy-z}^2
                 -\ip{r_0}{-\Delta y+f(y)} .
\end{equation}
We use the gradient pairing for the Laplacian. For a reaction of unrestricted growth we take derivatives of the energy on pairs in \(\V\cap L^\infty(\Omega)\) with the sum norm. The resulting first and second variations at a bounded pair extend continuously in the gradient norm by the Poincar\'e inequality. On the Hamiltonian equations, \(D\mathsf E(Z)[J]=-\om(Z',J)\). In particular the first derivative vanishes at a well and the energy is zero there. Its Hessian \(\mathsf B_a\) at the well is symmetric, with
\begin{equation}\label{eq:cross}
  \mathsf B_a(X,Y)=-\om(\Hy_a X,Y),\quad
  \mathsf B_a(L,L)=\mathsf B_a(R,R)=0,\quad
  \mathsf B_a(L,R)=\lambda\om(L,R)
\end{equation}
for the vectors of \eqref{eq:tails}. The first formula uses \(X\) in the operator domain. In particular \(\mathsf B_a\) acts on pairs of vectors in \((\V)^2\).

Here are the regularity details used with this identity. On compact interior time intervals the two heat equations give \(H^1_t H\cap L^2_t(\Op)\) in each component by cutoff and the diagonal spectral estimate. For the mixed Laplacian term differentiate after projecting both entries onto finitely many Dirichlet modes. Pass in \(L^1\) for the derivatives by these bounds. All other terms obey the chain rule by the uniform spatial bounds. Thus \(\mathsf E\) is constant. For a bounded Jacobi field the same argument gives constancy of \(D\mathsf E(Z)[J]\), since \(\om(\Hy_Z X,Y)+\om(X,\Hy_ZY)=0\). The identities hold at every interior time by continuity in \(\V\) of both entries.

On any unit window interior to a slightly larger one, the time derivatives in \(L^2_tH\) of the two components in deviations are bounded by \(K\) times the supremum of the \(\Hi\)-norm of the deviations on the larger window. This is the same cutoff estimate with bounded coefficients. Differentiating in distributions gives the Jacobi equations for the time derivatives. Propagation from points of small norm on adjacent units then gives pointwise bounds in \(\Hi\) for those derivatives. In particular \(\dot Z_i\) is bounded and decays exponentially on both tails, so \(m_i^c<\infty\). It is positive since the two steady inputs are distinct. The leading coefficients of \(\dot Z_i\) on its departing and arriving ends are respectively \(\lambda R\) and \(-\lambda L\) at the corresponding wells. Indeed the translated deviations divided by their leading exponentials converge on compact windows by \eqref{eq:tails}. The rescaled derivatives are compact there by the linear heat equations, so their limits are the derivatives of the limiting modes. Positivity of \(\mathsf L,\mathsf M\) now follows from \eqref{eq:matrix}. The symmetric tridiagonal matrix has simple eigenvalues, since the subdiagonal entries are nonzero and an eigenvector is determined by its first component.

In what follows the limits at the cuts in \eqref{eq:middle} and \eqref{eq:twosizes} hold also in the product gradient norm, with the same orders for the errors. For \eqref{eq:middle}, on a unit window about the cut continue the two projected modes by their linear equations. The complementary and omitted integrals in Lemma~\ref{lem:tails} have the same bounds throughout that window, and the nonlinear source is \(O_{\Hi}(\ee^{-\lambda D_1})\). For \eqref{eq:twosizes} the bounds in Step 3 of Lemma~\ref{lem:finiteJ} hold on a fixed window about \(s\), with the projected modes continued from \(s\) and the nonlinear source \(O_{\Hi}(h^2)=o_{\Hi}(k_1)\). Subtract these modes and apply the heat formulas from the two sides with the integrable gradient bound \(K t^{-1/2}\) on a unit interval. This proves the assertion. These arguments also apply to \eqref{eq:middle} when the equation varies with parameters converging to a limit with a strict test and separated simple leading pair, provided the initial exponential bounds and local profile convergence are uniform. Indeed one can fix the faster contour lines, the resolvent bounds and the inequalities used in improving the exponents in a neighborhood of that limit.
\subsection{Localization at the crossings}

We treat a small eigenvector and a possible discrepancy between two minimizers together. Write \(Z^1\) for the first minimizer in the coordinates of \eqref{eq:energy}. In the eigenvector case set \(Z^2=Z^1\), let \(v\) be an eigenvector of \(\cQ_T\) of eigenvalue \(\delta\to0\), and let \(w=\cT_T v\). Set \(r_1\) equal to the negative linearized adjoint, so \(r_1'=A_Z r_1+M_Z w\), \(r_1(T)=0\). Then \(B^*r_1=(1-\delta)v\).

In the discrepancy case let \(Z^2\) be a distinct minimizer with the same limiting profiles. Take \(\delta=0\), \(J=(w,r_1)\) proportional to \(Z^1-Z^2\), and \(v=B^*r_1\). Use the time origins of \(Z^1\) for both paths. Indeed we can first translate the limiting crossing profiles to agree. At common horizons \eqref{eq:offset} then gives a difference \(o(1)\) in each crossing time. For \(k=1\) we simply use the two ends. The bounds \eqref{eq:sharp} are preserved in these coordinates.

In both cases normalize \(\max_t\norm{J(t)}=1\), scaling \(v\) accordingly. Write \(Z^\vartheta=(1-\vartheta)Z^2+\vartheta Z^1\) and use
\[
 \overline{\Hy}=\int_0^1\Hy_{Z^\vartheta}\,\de\vartheta,\qquad
 F(t)=\int_0^1D\mathsf E(Z^\vartheta(t))[J(t)]\,\de\vartheta .
\]
The first integral averages the bounded part of the operators on a common domain. We have
\begin{equation}\label{eq:unify}
 \begin{gathered}
 J'=\overline{\Hy}J+(\delta Bv,0),\quad B^*r_1=(1-\delta)v,
       \qquad w(0)=0,\quad r_1(T)=0 ,\\
                  F'(t)=-\delta\ip{\dot u^1(t)}{v(t)} .
 \end{gathered}
\end{equation}
For the discrepancy these statements are the fundamental theorem of calculus and constancy of the two energies. For an eigenvector the homogeneous terms cancel as in \eqref{eq:energy} and the additional term is \(-\om((Z^1)',(\delta Bv,0))\). No intermediate point \(Z^\vartheta\) needs to solve the nonlinear equations.

By compactness of the two heat equations on translated windows, \(J\) has limits in \(C(\Hi)\) solving the corresponding Jacobi equations. At actual endpoints one uses the given zero component. The other component is smoothed from the interior. The coefficient convergence follows from the common profiles and \eqref{eq:sharp}. Nondegeneracy gives zero at both end profiles and
\begin{equation}\label{eq:phasediff}
          J(t_i+\cdot)\longrightarrow d_i\dot Z_i,\qquad 1\le i<k,
\end{equation}
on crossing windows, after extraction. Limits at times receding from all these windows are bounded entire solutions at wells, hence zero by \eqref{eq:line}. A time of maximum norm must therefore remain close to a crossing with \(d_i\ne0\). This already proves the assertions for \(k=1\).

In any residence with local time \(0\le t\le D_1\) write \(p_\gamma(t)=\ee^{-\gamma t}+\ee^{-\gamma(D_1-t)}\). Then
\begin{equation}\label{eq:halfexp}
       \norm{\overline{\Hy}-\Hy_a}\le Kp_\lambda,\qquad
                              \norm J\le Kp_{\lambda/2}.
\end{equation}
The first bound follows from \eqref{eq:sharp}. Cut off \(J\) on the end units as in Lemma~\ref{lem:tails}. The terms from the first bound and the cutoff derivative are bounded by \(Kp_\lambda\) since \(\norm J\le1\). Convolution with \eqref{eq:kernel} bounds their contribution by \(Kp_{\lambda/2}\). For the term in \(\delta\), convolution of \(\ee^{-\lambda|t|}\) with the restricted \(p_{\lambda/2}\) costs a bounded factor in that envelope. Divide by \(p_{\lambda/2}\), take the supremum and absorb the term with \(K\delta\), using boundedness on the end units. This proves \eqref{eq:halfexp}.

Consequently, in the eigenvector case, using the crossing inputs on the whole line, we have
\begin{equation}\label{eq:l2modes}
 \left\|v-\sum_{i=1}^{k-1}d_i\dot u_i(\cdot-t_i)\right\|_{L^2(0,T;U)}
                      \longrightarrow0 .
\end{equation}
Use \eqref{eq:phasediff} on fixed windows, zero limits at the endpoints, and the integrable squared envelopes elsewhere. In particular the limiting squared norm is \(d^\top\mathsf M d>0\). Thus at most \(k-1\) orthogonal eigenvectors can have eigenvalues tending to zero. Conversely, test \eqref{eq:hess} with fixed compact truncations of the \(\dot u_i\), centered at \(t_i\). For each truncation the linear response converges on compact windows, is zero before its support and has uniformly decaying tail thereafter. This gives zero limiting cross terms between different truncations. For one crossing the limiting form as the truncation grows is
\[
             \int_\R\big(\norm{\dot u_i}^2+\ip{M_{Z_i}\dot y_i}{\dot y_i}\big)\,\de t=0 .
\]
Indeed \(\dot y_i\) is the bounded past response and the integral is the change of the component pairing of \(\dot Z_i\). Passage from a truncation to the full input uses boundedness of the response map in time \(L^2\). The min--max principle, nonnegativity and compactness of \(\cQ_T-I\) now give exactly \(k-1\) eigenvalues tending to zero with a positive gap on the rest.

Let \(\tau_j\) be a cut in residence \(j\), receding from both its ends. Integration of \eqref{eq:unify} gives
\begin{equation}\label{eq:jumpH}
     F(\tau_i)-F(\tau_{i+1})=\delta\big(d_i m_i^c+o(1)\big),\qquad 1\le i<k .
\end{equation}
On fixed crossing windows \(\dot u^1\) converges weakly in time \(L^2\) by the interior derivative estimate and convergence of \(u^1\), and \(v\) converges strongly. Away from the crossing, sum the unit derivative bounds from \eqref{eq:sharp} against \eqref{eq:halfexp}. These tails are uniformly small. This proves \eqref{eq:jumpH} also when the cuts are moved within their respective gaps.
\subsection{The variation of the energy at each cut}

Let \(A_T=\kappa\ee^{-\nu T}\). Along this extraction, \eqref{eq:offset} gives
\begin{equation}\label{eq:marginal}
                  \alpha_j c_j\ee^{-\alpha_j L_j}=(1+o(1))A_T .
\end{equation}
Take the midpoint of each residence for the moment. On a residence of length \(D_1\) the base deviations there are \(O(\ee^{-\lambda D_1/2})\) and the field is \(O(\ee^{-\lambda D_1/4})\), also in product gradient norm by smoothing on adjacent units. Since \(D\mathsf E\) vanishes at a well, \(|F|\le K\ee^{-3\lambda D_1/4}\le K A_T^{3/8}\) at every midpoint. Using a nonzero \(d_i\) in \eqref{eq:jumpH} gives
\begin{equation}\label{eq:prede}
                   \delta=O(A_T^{3/8}),\qquad \delta T=o(1).
\end{equation}
For ordinary residences we retain the midpoint, and for a fast first entry use \eqref{eq:smallcut}. We claim that at these cuts
\begin{equation}\label{eq:phaseprice}
                F(\tau_j)/A_T\longrightarrow \alpha_j(d_j-d_{j-1}) .
\end{equation}

\textbf{Ordinary exponent.}
In \eqref{eq:halfexp} the product of the coefficient perturbation and \(J\) is now bounded by \(Kp_{3\lambda/2}\). Convolution gives \(K p_\lambda\). At this sharper exponent the term in \(\delta\) costs \(K\delta(1+D_1)\) times the weighted supremum, which is absorbable by \eqref{eq:prede}. Thus \(J=O_{\Hi}(p_\lambda)\). Its cutoff source, apart from the eigenvalue term, is bounded by \(K p_{2\lambda}\). The latter term contributes \(o(1)\) after scaling at the midpoint by \(\ee^{\lambda D_1/2}\), again by \eqref{eq:prede}. Project as in \eqref{eq:middle}. The limiting sources are those of the translated fields \eqref{eq:phasediff}, with zero fields at actual endpoints. By the tail coefficients of their derivatives,
\[
 \begin{aligned}
 \ee^{\lambda D_1/2}(Z^\vartheta(\tau_j)-(a,-p_a))&\longrightarrow L+R,\\
 \ee^{\lambda D_1/2}J(\tau_j)&\longrightarrow
                         -\lambda d_{j-1}L+\lambda d_j R .
 \end{aligned}
\]
The limits hold in product gradient norm by the unit-window argument following \eqref{eq:cross} and are uniform in \(\vartheta\). Taylor expansion of the first derivative costs at most \(K\snorm{Z^\vartheta-(a,-p_a)}\norm{Z^\vartheta-(a,-p_a)}\norm J\) beyond its Hessian term. By \eqref{eq:cross} the leading energy variation is
\[
        \ee^{-\lambda D_1}\lambda^2\om(L,R)(d_j-d_{j-1}).
\]
This gives \eqref{eq:phaseprice} by \eqref{eq:marginal}.

\textbf{Fast first entry.}
Use \(D_1=L_1\), \(\rho_1=\ee^{-\lambda D_1}\) in place of the symbol \(d_1\) in \eqref{eq:smallcut}, reserving \(d_1\) here for the first translation coefficient. Thus \(h=\rho_1\ee^{\lambda s}\), \(k_1=\rho_1\ee^{-\lambda s}\). By \eqref{eq:marginal} and \eqref{eq:prede},
\begin{equation}\label{eq:deltafast}
             \delta h/k_1=O(A_T^{3/8-\theta})=o(1).
\end{equation}
In \eqref{eq:unify} write
\[
 J'=\Hy_a J+V(t)J+U(t)J+(\delta Bv,0),\quad
 \norm V\le K\ee^{-6\lambda t},\qquad \norm U\le K\rho_1\ee^{\lambda t},
\]
where \(V=\Hy_\ell-\Hy_a\). The bound on the remaining operator follows from \eqref{eq:fastbound} for both base trajectories relative to their common entry. We show
\begin{equation}\label{eq:fastvar}
             \norm{J(t)}\le K\rho_1\ee^{\lambda t}\qquad (0\le t\le D_1).
\end{equation}
Let \(B_1=\max\ee^{-\lambda t}\norm{J(t)}/\rho_1\). If \(B_1\to\infty\), the projected backward identity as in \eqref{eq:backproj} gives
\[
 \norm{\ee^{-\lambda t}P_+J(t)/(B_1\rho_1)}
           \le K/B_1+K\ee^{-6\lambda t}+K\delta D_1 .
\]
For \(UJ\) use \(\int_0^{D_1}\norm J\,\de t\le K\) by \eqref{eq:halfexp}. For \(VJ\) and the eigenvalue term use the maximum bound itself. At bounded maximizing times the normalized limit is a field along the entry with zero initial state variation and zero growing coefficient, hence zero by \eqref{eq:jacexp}. At diverging maximizing times the distance from the right end still diverges. Translating and normalizing to norm one gives an entire field with vanishing \(P_+\) projection, excluded by \eqref{eq:line} as in Step 2 of Lemma~\ref{lem:finiteJ}. This proves \eqref{eq:fastvar}.

On initial windows \(J/\rho_1\) now converges to \(\lambda d_1\) times the field in \eqref{eq:reflect}. To verify the growing coefficient, integrate the \(P_+\) equation backwards, dividing by \(\rho_1\). The \(V\) term has the integrable left bound \(K\ee^{-6\lambda t}\). The \(U\) term has bound \(K\ee^{\lambda(t-D_1)}\) in the weighted integral by \eqref{eq:fastvar}. In the right coordinate its source before weighting converges to \((\Hy_{Z_1}-\Hy_a)d_1\dot Z_1\), since \(V\) tends to zero there. The endpoint minus the projected right integral thus gives the departing coefficient \(\lambda d_1R\) of \(d_1\dot Z_1\). The eigenvalue integral is \(O(\delta D_1)=o(1)\). This identifies the field uniquely by Lemma~\ref{lem:reflection}, and gives \(P_+J(s)/h\to\lambda d_1R\) by the same argument.

For the decaying and complementary projections the cutoff source is bounded by
\[
        K\big(\rho_1\ee^{-5\lambda t}+\rho_1^2\ee^{2\lambda t}
                                      +\delta\rho_1\ee^{\lambda t}\big).
\]
The first two terms are precisely the bounds used for \eqref{eq:twosizes}. For the last, the weighted \(P_-\) integral divided by the scale \(k_1\) at \(s\) is \(O(\delta\ee^{2\lambda s})=o(1)\) by \eqref{eq:deltafast}. Convolution with the faster kernel there gives \(O(\delta h)=o(k_1)\). Thus in product gradient norm, with \(S'=S_\ell(R)\),
\[
 \begin{aligned}
   Z^\vartheta(s)-(a,-p_a)&=h R_T^\vartheta+k_1 S'+o(k_1),&
                                      R_T^\vartheta&\longrightarrow R,\\
   J(s)&=h\widetilde R_T+k_1\lambda d_1 S'+o(k_1),&
                                      \widetilde R_T&\longrightarrow \lambda d_1R ,
 \end{aligned}
\]
where both growing vectors lie in \(\ran P_+\). We used again the estimates on adjacent units for the gradient upgrade. The Hessian vanishes on two growing vectors. Each mixed term therefore contributes \(\rho_1^2\lambda^2d_1\om(S',R)\) to leading order, and the Taylor error is \(O(h^3)=o(\rho_1^2)\). By \eqref{eq:alpha} and \eqref{eq:marginal}, \(A_T\sim\rho_1^2\lambda\om(S',R)\). This proves \eqref{eq:phaseprice} with \(\alpha_1=2\lambda\). The reflected part of the variation supplies one of the two equal mixed terms.

\subsection{Counting the eigenvalues and excluding a discrepancy}

Inserting \eqref{eq:phaseprice} in \eqref{eq:jumpH} at a nonzero component first shows that \(\delta/A_T\) is bounded. Along a subsequence where this ratio tends to \(\eta\), all the equations together give
\[
                      \mathsf Ld=\eta\mathsf M d,\qquad d\ne0 .
\]
Hence \(\eta>0\), excluding a discrepancy and any zero eigenvalue on such a sequence. For the \(k-1\) small eigenvalues take orthogonal eigenvectors and extract simultaneously. Their limiting vectors \(d\) are nonzero and mutually orthogonal in the \(\mathsf M\) inner product by \eqref{eq:l2modes}. They exhaust \eqref{eq:matrix}, and the ordered limits are therefore independent of extraction. This proves \eqref{eq:eig}. If there is a unique nondegenerate winner, any sequence with two distinct optimizers would admit a simultaneous extraction with the same winning profiles, already excluded. The spectrum statements applied to arbitrary extractions give individual coercivity for all sufficiently large horizons. This proves Theorem~\ref{th:curvature}.

There is a consequence for actual perturbations, uniform along each extraction of the theorem. If \(v\) is orthogonal to the \(k-1\) small eigendirections, then
\[
 J_T(x,u+v)-V_T(x)\ge c\norm v_{L^2_tU}^2
              \qquad\text{for }\norm v_{L^2_tU}\le c'
\]
with \(c,c'>0\) independent of the large horizon, by Lemma~\ref{lem:taylor}. For \(k=1\) there is no orthogonality condition. If in this last case there is only one itinerary, the bound applies to every control of sufficiently small total error for all sufficiently large \(T\). Otherwise a sequence with vanishing error would stay outside that input ball, contradicting \eqref{eq:profileLtwo} applied to the exact and approximate paths with the same entry and exit profiles.

\section{A fixed target with two globally competitive steady states}\label{sec:wells}

We turn to Theorem~\ref{th:application}. Even if two steady inputs have the same minimal cost, comparison with periods of arbitrary length and amplitude remains necessary. In this section we choose the parameter in \eqref{eq:family} and prove a lower bound for all such periods. We will then determine the direction of passage between the wells and verify the tail hypotheses.

\subsection{A scalar coordinate at the loss of positivity}

Write \(L_0=-\Delta+1\), \(h(s)=\sqrt{1+s^2}-1\), \(p^0=(\Lambda/\eps)N\). Since \(B^*N=0\), for \(\beta>0\) the running cost in \eqref{eq:family} satisfies
\begin{align}
 \ell(y,u)-\ell(0,0)
   &=\Psi(y,u)-\ip{p^0}{y'},\label{eq:shift}\\
 \Psi(y,u)&=\tfrac12\norm u^2+\tfrac\beta2\norm{Cy}^2
                  -\Lambda\int_\Omega N h(y) .\nonumber
\end{align}
Indeed the linear tracking term is \(\ip{p^0}{L_0y}\). We also use the right side of \eqref{eq:shift} with \(\beta=0\) as an auxiliary cost, retaining the terminal contribution. On a period this derivative has integral zero.

\begin{prop}\label{prop:periods}
There are \(\beta_0,\eps_0>0\) and a smooth positive \(\Lambda(\eps,\beta)\) for \(0\le\beta\le\beta_0\), \(0<\eps\le\eps_0\), such that the steady minimum of \(\Psi\) is zero. Its minimizing pairs are exactly \(S=\{(0,0),(a,u_a)\}\), with \(a<0\) in \(\Omega\), and
\begin{equation}\label{eq:wellsize}
    c\eps\le -u_a\le K\eps\ \text{on }\omega,\qquad \snorm a\le K\eps .
\end{equation}
As \((\eps,\beta)\to(0,0)\), \(-a/\eps\) converges uniformly to a function positive in the interior. For every \(P>0\) and every periodic response,
\begin{equation}\label{eq:periodest}
 \int_0^P\Psi(y,u)\,\de t\ \ge\
 c\eps^2\int_0^P \dist_{H\times U}\big((y,u),S\big)^2\,\de t
\end{equation}
with \(c>0\) independent of the period, \(\eps,\beta\) and the input. Both wells pass the strict frequency test, with adjoint for the cost in \eqref{eq:shift}. For \(\beta>0\), \(m=\ell(0,0)\), \(\rho=m\) and \(\A=\{a,0\}\).
\end{prop}

We prove this in three stages. First we need a quadratic estimate for a linear periodic response. Then we construct a curve of constrained steady pairs. Finally we control the deviations of any response from this curve at its time-dependent scalar coordinate.

For \(T_\nu=(L_0+\ii\nu)^{-1}B\), let \(P_\beta(\nu)=I+\beta T_\nu^*C^*C T_\nu\). Denote by \(d_\beta(\nu)\) the largest eigenvalue of the positive compact operator
\[
      P_\beta(\nu)^{-1/2}T_\nu^*N T_\nu P_\beta(\nu)^{-1/2}.
\]
With \(N\) also denoting multiplication, put
\[
 \Lambda_c=1/d_\beta(0),\qquad
 M_*=\beta C^*C-\Lambda_c N,\qquad Q_*(\nu)=I+T_\nu^*M_*T_\nu .
\]
These reference quantities depend on \(\beta\). For all small \(\beta\ge0\), the kernel of \(Q_*(0)\) is simple, the orthogonal complement has a uniform positive gap and
\begin{equation}\label{eq:loss}
                      Q_*(\nu)\ge c\min(1,\nu^2)I .
\end{equation}

Indeed at \(\beta=0\) the kernel of \(T_0^*NT_0\) as an integral operator is strictly positive and continuous on \(\overline\omega\times\overline\omega\), since \(\supp N\) is separated from \(\overline\omega\). A real maximizer of the Rayleigh quotient has one sign by comparison with its absolute value. Its absolute value is strictly positive on \(\overline\omega\) by the eigenvalue equation. Thus there cannot be two orthogonal real maximizers. For \(\xi\in\supp N,\eta\in\overline\omega\) the kernel \(G_\nu\) of \(T_\nu\) is the time Fourier transform of the Dirichlet heat kernel \(k(t,\xi,\eta)\) of \(L_0\) on \(t>0\). Suppressing the two spatial arguments gives
\[
 G_0^2-|G_\nu|^2=\int_0^\infty\!\!\int_0^\infty
       k(t)k(v)(1-\cos(\nu(t-v)))\,\de t\,\de v .
\]
This is positive for \(\nu\ne0\). It is at least \(c\nu^2\) uniformly near zero by restricting to two separated compact time intervals in \((0,\infty)\). Here we use positivity and continuity inside the domain and the Gaussian upper bound. Thus \(|G_\nu|\le(1-c'\nu^2)G_0\) near zero with a strict uniform loss also on each compact annulus. Apply the kernel comparison to the absolute value of the input in \(\norm{N^{1/2}T_\nu}\). This gives \(d_0(\nu)\le d_0(0)-c\nu^2\) near zero. For large frequencies \(\norm{T_\nu}\le(1+\nu^2)^{-1/2}\).

The simple eigenvalue and its vector depend smoothly on \(\beta,\nu\) near zero. This follows from the norm power series for the inverse square root and the implicit function theorem on the complement of the simple eigenspace, with one component fixed. The eigenvalue is even in \(\nu\) by conjugation, so \(d_0''(0)<0\) persists for small \(\beta\). The compact annulus and high frequency bounds persist as well. Conjugating by \(P_\beta^{1/2}\) proves \eqref{eq:loss} and continuity gives the transverse gap.

Choose a real unit vector \(U_*\) spanning \(\ker Q_*(0)\), continuing the positive orientation at zero. Define
\begin{equation}\label{eq:center}
 \begin{gathered}
 Y_*=T_0 U_*,\qquad p_*=L_0^{-1}M_*Y_*,\qquad U_*=-B^*p_*,
 \qquad d_*=\int_\Omega N Y_*^2,\qquad \chi=NY_*/d_*,\\
     c_3=-\tfrac12\ip{p_*}{Y_*^2}>0,\qquad
     c_4=\tfrac{\Lambda_c}{8}\int_\Omega N Y_*^4>0 .
 \end{gathered}
\end{equation}
For \(\beta=0\) we have \(Y_*>0,\ p_*<0\) in the interior by elliptic positivity. Thus \(d_*>0\), the two strict signs and a positive lower bound on \(U_*\) throughout \(\overline\omega\) persist by continuity in \(H^2\) of \(Y_*,p_*\). We have \(\ip\chi{Y_*}=1\).

For every linear periodic pair \(y'+L_0y=Bu\) put \(\xi(t)=\ip\chi{y(t)}\). Then
\begin{equation}\label{eq:move}
 \int_0^P(\norm u^2+\ip{M_* y}y)\,\de t
   \ge c\int_0^P\big(\norm{u-\xi U_*}^2+\norm{y-\xi Y_*}^2+|\xi'|^2\big)\,\de t .
\end{equation}
At one Fourier frequency write the input as \(v=t_0U_*+v^\perp\), \(v^\perp\perp U_*\). For small \(\nu\), the transverse gap, nonnegativity on \(U_*\) and the \(O(|\nu|)\) perturbation of the off-diagonal block give
\[
        \ip{Q_*(\nu)v}v\ge c\norm{v^\perp}^2-K\nu^2\norm v^2 .
\]
Combine a small multiple with \eqref{eq:loss} to control \(\norm{v^\perp}^2+\nu^2\norm v^2\). This controls the frequency contribution on the right of \eqref{eq:move}, since
\(|\ip\chi{T_\nu v}-t_0|\le K(\norm{v^\perp}+|\nu|\norm v)\)
with the scalar functional extended linearly. Away from zero use \eqref{eq:loss} and boundedness of \(T_\nu,\nu T_\nu\). Parseval now gives \eqref{eq:move}.
\subsection{Tuning the two steady values}

The functional \(\ip\chi y\) in \eqref{eq:move} is a convenient constraint for the steady problem. Near \((\xi,\eps,\Lambda)=(0,0,\Lambda_c)\) there is a smooth curve of constrained critical points \((Y(\xi),U(\xi))\), with additional unknowns \(\pi(\xi),\zeta(\xi)\), satisfying
\begin{equation}\label{eq:branch}
 \begin{aligned}
 L_0Y+\eps h(Y)&=BU,&\qquad \ip\chi Y&=\xi,\\
 (L_0+\eps h'(Y))\pi&=\beta C^*CY-\Lambda Nh'(Y)-\zeta\chi,&
 U&=-B^*\pi .
 \end{aligned}
\end{equation}
In fact the steady input-to-state map is smooth into \(\Op\) locally by elliptic inversion and \(H^2\hookrightarrow L^\infty\). At the base parameters the reduced Hessian of \(\Psi\) is \(Q_*(0)\) and the derivative of the constraint is \(b_0(v)=\ip\chi{T_0v}\), with \(b_0(U_*)=1\). The bordered derivative
\[
                    (v,l)\longmapsto (Q_*(0)v-l b_0^*, b_0(v))
\]
is invertible. Prescribe the constraint using \(U_*\), solve on \(\ker b_0\) by coercivity there, and then determine \(l\) by testing against \(U_*\). Coercivity on \(\ker b_0\) follows from the transverse gap and \(b_0(U_*)=1\). The implicit function theorem gives \eqref{eq:branch} uniformly for small \(\beta\). All unknowns vanish at \(\xi=0\). At \(\Lambda=\Lambda_c\) their derivatives in \(\xi\) there are \(Y_*,U_*,p_*,0\) for all small \(\eps\), since \(h'(0)=0\) and \(\pi(0)=0\).

Write \(\Phi(\xi)=\Psi(Y(\xi),U(\xi))=\xi^2 F(\xi,\eps,\Lambda)\). The factor \(F\) is smooth, since \(\Phi'=\zeta\) by \eqref{eq:branch}. We have \(F(0,\eps,\Lambda_c)=0\) and, at the base point,
\begin{equation}\label{eq:partials}
        F_\xi=0,\qquad F_\Lambda=-d_*/2,\qquad
              F_{\xi\eps}=c_3,\qquad F_{\xi\xi}=2c_4 .
\end{equation}
For \(F_\Lambda\) differentiate the quadratic coefficient at zero. The derivative of the tangent vector contributes zero by \(Q_*(0)U_*=0\). For the cubic term at \(\Lambda_c\), the cross term between the linear pair \(\xi(Y_*,U_*)\) and the remainder in the quadratic cost is
\[
         \xi\ip{p_*}{L_0Y-BU}=-\eps\xi\ip{p_*}{h(Y)} .
\]
Here the cost beyond its quadratic part is \(\Lambda_c\int N(Y^2/2-h(Y))\), starting in degree four. The coefficient of \(\xi^3\) is thus \(\eps c_3\). At \(\eps=0\) the branch is odd in \(\xi\) by uniqueness and the even cost. The quadratic cost of the remainder is \(O(\xi^6)\), and the fourth-order term is \(c_4\xi^4\). This proves \eqref{eq:partials}.

Solve \(F=F_\xi=0\) for \((\Lambda,\xi)\) by \eqref{eq:partials}. With the resulting \(\Lambda=\Lambda(\eps,\beta)\) and coordinate \(\xi_\eps\),
\begin{equation}\label{eq:tune}
 \Lambda=\Lambda_c+O(\eps^2),\qquad
 \xi_\eps=-\frac{c_3}{2c_4}\eps+O(\eps^2),\qquad
                 \Phi(\xi)\ge c\xi^2(\xi-\xi_\eps)^2
\end{equation}
in a fixed neighborhood of zero. The last bound follows from \(F_{\xi\xi}\ge c>0\). Both zero and \(\xi_\eps\) give critical points without constraint, of equal value zero. Put \(a=Y(\xi_\eps)\), \(u_a=U(\xi_\eps)\). Smoothness of the branch, including \(\pi\) in \(H^2\), and positivity on the actuator in \eqref{eq:center} give \eqref{eq:wellsize} and the asserted limit of \(-a/\eps\). Strict negativity in the interior follows by the maximum principle for the steady equation. The full adjoints at the two pairs are \(p^0\) and \(p^0+\pi(\xi_\eps)\), respectively, by \eqref{eq:shift} and \eqref{eq:branch}.
\subsection{A lower bound for periods of arbitrary amplitude}

We complete the proof of Proposition~\ref{prop:periods} by applying \eqref{eq:move} to a corrected linear pair. One scalar coordinate is important here. A line integral along the constrained curve will vanish over every period.

Choose \(\delta>0\) small enough that \([-2\delta,2\delta]\) lies in the branch interval. For \(Z=(Y,U,\pi)\), \(Z_*=(Y_*,U_*,p_*)\), extend the curve by multiplying \(Z-\xi Z_*\) by a smooth cutoff in \(\xi/\delta\) equal to one for \(|\xi|\le\delta\) and zero for \(|\xi|\ge2\delta\). Use the same letters after extension. We retain \(\ip\chi Y=\xi\), \(U=-B^*\pi\). With \(\sigma=\delta^2+\eps\), uniformly for \(0<\eps\le\delta^2\),
\begin{equation}\label{eq:branchbound}
 \norm{Z-\xi Z_*}\le K\sigma|\xi|,\qquad
 \norm{\partial_\xi Z-Z_*}\le K\sigma,\qquad
 \norm{L_0Y-BU}\le K\eps|\xi|.
\end{equation}
The first two bounds use \(H^2\) on \(Y,\pi\). They follow by smoothness, oddness at the reference parameters, \eqref{eq:tune} and the cutoff derivative bound \(K/\delta\) on its support. For the third use the common cutoff and \(|h(s)|\le |s|\).

For any nonlinear periodic pair set
\[
 \xi=\ip\chi y,\qquad w=y-Y(\xi),\qquad v=u-U(\xi),
\]
\[
 D_0=\int_0^P(\norm w^2+\norm v^2+|\xi'|^2)\,\de t,\quad
 D_1=\int_{|\xi|>\delta}\xi^2\,\de t .
\]
The state has \(L^2\) time derivative on the period, by heat regularity applied periodically with forcing \(Bu-\eps h(y)\). In particular \(\xi\) is absolutely continuous. For the deviations consider the form
\[
 \mathcal B(w,v,\xi')=\int_0^P
   \left[\tfrac12(\norm v^2+\ip{M_*w}w)+\xi'\ip{p_*}w\right]\,\de t .
\]
When \(y=w+\xi Y_*, u=v+\xi U_*\) form a linear periodic pair with \(\xi=\ip\chi y\), this is half the left side of \eqref{eq:move}. The pure \(\xi\) term vanishes. The cross term integrates to
\[
 \int_0^P \xi\ip{p_*}{L_0w-Bv}\,\de t
          =-\int_0^P \xi\ip{p_*}{w'+\xi'Y_*}\,\de t
          =\int_0^P\xi'\ip{p_*}w\,\de t .
\]

For our nonlinear pair \(w'+L_0 w=Bv-\xi'Y_*+E\), where
\[
 E= -\eps h(y)-L_0Y+BU-\xi'(\partial_\xi Y-Y_*),\qquad
       \norm E_{L^2_tH}\le K(\sigma\sqrt{D_0}+\eps\sqrt{D_1}).
\]
Indeed inside the cutoff the first three terms reduce to \(-\eps(h(y)-h(Y))\) for \(|\xi|\le\delta\). Elsewhere use \eqref{eq:branchbound}. Let \(r_0'+L_0r_0=E\) periodically. By Fourier series \(\norm{r_0}_{L^2_tH}+\norm{r_0'}_{L^2_tH}\le K\norm E_{L^2_tH}\), uniformly in \(P\). The linear periodic pair \(w+\xi Y_*-r_0,\ v+\xi U_*\) has coordinate \(\xi-\ip\chi{r_0}\). Its deviations and scalar velocity differ from \(w,v,\xi'\) in the product time \(L^2\) norm by at most \(K\norm E_{L^2_tH}\). Apply \eqref{eq:move} to this pair. The cost of replacing the arguments in either quadratic form is at most \(K(\sqrt{D_0}\norm E_{L^2_tH}+\norm E_{L^2_tH}^2)\). Young's inequality and small \(\sigma\) give
\begin{equation}\label{eq:mixed}
          \mathcal B(w,v,\xi')\ge c_5 D_0-K\eps^2 D_1,\qquad c_5>0.
\end{equation}

We now estimate \(\Psi\) pointwise in time. Write \(q_*(w,v)=\tfrac12(\norm v^2+\ip{M_*w}w)\).
For \(|\xi|\le\delta\) the linear terms at the branch point are
\begin{align*}
 \ip\pi{(L_0+\eps h'(Y))w-Bv}
  &=-\ip\pi{y'}-\eps\ip\pi{h(y)-h(Y)-h'(Y)w},
\end{align*}
by \eqref{eq:branch} and \(\ip\chi w=0\). Since \(0<h''\le1\) and \(\Lambda-\Lambda_c=O(\eps^2)\), even for large \(w\) we obtain
\begin{equation}\label{eq:pin}
 \Psi(y,u)\ge \Phi(\xi)+q_*(w,v)-\ip{\pi(\xi)}{y'}-K\eps\norm w^2 .
\end{equation}
For \(|\xi|>\delta\) the even convex function \(H_0(s)=s^2/2-h(s)\) is increasing on \(s\ge0\) and dominates \(c\min(s^4,s^2)\). As \(|\chi|\le K N\), Jensen's inequality applied to \(|y|\) with probability density \(N/\int N\) gives
\[
       \Lambda_c\int_\Omega N H_0(y)\ge c\min(\xi^4,\xi^2)
                                                \ge c_6\delta^2\xi^2 .
\]
In \(\Psi=q_*(y,u)+\Lambda_c\int N H_0(y)+(\Lambda_c-\Lambda)\int N h(y)\) the last term is bounded below by \(-K\eps^2(\norm w^2+\xi^2)\). We have \(|q_*(Y,U)|\le K(\eps+\sigma^2)\xi^2\), since its term on the linear pair is zero, its cross term with the remainder is \(\xi\ip{p_*}{L_0Y-BU}\), and \eqref{eq:branchbound} bounds the rest. The mixed term between the branch and the deviations is
\[
             -\ip\pi{y'}+\ip\pi{BU-L_0Y-\eps h(y)}
                         +\ip{M_*Y-L_0\pi}w .
\]
The last two terms have sum bounded in absolute value by \(K\eps\xi^2+K\sigma|\xi|\norm w\). Thus for every fixed \(\eta>0\) on \(|\xi|>\delta\),
\begin{equation}\label{eq:pout}
 \begin{split}
 \Psi(y,u)\ge {}&q_*(w,v)-\ip{\pi(\xi)}{y'}-(\eta+K\eps^2)\norm w^2\\
                &+\big[c_6\delta^2-K_\eta(\eps+\sigma^2)\big]\xi^2 .
 \end{split}
\end{equation}

Throughout the period we use one and the same \(\pi(\xi)\). The integral of
\(\ip{\pi(\xi)}{\partial_\xi Y(\xi)}\xi'\) is zero by a scalar primitive. Integration by parts in the remaining term gives
\[
     -\int_0^P\ip{\pi(\xi)}{y'}\,\de t
       =\int_0^P \xi'\ip{\partial_\xi\pi(\xi)}w\,\de t
       =\int_0^P \xi'\ip{p_*}w\,\de t+O(\sigma D_0).
\]
Combining \eqref{eq:mixed}--\eqref{eq:pout}, take \(\eta\) small relative to \(c_5\), then \(\delta\) small with \(K_\eta\delta^4\ll c_6\delta^2\), then \(\eps\) small. We obtain
\begin{equation}\label{eq:global}
 \int_0^P\Psi(y,u)\,\de t\ge c D_0+c\delta^2D_1+
                                    \int_{|\xi|\le\delta}\Phi(\xi)\,\de t .
\end{equation}
For steady inputs this proves the asserted global minimum and excludes any further well by \eqref{eq:tune}. On the inner interval \(\Phi(\xi)\ge c\eps^2\dist(\xi,\{0,\xi_\eps\})^2\), since the larger distance is at least \(|\xi_\eps|/2\). On the outer portion use \(D_1\). The Lipschitz bound \eqref{eq:branchbound} gives \eqref{eq:periodest}.

Small harmonic perturbations of either well in bounded directions stay near that pair. Applying \eqref{eq:periodest} to them as in Lemma~\ref{lem:harmonic} gives \(Q_e(\nu)\ge c\eps^2 I\) at \(e=a,0\) from the input term alone. This includes \(\beta=0\), using the linear observation term \(\ip{p^0}{L_0 y}\) in the auxiliary running cost and the full adjoints specified after \eqref{eq:tune}. For \(\beta>0\) we have \(\rho=m\). By the common time modulus for periods of small total excess in Section~\ref{sec:transitions}, \eqref{eq:periodest} implies that every critical phase lies in \(\{a,0\}\). Constant periods give the reverse inclusion. This proves Proposition~\ref{prop:periods}.

\section{Slow modes and entire trajectories in the two-well problem}\label{sec:modes}

For the rest of the construction we use the tuning in Proposition~\ref{prop:periods}. To compare the two time scales while the wells coalesce, we remove the large common part of the adjoints. Write \(Y=y\), \(R=p^0-p\), using \(R\) for the shifted variable in these sections. The equations for \(Z=(Y,R)\) are
\begin{equation}\label{eq:shifted}
 \begin{aligned}
  Y'+L_0Y+\eps h(Y)&=BB^*R,\\
  -R'+(L_0+\eps h'(Y))R&=\Lambda N h'(Y)-\beta C^*CY,\qquad u=B^*R .
 \end{aligned}
\end{equation}
The free terminal condition is \(R(T)=p^0\). Differences from a steady triple still have precisely the sign convention of \eqref{eq:sym}. The auxiliary running cost, including at \(\beta=0\), is
\begin{equation}\label{eq:jaux}
             j_\beta(y,u)=\tfrac12\norm u^2+\tfrac\beta2\norm{Cy}^2
                                   +\ip{L_0p^0}y .
\end{equation}
For \(\beta>0\) this equals \(\ell-m\). In shifted coordinates \eqref{eq:energy} reads
\begin{equation}\label{eq:shenergy}
 \mathsf E(Y,R)=\tfrac12\norm{B^*R}^2-\tfrac\beta2\norm{CY}^2
                 +\Lambda\int N h(Y)-\ip R{L_0Y+\eps h(Y)} .
\end{equation}
Both \eqref{eq:shifted} and \eqref{eq:shenergy} without the terminal condition extend smoothly to \(\eps=\beta=0\), with \(\Lambda=\Lambda_c(0)\). We will first distinguish the slow linear modes and then show that nonconstant entire connections must use them.

\subsection{The pair of small real eigenvalues}

For either well \(e\) write \(A=A_e,\ M=M_e\), using the adjoints after \eqref{eq:tune}. At \(\eps=0\) take \(A=L_0,\ M=M_*\) at the corresponding \(\beta\). Near \(s=0\) put
\[
        Q(s)=I+B^*(A-s)^{-1}M(A+s)^{-1}B.
\]
At \(\eps=0\) this agrees with \(Q_*(\nu)\) on \(s=\ii\nu\). By the transverse gap solve uniquely for \(v_s\in U_*+U_*^\perp\) such that \(Q(s)v_s=q(s)U_*\), with complex linear extension. This solution is analytic in \(s\). Since \(Q(s)^\top=Q(-s)\), the bilinear identity \(q(s)=\ip{v_{-s}}{Q(s)v_s}\) gives evenness. At the reference \(\eps=0\) we have
\begin{equation}\label{eq:double}
                     q(s)=-\kappa_*s^2+O(s^4),\qquad \kappa_*>0
\end{equation}
by \eqref{eq:loss} on the imaginary axis, since \(v_{-\ii\nu}=\overline{v_{\ii\nu}}\). The constants are uniform for small \(\beta\).

At either actual well \(A,M\) differ from these reference operators by \(O(\eps)\) in bounded perturbation norm. The strict test gives \(q(0)>0\). The implicit function theorem in \(s^2\) gives exactly two simple real roots \(\pm\lambda_e\) near zero. Elimination of the diagonal blocks of \(s-\Hy_e\) gives \(Q(s)\) on the input, with eigenvectors at these roots
\begin{equation}\label{eq:ev}
   E_s=(Y_s,R_s),\quad Y_s=(A+s)^{-1}Bv_s,\quad
    R_s=-(A-s)^{-1}M Y_s,\qquad B^*R_s=v_s .
\end{equation}
Inverting on the complement and then in the scalar component gives a resolvent pole of order one and rank-one residue at each root. No other roots or spectral points occur in a strip \(|\Rea s|\le2b\) for some fixed \(b>0\). Indeed \eqref{eq:loss} gives invertibility on compact parts of the imaginary axis away from zero at the reference. Use continuity there, with the uniform large-imaginary-part bound of \eqref{eq:line}. We may require \(\lambda_e<b/12\). The resolvent on \(\Rea s=\pm b,\pm b/2\) is uniformly bounded by \(K/(1+|\Ima s|)\). At fixed positive \(\eps\), the two projections and rates are continuous up to \(\beta=0\).

For clarity, the normalization of \(q\) gives
\begin{equation}\label{eq:rates}
       \lambda_e=\frac{c_3}{\sqrt{2c_4\kappa_*}}\eps+O(\eps^2),
                                                  \qquad e=a,0 .
\end{equation}
Indeed at \(\xi=0,\xi_\eps\), Taylor expansion about the double root of \(F\) in \eqref{eq:tune} gives \(\Phi''(\xi)=2c_4\xi_\eps^2+O(\eps^3)\). Put \(v=\partial_\xi U(\xi)\), \(b_e(k)=\ip\chi{A^{-1}Bk}\). Then \(b_e(v)=1\) and \(Q(0)v=\Phi''(\xi)b_e^*\) by differentiating the constrained stationarity at zero multiplier. The restriction to \(\ker b_e\) has a common gap by continuity. In the decomposition \(k=b_e(k)v+k_0\), \(k_0\in\ker b_e\), the quadratic form has no cross term. Applying the inverse form to \(U_*\) yields
\[
       1/q(0)=\ip{U_*}{Q(0)^{-1}U_*}
               =\frac{\ip{U_*}v^2}{\Phi''(\xi)}+O(1) .
\]
Since \(v=U_*+O(\eps)\), the expansion in \(s^2\) from \eqref{eq:double} with quadratic coefficient \(-\kappa_*+O(\eps)\) proves \eqref{eq:rates}.

Below \(\chi_*,Y_*,p_*,U_*,\kappa_*\) denote the reference quantities at \(\beta=0\), and \(\Lambda_*=\Lambda_c(0)\). The two vectors \(E_\pm=E_{\pm\lambda_e}\) converge in \(H^2\) to \(E_0=(Y_*,-p_*)\) as both parameters vanish. In particular \(\ip{\chi_*}{Y_{\pm\lambda_e}}>0\). The sign of the pairing is
\begin{equation}\label{eq:sig}
                         \om(E_-,E_+)<0 .
\end{equation}
To check it, extend the first two formulas in \eqref{eq:ev} off the roots. Then
\((\Hy_e-s)E_s=(-q(s)B U_*,0)\) with the reference vector at the corresponding \(\beta\). At the double limit write \(\Hy_*\) for the limiting operator. Differentiating at \(s=0\) gives \(\Hy_*E'_0=E_0\). Pairing the second derivative identity with \(E_0\) by \eqref{eq:sym} gives \(\om(E_0,E'_0)=-\kappa_*\), since \(B^*(-p_*)=U_*\). Thus \(\om(E_-,E_+)/(2\lambda_e)\to-\kappa_*\), proving \eqref{eq:sig}.
\subsection{Smallness of the shifted pair and a bound on fast tails}

Fix an initial sup bound \(K_1\). In this construction a solution bounded in \(\Hi\) on the whole line is also bounded in spatial sup norm, by the heat formulas on adjacent units and \eqref{eq:smooth}. Here \(|h(Y)|\le |Y|\) and \(|h'|\le1\). For rays with this initial bound, \eqref{eq:shifted} gives, by the two heat formulas and \(|h'|\le1\),
\[
       \snorm R\le K(1+\beta\snorm Y),\qquad
       \snorm Y\le K(K_1+\snorm R).
\]
These are space-time norms. The same estimates hold for bounded entire solutions, without the initial term. Absorbing for small \(\beta\) gives bounds independent of both parameters. On a finite optimum add \(K/\eps\) to the first bound, from the terminal condition. This gives a common bound at fixed \(\eps>0\), including on exits by starting arbitrarily far in their past.

For smoothing use the Hilbert space
\[
 X=\Dom(L_0^\gamma)\times\Dom(L_0^\gamma),\qquad
                    \max\{1/2,n/4\}<\gamma<1 .
\]
It embeds compactly into the product of \(C_0(\overline\Omega)\) spaces and into the product of \(\V\) spaces. For the sup bound integrate the heat estimate \eqref{eq:smooth} against \(t^{\gamma-1}/\Gamma(\gamma)\) for the inverse power. Compactness follows by factoring through a slightly smaller power. On smaller windows, pointwise bounds on the pair and sources in \(\Hi\) give compactness in \(C(X)\) by the heat formula with \(K t^{-\gamma}\) smoothing on unit intervals, first using a slightly larger power and then the time modulus. With a fixed smooth datum of the appropriate component this works up to an endpoint for that component.

At the double limit the only bounded entire solution of \eqref{eq:shifted} is zero. Let \(Y_m=\sup_t|Y(t,\cdot)|\), \(u_m=\sup_t|B^*R(t,\cdot)|\). By positivity and monotonicity of the odd function \(h'\),
\[
     Y_m\le L_0^{-1}Bu_m,\qquad
     u_m\le B^* L_0^{-1}\Lambda_*N h'(Y_m)
                 \le B^* L_0^{-1}\Lambda_*N L_0^{-1}Bu_m .
\]
For \(u_m\ne0\) the last inequality is strict throughout the actuator because \(L_0^{-1}Bu_m>0\) inside and \(h'(s)<s\) for \(s>0\). Pairing with \(U_*>0\) contradicts its eigenvalue one. Thus \(u_m=0\) and both equations give zero. By translation and compactness, for every small radius all bounded entire solutions are within that radius of zero in \(X\) when the parameters are sufficiently small. Every ray under consideration also lies there after some common time \(S_0\ge2\). Otherwise take parameters tending to zero and violating times tending to infinity on rays, or translate a violating entire solution. Both give a nonzero bounded entire limit.

These bounds allow us to exclude missing slow modes on whole connections and to control fast entries uniformly. In deviations \(Z_e\) from either shifted steady pair we have
\[
      Z_e'=\Hy_e Z_e+\cF_e(Z_e),\qquad
         \norm{\cF_e(Z_e)}\le K\snorm{Z_e}\norm{Z_e}
\]
with uniform constant on bounded ranges by \eqref{eq:shifted}. On a tail tending exponentially to a well with zero slow coefficient, \eqref{eq:rapid} and its proof apply up to exponent \(3b/2\) for each instance, since the wider strip is free of further spectrum. For a nonconstant bounded entire solution converging exponentially at \(+\infty\) this is impossible. Indeed \(\ee^{bt}Z_e\in L^2(\R;\Hi)\) in that case. Plancherel on \(\Rea s=-b\) gives
\[
      \norm{\ee^{bt}Z_e}_{L^2}\le K\snorm{Z_e}\norm{\ee^{bt}Z_e}_{L^2}
\]
with uniformly small \(\snorm{Z_e}\), since the wells also coalesce at zero in the shifted coordinates. Thus \(Z_e=0\). At \(-\infty\) use \(\Rea s=b\). In particular all tails of nonconstant connections between the wells have nonzero slow coefficients. Convergence to a well for a bounded entire pair already implies exponential convergence by Lemma~\ref{lem:tube}.

For a fast entry multiply by a time cutoff rising inside \([S_0,S_0+1]\) and use the same estimate on \(\Rea s=-b\). Only the term from the cutoff derivative remains after absorption, uniformly bounded since \(S_0\) is fixed. Hence
\begin{equation}\label{eq:ufast}
         \snorm{Z_e(t)}+\norm{\Hy_\ell(t)-\Hy_e}\le K\ee^{-bt},\qquad t\ge0 .
\end{equation}
To obtain the pointwise estimate, first propagate from points of small \(\Hi\)-norm on adjacent units using the time \(L^2\) bound and the two equations. Then smooth using these pointwise bounds on the sources. This order uses only integrability of \(t^{-n/4}\) near zero.

\subsection{A comparison for positive tails}

We give a variation of the frequency argument that detects the leading term of an ordered trajectory, even in the limit where the strict frequency gap closes. We will use it in the past of a free exit and in the future of a linearized problem.

Let \(A_\eta=L_0+\eta I\), \(P_\eta=(1-\eta)\Lambda' N\), for \(\eta>0\) small and \(\Lambda'\) either \(\Lambda_*\) or \(\Lambda(\eps,0)\) at fixed small \(\eps>0\). For sufficiently small \(\eta>0\) the equations
\begin{equation}\label{eq:poslin}
             w'+A_\eta w=BB^*r_1,\qquad -r_1'+A_\eta r_1=P_\eta w
\end{equation}
have solutions \(\ee^{\pm\mu_\eta t}E^\eta_\pm\) with \(\mu_\eta>0\) and both components strictly positive in the interior. For \(\Lambda'=\Lambda_*\) we have \(\mu_\eta\to0\), and for \(\Lambda'=\Lambda(\eps,0)\) we have \(\mu_\eta\to\lambda_0\) at that instance. Indeed \(\Lambda'\le\Lambda_*\) by strictness at zero for the auxiliary cost when \(\eps>0\). If \(\cT_\eta\) is the full-line forward response with \(A_\eta\), then
\begin{equation}\label{eq:positivegap}
          \norm{\cT_\eta^*P_\eta\cT_\eta}_{L^2\to L^2}
              \le(1-\eta)\Lambda'd_0(0)<1
\end{equation}
by heat domination and the frequency bound in Section~\ref{sec:wells}. Apply the scalar reduction \eqref{eq:double}--\eqref{eq:ev} with \(M=-P_\eta\), using \(q(0)>0\) by \eqref{eq:positivegap}. The input vectors converge to \(U_*\) as \((\eta,\eps)\to(0,0)\) uniformly on \(\overline\omega\) by \eqref{eq:ev} and elliptic regularity. Both resolvents in \eqref{eq:ev} are positive for real roots smaller in modulus than the first eigenvalue of \(A_\eta\). This proves the assertions.

Suppose a bounded nonnegative pair on a half-line satisfies both equations in \eqref{eq:poslin} with \(\ge\) in place of equality. On a past half-line assume its final second component dominates a positive multiple of the corresponding component of \(E^\eta_+\). On a future half-line assume its initial state dominates a positive multiple of the state component of \(E^\eta_-\). Then the pair dominates the indicated multiple of the mode decaying at the infinite end, measured from the finite endpoint. Indeed take the positive part of the input of the mode minus the given input and extend it by zero off the half-line, calling the result \(V\). It belongs to \(L^2\), since the mode decays and the given input is nonnegative. The two heat comparisons in succession give
\[
                       0\le V\le\cT_\eta^* P_\eta\cT_\eta V .
\]
Use boundedness at the infinite end to drop the initial or final homogeneous term there. By \eqref{eq:positivegap}, \(V=0\). The two comparisons then give the result for the pair. In our applications the finite-end domination follows from a positive-time Dirichlet heat image of a nonzero nonnegative function. On a ball such an image dominates a positive multiple of the first eigenfunction by the strong maximum principle and boundary point lemma. The eigenvectors just used vanish at the boundary and are \(C^1\) by elliptic regularity with bounded forcing.

\section{Which steady state supplies the free exit?}\label{sec:exit}

The exit determines which end of an ordered list can meet the free terminal condition. In \eqref{eq:shifted} this condition is positive and large in the second component. We first use the auxiliary cost to identify the sign on a terminal limit. We must then exclude a transition receding to the remote past, since such a transition would be invisible on fixed terminal windows.

\begin{prop}\label{prop:exit}
For every sufficiently small fixed \(\eps>0\) and then all sufficiently small \(\beta>0\) there is exactly one exit among the paths in Definition~\ref{def:profiles} when either well is allowed as the past limit. Its past well is zero and its departing coefficient is a positive multiple of \(E_+\) there. The exit satisfies the nondegeneracy condition of Section~\ref{sec:curvature}.
\end{prop}

\subsection{Limits at fixed nonlinearity}

Fix \(\eps>0\) in the range of Section~\ref{sec:modes}. All estimates in this section may depend on it. We consider finite optima from bounded initial states and exits as \(\beta\downarrow0\). The uniform bounds from \eqref{eq:shifted} and heat compactness apply up to the free end, since \(p^0\) converges smoothly. There is also a common integral bound
\begin{equation}\label{eq:exitd}
              \int \dist_{H\times U}((y,u),S)^2\,\de t\le K_\eps .
\end{equation}
For finite optima use the zero input to bound the value for \(j_\beta\) above, uniformly in time, by contraction to zero. Repeat the optimal input periodically. Its periodic state is uniformly bounded by the input bound and heat comparison. The two costs on the interval differ by a bounded amount by contraction in \eqref{eq:jaux}. Apply \eqref{eq:periodest} to the periodic pair, then use the time \(L^2\) bound on the state difference. For exits apply this to longer and longer suffixes starting near the past well.

Any terminal limit on \((-\infty,0]\) has optimal free suffixes for \(j_0\). Indeed compare with every fixed bounded input on a finite suffix and pass to the limit by \eqref{eq:jaux} and continuity of the state. Approximation gives the comparison for all \(L^2\) inputs. The two wells remain separated at fixed \(\eps\), and \eqref{eq:exitd} and the common time modulus imply convergence to one of them in the past. By compactness this holds also in spatial sup norm. The adjoint converges to its steady value by translating to the past and using uniqueness of the entire bounded response in its equation. Lemma~\ref{lem:tube} applies with the same proof for \(j_0\). Its constants can be uniform as \(\beta\to0\) by \eqref{eq:periodest} and the bounded coefficients. In particular limiting tails are exponential.

We also need the following exclusion of returns, uniform as \(\beta\to0\). There is no sequence of subarcs of such optima or exits with both endpoint states approaching the same well and a point a fixed positive distance in \(H\) from the two wells in between. Use the well of each instance in this assertion. If such subarcs existed, replace the input on them by that of the well and replay the suffix. The replacement costs \(o(1)\) on the subarc and changes the suffix cost by \(o(1)\), by contraction and the bounds in \eqref{eq:jaux}. Suffix optimality bounds the original subarc cost above by \(o(1)\). Its length has a positive lower bound by continuity uniformly on the windows considered. At a varying initial point near a well this follows also by direct comparison with the steady evolution using the input bound. Periodic repetition of the subarc input has an initial mismatch \(o(1)\), since the contraction factor is bounded away from one. Thus its cost per full period is at most \(o(1)\), contradicting \eqref{eq:periodest} and the uniform time modulus at the excursion. This proof uses comparisons in which the endpoint of the subarc is free to move.

\subsection{A sign comparison for the auxiliary cost}

Let \(g_t^0\) denote the free value for \(j_0\) and use the two wells at \(\beta=0\). For each well \(e\), \(g_t^0(e)\) decreases weakly in \(t\) by a steady wait and has a finite limit \(w_e^0\). For the lower bound one may clip inputs to a common interval \([-K_\eps,K_\eps]\). By heat comparison and boundedness of \(L_0p^0\), the change of the linear state term is bounded by a fixed multiple of the space-time \(L^1\) norm of the removed input. The saving in the control square dominates this for a sufficiently large cutoff. Periodic replay now gives the lower bound as for \eqref{eq:exitd}. Also \(g_t^0\) has a common \(H\)-Lipschitz constant by contraction. Any path from \(e\) tending to zero with convergent integrated \(j_0\)-cost \(L_-\) satisfies
\begin{equation}\label{eq:auxprice}
                             L_-\ge w_e^0-w_0^0 .
\end{equation}
Indeed append arbitrarily long nearly optimal suffixes after a fixed prefix, compare suffix values to those from zero, and then let the prefix length tend to infinity.

Take a terminal limit at \(\beta=0\), with input \(u\) and past well \(e\). On \([-l,0]\) replay \(u\) from \(e\), giving state \(y_l\) and cost \(g_l^0(e)+o(1)\) by suffix optimality and contraction. Split the input into \(u_+=\max(u,0)\) from zero and \(-u_-=\min(u,0)\) from \(e\), with states \(P_l\ge0\) and \(-A_l\le0\). Continue the latter with zero input for all positive times. Let \(L_+\) be the first cost to time zero and \(L_-\) the second cost to infinity. Then
\begin{align}
 g_l^0(e)+o(1)
 &\ge L_++L_-+\ip{p^0}{P_l(0)-y_l(0)}\nonumber\\
 &\ge g_l^0(0)+w_e^0-w_0^0+\ip{p^0}{P_l(0)-y_l(0)} .
                                                        \label{eq:splitend}
\end{align}
Indeed \(-A_l\le y_l\le P_l\) and \(h(P_l)+h(-A_l)\ge h(y_l)\) by evenness and monotonicity on the positive axis. The control squares add. In \eqref{eq:shift} the remaining \(\Psi\) on the future continuation is nonpositive and the initial pairings cancel. The terminal pairing in \eqref{eq:splitend} is exactly what remains. Use \eqref{eq:auxprice} for the second inequality.

The last pairing is nonnegative and tends to zero. But \(P_l-y_l\) has nonnegative initial state, potential between zero and two and source \(Bu_-\). Its contribution to the pairing from any fixed compact interval of negative times is bounded below by the integral there of \(\ip{B^*\ee^{(-t)(\Delta-2)}p^0}{u_-(t)}\). Strict positivity of the Dirichlet kernel implies \(u_-=0\) on the whole past. The bounded past state is therefore nonnegative, so its past well is zero. By \eqref{eq:shifted}, \(R\ge \ee^{(-t)(\Delta-2)}p^0\) on \(t<0\).

The departing coefficient at zero must be nonzero. Choose \(b'\) strictly between \(\lambda_0\) and \(2\lambda_0\) as in Lemma~\ref{lem:tails}. In \eqref{eq:poslin} take \(\Lambda'=\Lambda(\eps,0)\) and \(\eta>0\) with \(\mu_\eta<b'\). Far enough in the past,
\[
        \eps h(Y)\le\eta Y,\qquad
        \eps h'(Y)\le\eta,\qquad h'(Y)\ge(1-\eta)Y .
\]
Thus \((Y,R)\) is a nonnegative supersolution of \eqref{eq:poslin} on that past half-line. Its second component dominates a positive heat image at the finite cut. The comparison after \eqref{eq:positivegap} gives a positive lower bound of order \(\ee^{\mu_\eta t}\) as \(t\to-\infty\). This excludes the \(O(\ee^{b't})\) alternative in \eqref{eq:tails}. The coefficient is a positive multiple of \(E_+\) by nonnegativity and \(\ip{\chi_*}{Y_{\lambda_0}}>0\).
\subsection{Excluding a transition lost in the limit}

Suppose that along \(\beta_j\downarrow0\) exits have past well \(a_j=a_{\eps,\beta_j}\). Their terminal limit has past well zero by \eqref{eq:splitend}. Choose times \(b_j\to-\infty\) sufficiently slowly that \(Y_j(b_j)\to0\). Fix a small \(\delta>0\) with disjoint \(H\)-tubes of that radius around the two wells, small enough for Lemma~\ref{lem:tube} by common compactness. Let \(s_j\) be the first time the distance to \(a_j\) is \(\delta\). Thus \(s_j<b_j\), \(s_j\to-\infty\). We may choose the \(b_j\) so that \([2b_j,b_j]\) stays uniformly near zero by terminal convergence on expanding windows. Thus \(s_j<2b_j\) and \(b_j-s_j\to\infty\).

All points outside the two tubes on \([s_j,0]\) have bounded distance to \(s_j\) or to zero in time. Otherwise there would be a second such point receding from both ends. Choose cuts near wells far before \(s_j\), between the two points and after the second, using \eqref{eq:exitd}. The first well is \(a_j\), so the middle one must be zero by exclusion of returns at \(s_j\). The final one can be neither zero nor \(a_j\), again by exclusion of returns. The central interval is thus in the zero tube by the choice of \(b_j\). Before \(s_j\) the path stays in the \(a_j\) tube.

By Lemma~\ref{lem:tube} the translated paths at \(s_j\) converge on a subsequence to a nonconstant entire connection at \(\beta=0\) from \(a_{\eps,0}\) to zero. On \([s_j,0]\) there is a uniform two-end exponential estimate about zero. In \eqref{eq:middle}, with the actual \(\lambda_{0,j}\) of each instance, the two limiting coefficients are the arriving \(L\) of this connection and the departing \(R^+\) of the terminal limit. Both are nonzero by the whole-line argument before \eqref{eq:ufast} and the comparison following \eqref{eq:splitend}. The uniform version after \eqref{eq:cross} applies. Expanding \eqref{eq:shenergy} at the zero well at the midpoint gives
\begin{equation}\label{eq:lost}
     \ee^{\lambda_{0,j}(-s_j)}\mathsf E(Y_j,R_j)
               \longrightarrow \lambda_0\om(L,R^+)\ne0
\end{equation}
by simplicity and \eqref{eq:cross}. The energy of each exit is identically zero by its own past convergence to a well and constancy. This contradiction excludes exits from \(a\) for all sufficiently small positive \(\beta\).

All exits from zero have a uniform exponential estimate on the past half-line as \(\beta\downarrow0\) at fixed \(\eps\). Indeed a fixed-distance excursion receding to the past would have near-zero cuts before and after it, the latter from terminal convergence to a limit with past zero. This contradicts exclusion of returns. A visit near the other well would require such an excursion by continuity. Apply Lemma~\ref{lem:tube} on the resulting common tail. Thus in \eqref{eq:coeff} the cutoff sources admit a common integrable majorant after weighting, by the uniform improvement in Lemma~\ref{lem:tails}. The departing coefficients converge along every terminal extraction to the positive coefficients just proved. In particular all are positive in the orientation \eqref{eq:ev} for sufficiently small \(\beta>0\).

\subsection{Uniqueness and the linearized free end}

Existence of an exit follows from Theorem~\ref{th:profiles} at zero. We now compare any two exits using their input segment \(u_\theta\), \(0\le\theta\le1\), of convex combinations. The negative parts of all exit inputs are \(o(1)\) in space-time sup norm as \(\beta\to0\), uniformly by \eqref{eq:splitend}, compact terminal convergence and the common tail bound. The bounded past state \(Y_\theta\) therefore satisfies \(Y_\theta\ge-o(1)\). For its adjoint \(p_\theta\) with final data zero, the shifted component \(R_\theta=p^0-p_\theta\) is bounded below by \(-o(1)\) using the backward equation of \eqref{eq:shifted} and the uniform state bound. Consequently
\[
     f'(Y_\theta)\ge1-o(1),\qquad
        M_\theta=\beta C^*C-f''(Y_\theta)p_\theta
                               \ge-\Lambda(\eps,\beta)N-o(1).
\]

For the input difference \(v\), let \(w\) solve the forward linearization at \(Y_\theta\) from the infinite past with forcing \(Bv\). The second derivative of the integrated cost \eqref{eq:jaux} on this segment is
\begin{equation}\label{eq:exitstrict}
          \int_{-\infty}^0(\norm v^2+\ip{M_\theta w}w)\,\de t
                       \ \ge\ c_\eps\int_{-\infty}^0\norm v^2\,\de t .
\end{equation}
For the formula, both inputs decay exponentially in the past, as do the state and its variations by stability and the quadratic second variation source. Taylor estimates in the heat formula give convergence of difference quotients with these exponential majorants. Adjoint testing then has no past boundary term. For the inequality, dominate \(|w|\) by the full-line forward response of \(L_0-o(1)\) to \(B|v|\), extending by zero after time zero. By the calculation of \eqref{eq:loss}, the norm of the full-line response of \(L_0\) followed by \(N^{1/2}\) on time \(L^2\) is \(\sqrt{d_0(0)}\). The small constant shift perturbs this norm by \(o(1)\) by the resolvent identity. At fixed \(\eps\), \(1-\Lambda(\eps,0)d_0(0)>0\) by the strict test at zero for the auxiliary cost. This proves \eqref{eq:exitstrict}, and the bound applies to every \(L^2\) direction. The first derivative at both ends of the input segment is zero by stationarity. Thus the two exits agree.

Finally a bounded past Jacobi field at the exit with final second component zero decays exponentially at \(-\infty\). On the past tail repeat the proof of Lemma~\ref{lem:tube} with the coefficient differences from the well times the field as the small remainders. Boundedness permits sending the left endpoint to \(-\infty\). The input variation \(v=B^*r_1\) is therefore in \(L^2\). The component pairing of the field has derivative \(\norm v^2+\ip{M_Z w}w\) and vanishes at both ends. By \eqref{eq:exitstrict} we have \(v=0\), then \(w=0\) by stability and \(r_1=0\) by the final condition. This proves Proposition~\ref{prop:exit}.

Henceforth take \(0<\eps<\eps_0\) and \(0<\beta<\beta_0(\eps)\) so that Proposition~\ref{prop:exit} holds. We may decrease these bounds further, always keeping this order. Limits as both parameters vanish are taken within the resulting range.

Starting at \(a\), the unique ray is constant by Section~\ref{sec:profiles}, while the only exit comes from zero. Theorem~\ref{th:profiles} therefore supplies a calibrated crossing from \(a\) to zero. We obtain
\begin{equation}\label{eq:direction}
          d(a,0)=W(a)-W(0),\qquad d(0,a)>W(0)-W(a),\qquad
                   W(x)=d(x,0)+W(0)\quad(x\in H).
\end{equation}
The strict inequality is acyclicity, and the last equality follows from the triangle inequality and \eqref{eq:expansion}. To distinguish a strict score comparison from a tie we next show that each prescribed initial state has only one minimizing ray.

\section{The minimizing branch and uniqueness of the approach}\label{sec:center}

The relation \(d(a,0)=W(a)-W(0)\) puts the two wells in a definite order. We show how this global relation restricts the local trajectories near the coalescing steady states. We construct a two-dimensional surface for \eqref{eq:shifted}, prove that every minimizing approach is exponentially close to a motion on it, and use the sign of the interaction to select one branch on this surface.

\subsection{A surface at the double root}

At the reference \(\eps=\beta=0\) the operator \(\Hy_*\) has a double eigenvalue at zero with a single Jordan block. Indeed the kernel is simple by \eqref{eq:loss} and elimination. The pole has order at most two by \eqref{eq:double}, since the only singular scalar inverse in the elimination is \(1/q(s)\). The equation \(\Hy_*E'_0=E_0\) supplies the second vector. Let \(\Pi\) be the spectral projection at zero, \(Q_f=I-\Pi\), \(\mathcal C=\ran\Pi\), \(J_c=\Hy_*|_{\mathcal C}\). In \(\mathcal C\) use the basis
\[
        E_0,\qquad E_1=E'_0-\ip{\chi_*}{(E'_0)_y}E_0,\qquad
     J_c E_1=E_0,\quad \om(E_0,E_1)=-\kappa_* .
\]
Here the subscript \(y\) denotes the state component. We have \(J_c^2=0\).

The inverse transform on the imaginary axis of \((s-\Hy_*)^{-1}Q_f\), with the pole removed, is a kernel \(K_f\) satisfying
\begin{equation}\label{eq:compl}
 \norm{K_f(t)}_{X\to X}\le K\ee^{-b|t|},\quad
 \norm{K_f(t)}_{\Hi\to X}\le K(1+|t|^{-\gamma})\ee^{-b|t|},\quad t\ne0 .
\end{equation}
It has strong one-sided limits on \(X\) with jump \(Q_f\). To see this take \(\Hy_d=\operatorname{diag}(-L_0,L_0)\) and \(d>2b\), reducing \(b\) if needed. Subtract from the projected resolvent
\((s-\Hy_d)^{-1}-\Pi/(s+d)\).
The difference is holomorphic in \(|\Rea s|\le b\), and is \(O(|s|^{\gamma-2})\) from \(\Hi\) to \(X\) at high imaginary frequencies. Indeed the diagonal resolvent there is \(O(|s|^{\gamma-1})\) in this norm and \(O(|s|^{-1})\) on \(\Hi\). Use the resolvent identity and \((s-\Hy_*)^{-1}\Pi=\Pi/s+\Hy_*\Pi/s^2\). Shift the contour for the difference to \(\Rea s=\mp b\) and restore the two one-sided heat kernels and the finite-rank exponential. This proves \eqref{eq:compl}, the jump, and
\((\partial_t-\Hy_*)K_f=Q_f\delta_0\) in distributions.

Write \eqref{eq:shifted} as \(Z'=\Hy_*Z+F(Z)\). Modify the nonlinearity by a smooth cutoff in \(\norm Z_X^2/\eta^2\), equal to one for \(\norm Z_X\le\eta\) and zero for \(\norm Z_X\ge2\eta\). The Lipschitz constant of \(F:X\to\Hi\) can be made arbitrarily small by taking \(\eta\) and then the parameters small. Indeed \(F(0)=0\), \(F'(0)\to0\), and the higher derivatives are bounded on a fixed small ball by the embedding into continuous functions. With the cutoff fixed the derivatives through any fixed finite order are bounded uniformly in the small parameters.

For \(\xi_c\in\mathcal C\) solve
\begin{equation}\label{eq:centerint}
 \begin{aligned}
   \Pi Z_c(t)&=\ee^{tJ_c}\xi_c+
                 \int_0^t\ee^{(t-v)J_c}\Pi F(Z_c(v))\,\de v,\\
   Q_f Z_c(t)&=\int_\R K_f(t-v) F(Z_c(v))\,\de v .
 \end{aligned}
\end{equation}
On continuous paths with norm \(\sup_{t\in\R}\ee^{-\delta|t|}\norm{Z(t)}_X\), \(0<\delta<b\), the integral operators are bounded from the corresponding source space with values in \(\Hi\), by \eqref{eq:compl} and \(\ee^{tJ_c}=I+tJ_c\). Fix \(0<\delta<b/40\) and require contraction at the finitely many weights \(j\delta\), \(1\le j\le9\), as well as in the estimates below. The solution is unique and Lipschitz in \(\xi_c\). The map \(\psi(\xi_c)=Q_f Z_c(0)\) vanishes at zero and has arbitrarily small Lipschitz constant by the second equation. Translation and uniqueness imply \(Q_f Z_c(t)=\psi(\Pi Z_c(t))\).

We give details about smoothness since we will divide an energy by two double zeros approaching each other. The graph is \(C^6\) locally, with uniform bounds and continuous dependence of those derivatives on the parameters. Differentiate \eqref{eq:centerint} in successively larger weights. The first variational equation has the same integral operators with \(F'(Z_c)\) and is invertible after moving its integral term to the left by contraction at each listed weight. At order \(j\) the other terms are products of lower derivatives of total order \(j\), acted on by bounded derivatives of \(F\). They have weight \(j\delta\) by induction. The difference of solutions is bounded by the parameter or initial increment in weight \(\delta\). Subtracting the order \(i\) equations recursively gives the same Lipschitz estimate for the differences of the \(i\)-th variations in weight \((i+1)\delta\), since a difference in a coefficient or one factor costs one additional weight. For the difference quotient at order \(j\), Taylor remainders in the sources therefore tend to zero on compact intervals and are uniformly bounded in weight \(j\delta\) after division by the increment. They tend to zero in weight \((j+1)\delta\) by splitting off the tails. Applying the bounded linearized inverse proves differentiability in that weight and hence at time zero. The same argument includes parameter derivatives, with a pure bounded parameter source counted at weight \(\delta\). At the reference the graph is tangent to \(\mathcal C\), since \(F'(0)=0\), and odd by the reference equations and uniqueness.

The paths on the graph solve the equations in distributions by \eqref{eq:compl}. Their central projection solves a smooth ordinary differential equation, so the full graph path is differentiable in \(X\). The evolution implies membership in the operator domain with continuous \(\Hy_*\) image in \(\Hi\). These facts justify restricting \eqref{eq:shenergy} to the unmodified part of the graph.

\subsection{Tracking solutions on a half-line}

We need estimates for existing half-line solutions, including their differences and their bounded variations. A solution of the modified system on \(t\ge0\) bounded in the norm with weight \(\ee^{-\delta t}\) satisfies
\begin{equation}\label{eq:fut}
 Q_f Z(t)=K_f(t)Q_f Z(0)+\int_0^\infty K_f(t-v)F(Z(v))\,\de v,\quad t>0 .
\end{equation}
Indeed extend the complementary part by zero for \(t<0\) and include its jump as a delta source. Invert on a line \(\delta<\Rea s<b\) on the complementary space, or first cut at a finite right endpoint and let its remote jump term vanish by \eqref{eq:compl}. The analogous two remote jump terms vanish on the whole line for bounded entire solutions. Thus all sufficiently small entire solutions, including the wells, lie on \eqref{eq:centerint}. On the half-line use \eqref{eq:fut} and the first equation in \eqref{eq:centerint} with the actual initial projection. For two solutions, by the contraction bounds,
\begin{equation}\label{eq:futlip}
 \sup_{t\ge0}\ee^{-\delta t}\norm{Z^1(t)-Z^2(t)}_X
                            \le K\norm{Z^1(0)-Z^2(0)}_X .
\end{equation}

For each small bounded half-line solution \(Z\) there is a graph solution \(\widehat Z\) with \(D=Z-\widehat Z\) satisfying
\begin{align}
 \sup_{t\ge0}\ee^{bt/2}\norm{D(t)}_X&\le K\norm{Z(0)}_X,\nonumber\\
 \sup_{t\ge0}\ee^{bt/3}\norm{D^1(t)-D^2(t)}_X
             &\le K\norm{Z^1(0)-Z^2(0)}_X .\label{eq:track}
\end{align}
For the construction set \(G_D=F(Z)-F(Z-D)\) and solve
\begin{equation}\label{eq:trackint}
 \begin{aligned}
   \Pi D(t)&=-\int_t^\infty\ee^{(t-v)J_c}\Pi G_D(v)\,\de v,\\
   Q_f D(t)&=K_f(t)\big[Q_f Z(0)-\psi(\Pi Z(0)-\Pi D(0))\big]
                    +\int_0^\infty K_f(t-v)G_D(v)\,\de v .
 \end{aligned}
\end{equation}
Use the right limit at zero. These equations are a contraction in the first norm of \eqref{eq:track} by \eqref{eq:compl} and the small Lipschitz constants of \(F,\psi\). This proves the first estimate. Subtraction shows that \(Z-D\) and the graph motion starting at central value \(\Pi Z(0)-\Pi D(0)\) have the same central initial data and the same \(K_f(t)\psi\) term in \eqref{eq:fut}. Uniqueness by contraction with weight \(\ee^{-\delta t}\) identifies them. For the second estimate subtract two copies of \eqref{eq:trackint}. The source difference is bounded by a small constant times \(\norm{D^1-D^2}_X\) plus \(K\norm{Z^1-Z^2}_X\norm{D^2}_X\), by the bounded second derivative. Use \eqref{eq:futlip} and the first estimate of \eqref{eq:track}, and absorb with weight \(\ee^{bt/3}\). For paths sufficiently small on the half-line the whole tracked motion stays in the unmodified neighborhood.

There is a corresponding linear assertion. For a bounded Jacobi field \(J\) on this part with \(J(0)\in X\), there is a bounded field \(\widehat J\) tangent to the graph along \(\widehat Z\), with
\begin{equation}\label{eq:ltrack}
      \norm{J(t)-\widehat J(t)}_X\le K\ee^{-bt/3}\norm{J(0)}_X .
\end{equation}
In fact \(J\) is bounded in \(X\) by heat smoothing and has the bound of \eqref{eq:futlip} with \(J\) in place of the difference, by inversion with source \(F'(Z)J\). Solve for \(D_J\) by \eqref{eq:trackint} using in place of \(G_D\) and the initial bracket
\[
 \begin{split}
 &F'(\widehat Z)D_J+\big(F'(Z)-F'(\widehat Z)\big)J,\\
 &Q_fJ(0)-\psi'(\Pi\widehat Z(0))\big(\Pi J(0)-\Pi D_J(0)\big).
 \end{split}
\]
The inhomogeneous term in the source is at most \(K\ee^{-(b/2-\delta)t}\norm{J(0)}_X\) by \eqref{eq:track}. The contraction with weight \(\ee^{bt/3}\) gives the bound for \(D_J\). Subtraction identifies \(J-D_J\) with the linearization of \eqref{eq:centerint} at the given central motion with initial central variation \(\Pi(J(0)-D_J(0))\), again by uniqueness in the growth norm. This proves \eqref{eq:ltrack}. On an entire small solution, a bounded entire field is already tangent to the graph by the linearized whole-line formula with both remote ends sent to infinity.
\subsection{The zero-energy curves and their orientation}

Use coordinates \(q=\ip{\chi_*}Y\) and \(v\) equal to the coefficient of \(E_1\) in \(\Pi Z\). Their Jacobian on the tangent basis at the reference origin is the identity. Write \(\mathcal Z(q,v)\) for the local parametrization, \(H_c=\mathsf E\circ\mathcal Z\), \(D_c=-\om(\mathcal Z_q,\mathcal Z_v)>0\). The Hamiltonian identity gives
\[
                    D_c q'=(H_c)_v,\qquad D_c v'=-(H_c)_q .
\]
At the reference origin \((H_c)_{vv}=\kappa_*>0\) by \eqref{eq:cross} and \(J_c E_1=E_0\). The two second derivatives involving \(q\) vanish. Solve \((H_c)_v(q,v_0(q))=0\), and let \(H_0(q)=H_c(q,v_0(q))\). The two wells are equilibria of energy zero, with \(q\)-coordinates \(q_a=\ip{\chi_*}a<0\) and zero. Thus \(H_0,H_0'\) vanish at both.

At the reference \(\mathcal Z(q,v_0(q))=q E_0+O_X(q^3)\) by oddness and the vanishing mixed Hessian. The quadratic energy pairs \(E_0\) to zero with every vector. By \eqref{eq:shenergy},
\[
            H_0(q)=-\tfrac{\Lambda_*}{8}\int N Y_*^4\, q^4+O(q^6)
                                \quad\text{at }\eps=\beta=0 .
\]
It follows that uniformly on a fixed small neighborhood
\begin{equation}\label{eq:factor}
 H_c(q,v)=(v-v_0(q))^2D(q,v)-q^2(q-q_a)^2G(q),\qquad D,G\ge c>0 .
\end{equation}
For \(D\) use Taylor's integral formula in \(v\). Divide \(H_0\) first by \(q^2\) by Taylor integration about zero. For \(\eps>0\) the quotient and its derivative vanish at \(q_a\). Divide again by \((q-q_a)^2\) by the same integral formula. These operations give uniform \(C^1\) bounds and continuity through the double limit by the smoothness just proved. The negative of the second quotient is positive there by the quartic coefficient. This establishes \eqref{eq:factor} without estimates involving an inverse power of the separation.

Let \(\zeta=(v-v_0(q))\sqrt{D(q,v)}\). Then \(\zeta_v\ge c>0\), and at energy zero
\begin{equation}\label{eq:twobranches}
            \zeta^2=q^2(q-q_a)^2G(q),\qquad q'=2\zeta\zeta_v/D_c .
\end{equation}
Distinct branches meet only at the equilibria, which cannot be reached in finite time by a nonconstant graph motion. The calibrated crossing from \(a\) to zero in \eqref{eq:direction} lies on the graph by smallness of entire solutions and has zero energy. Consequently it increases in \(q_a<q<0\) and is unique up to translation. Its two slow coefficients are nonzero by Section~\ref{sec:modes}, positive on departure from \(a\) and negative on arrival at zero by projection on \(\chi_*\). A bounded Jacobi field along this crossing is tangent to the graph. Its energy variation is constant and zero, since the base converges to a critical point and the field is bounded in \(X\). The restricted energy level is regular at every finite point of the crossing, so this tangent is a multiple of the velocity there. Uniqueness of the linearized graph equation gives the same multiple for all time. This verifies the crossing condition in Theorem~\ref{th:curvature}.

Fix \(K_1=4K_0+2\) as the enlarged initial bound. After one common time \(S_0\) every ray lies in the small ball for \eqref{eq:track}. Measure time in that formula from \(S_0\). Each tracked graph motion approaches the same well as the ray and has zero energy. For \(q<q_a\) its velocity must be positive and for \(q>0\) negative by convergence. In the gap a decreasing motion would approach \(q_a\) from above. There the right side on either branch in \eqref{eq:twobranches} has Lipschitz constant at most \(K|q_a|\), so
\[
          q(t)-q_a\ge(q(0)-q_a)\ee^{-K|q_a|t}.
\]
Take parameters small enough that \(K|q_a|<b/3\). The same strictly positive displacement to leading order holds for the tracked ray by \eqref{eq:track}. Its incoming slow coefficient at \(a\) must therefore be positive. Vanishing is excluded by \eqref{eq:ufast}, and the sign follows from \(\ip{\chi_*}{Y_{-\lambda_a}}>0\).

This orientation is impossible. Join just that entry to the calibrated crossing from \(a\) to zero by the construction of \eqref{eq:plus}. Both slow coefficients are positive multiples of their oriented eigenvectors, so \eqref{eq:sig} gives a strictly negative correction. The cost of the joined path from \(x\) tending to zero would be strictly less than \(W(x)-W(0)=d(x,0)\) by \eqref{eq:direction} and calibration, contrary to \eqref{eq:lsc}. This argument uses only the ordinary join at this one well.

All minimizing rays therefore track the graph over \(q\) specified by
\begin{equation}\label{eq:chosen}
           \zeta=-q|q-q_a|\sqrt{G(q)},\qquad
           q'=-q|q-q_a|\,d_c(q),\qquad
           d_c=2\sqrt G\,\zeta_v/D_c
\end{equation}
where the last expression is evaluated on that graph. The function \(d_c\) is uniformly positive, bounded and Lipschitz. The graph itself is uniformly Lipschitz into \(X\). On the small range chosen, the velocity is Lipschitz with constant \(\gamma_0<b/3\) and has upper slope at most \(K|q_a|\). Indeed outside the gap the derivative of \(-q|q-q_a|\) is negative of size at least \(c(|q|+|q_a|)\) and the contribution from the derivative of \(d_c\) has size at most \(K|q|(|q|+|q_a|)\). Inside use \(|q|\le |q_a|\). These estimates apply almost everywhere and hence to secants. For two such motions order is preserved and
\begin{equation}\label{eq:slowdiff}
 \ee^{-\gamma_0t}|q^1(0)-q^2(0)|
       \le |q^1(t)-q^2(t)|
       \le \ee^{K|q_a|t}|q^1(0)-q^2(0)|.
\end{equation}

Figure~\ref{fig:curves} shows why the direction on the interval between the wells matters. For \(q_a<0\) set
\begin{equation}\label{eq:rescaled}
       X_1=q/|q_a|,\qquad X_2=\zeta/(q_a^2\sqrt{G(q)}) .
\end{equation}
On the surface, the zero-energy level in \eqref{eq:twobranches} is \(X_2=\pm X_1(X_1+1)\). The sign of \(X_2\) gives the sign of \(\dot X_1\). Substitution of \eqref{eq:chosen} into \eqref{eq:rescaled} gives the solid branch \(X_2=-X_1|X_1+1|\). Between the wells both arcs converge forward to a well, but only the upper arc belongs to this branch. The coordinates in \eqref{eq:rescaled} describe motions on the surface. A minimizing ray can differ from its motion on the solid branch by the error in \eqref{eq:track}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=6.6cm,y=5.5cm,font=\small,
    flow/.style={postaction={decorate},decoration={markings,
           mark=at position .53 with {\arrow{Latex[length=2.65mm,width=2.05mm]}}}},
    chosen/.style={inkblue,line width=1.35pt,flow},
    other/.style={ochre,line width=1.05pt,dashed,flow}]
   \draw[black!65,-Latex] (-1.3,-.44)--(-1.3,.47) node[left,black] {\(X_2\)};
   \draw[black!65,-Latex] (-1.3,0)--(.40,0) node[right,black] {\(X_1\)};
   \foreach \yy/\lab in {.25/{\tfrac14},-.25/{-\tfrac14},0/{0}}{
     \draw (-1.32,\yy)--(-1.3,\yy);
     \node[anchor=east] at (-1.325,\yy){\(\lab\)};
   }
   \draw (-.5,.013)--(-.5,-.013) node[below]{\(-\tfrac12\)};
   \draw[other] (-1,0) .. controls (-1.1,-.1) and (-1.2,-.23) .. (-1.3,-.39);
   \draw[other] (0,0) .. controls ({-1/3},{-1/3}) and ({-2/3},{-1/3}) .. (-1,0);
   \draw[other] (0,0) .. controls (.1,.1) and (.2,.23) .. (.3,.39);
   \draw[chosen] (-1.3,.39) .. controls (-1.2,.23) and (-1.1,.1) .. (-1,0);
   \draw[chosen] (-1,0) .. controls ({-2/3},{1/3}) and ({-1/3},{1/3}) .. (0,0);
   \draw[chosen] (.3,-.39) .. controls (.2,-.23) and (.1,-.1) .. (0,0);
   \fill (-1,0) circle[radius=1.9pt] (0,0) circle[radius=1.9pt];
   \node at (-1,-.095) {\(-1\)};
   \node at (0,-.095) {\(0\)};
   \node[inkblue] at (-.5,.34) {\(a\to0\)};
   \node[ochre] at (-.5,-.34) {\(0\to a\)};
\end{tikzpicture}
\caption{Zero energy in \eqref{eq:rescaled} for \(-1.3\le X_1\le0.3\). Arrows show forward time and solid lines mark the branch selected in \eqref{eq:chosen}.}\label{fig:curves}
\end{figure}

\subsection{Recovering the initial adjoint from the initial state}

The upper slope in \eqref{eq:slowdiff} tends to zero at coalescence. This permits a comparison with the nonnegative quadratic form in Lemma~\ref{lem:halfline}. We give the argument for both differences of rays and bounded Jacobi fields along a ray.

For a difference \(J=Z^1-Z^2\), \eqref{eq:track} and \eqref{eq:slowdiff} give
\begin{equation}\label{eq:growth}
             \norm{J(S_0+t)}_X\le K\ee^{K|q_a|t}\norm{J(S_0)}_X,\qquad t\ge0 .
\end{equation}
In fact the initial central difference is bounded by the right side at \(t=0\) by \eqref{eq:track}. For a bounded Jacobi field use \eqref{eq:ltrack}. If the graph path is nonconstant, the bounded tangent field there has zero energy variation and hence lies along the smooth branch at every finite time. Its scalar component obeys the linearization of \eqref{eq:chosen}, with the same upper slope bound. If the path is constant, the two-dimensional tangent plane is invariant for the linearization, whose restriction tends to \(J_c\). Its two eigenvalues must be \(\pm\lambda_e\) by the strip result and simplicity, since the tangent equation is the restriction of the full equation. A bounded tangent field then decays by the scalar exponential on the stable line. This proves \eqref{eq:growth} for both types of \(J\), without differentiating the selected graph at a corner.

We claim, in either case,
\begin{equation}\label{eq:initiallip}
             \max_{0\le t\le S_0+1}\norm{J(t)}\le K\norm{J_y(0)} .
\end{equation}
If this fails along parameters tending to zero, divide by the maximum on the left. The normalized initial state tends to zero. On \([0,S_0+1]\) the sources for the two heat equations are bounded in \(H\), since \eqref{eq:shifted} has bounded coefficients on the common range. Smoothing at \(S_0\) bounds the normalized \(X\)-norm there. Thus \eqref{eq:growth} gives bounds on any longer fixed window. In particular compactness holds also at \(S_0+1\), by smoothing from later times for the second component, and up to time zero in \(H\) using convergence of the first initial component. Take a limit on fixed windows. It is nonzero by normalization, bounded on the whole future since \(q_a\to0\), and satisfies
\begin{equation}\label{eq:limitlin}
     w'+L_0w=BB^*r_1,\qquad -r_1'+L_0r_1=K(t,\cdot)w,\qquad
                         0\le K(t,\cdot)\le\Lambda_* N .
\end{equation}
For differences the coefficient is \(\Lambda_*N\) times the secant of \(h'\) between the two limiting states, extended by \(h''\) on the diagonal. For a field use the derivative itself. To pass to the limit, extract the base states on positive windows, omitting an arbitrarily short initial time in the source integrals by uniform boundedness. Extending \(K\) by \(\Lambda_* N\) before zero, \eqref{eq:nonneg} holds with \(M=-K\) by \eqref{eq:loss}. Lemma~\ref{lem:halfline} with \(q=-r_1\) and \(w(0)=0\) gives zero, a contradiction. This proves \eqref{eq:initiallip}.

It follows that every ray from the enlarged ball is unique and has no nonzero bounded Jacobi field with zero initial state component. Indeed \eqref{eq:initiallip} and \eqref{eq:growth} give both conclusions directly. The map
\begin{equation}\label{eq:sigma}
          \sigma(x)=\ip{\chi_*}{\widehat Y(0)}
\end{equation}
is Lipschitz in the \(H\) metric with a common constant, where \(\widehat Y\) is the state of the graph motion tracking the unique ray from time \(S_0\). This uses smoothing at \(S_0\) for the difference bounded by \eqref{eq:initiallip}, and \eqref{eq:track}. A well tracks itself, so \(\sigma(a)=q_a\), \(\sigma(0)=0\).

\section{The selection thresholds and the time of passage}\label{sec:tails}

The scalar coordinate \(\sigma\) in \eqref{eq:sigma} determines both the first well and whether the entry has a slow tail. We now verify the reflection condition, locate the two thresholds along changes of spatial mean and deduce the results for exact finite-horizon minimizers.

\subsection{The first coefficient and its reflection}

By \eqref{eq:chosen}, the unique ray approaches \(a\) if and only if \(\sigma(x)\le q_a\). It is fast exactly when \(\sigma(x)\in\{q_a,0\}\). Indeed the graph motion is then constant and \eqref{eq:track} is faster than the slow rate. Otherwise its distance in \(q\) from its limiting well is bounded below by a positive multiple of \(\ee^{-\gamma_0 t}\) by \eqref{eq:slowdiff}. It cannot be canceled by the error in \eqref{eq:track}, and \eqref{eq:ufast} excludes a vanishing coefficient. Projection on \(\chi_*\) therefore identifies the sign of the incoming coefficient as negative below \(q_a\) and between \(q_a\) and zero, positive above zero.

For a fast entry the strip and uniqueness requirements of Assumption~\ref{ass:tails} follow from Sections~\ref{sec:modes} and \ref{sec:center}. We prove
\begin{equation}\label{eq:opposite}
       S_\ell(E_+)=s_\ell E_-,\qquad s_\ell\longrightarrow-1
                  \quad\text{uniformly as }(\eps,\beta)\to(0,0)
\end{equation}
for fast entries from the prescribed ball. This gives a strictly positive correction at either fast threshold by \eqref{eq:sig}.

Take the field in \eqref{eq:reflect} for \(R=E_+\), and divide by \(\sup_{t\ge0}\ee^{-\lambda t}\norm{J(t)}\). Denote the normalized field again by \(J\). Uniformly for \(t\ge1\),
\[
      J(t)=c_+\ee^{\lambda t}E_++c_-\ee^{-\lambda t}E_-+O_{\Hi}(\ee^{-bt/2}).
\]
Indeed use the proof of \eqref{eq:jacexp} with initial line \(b/2\), final line \(-b/2\), and the bound \eqref{eq:ufast}. The source after cutoff is \(O_{\Hi}(\ee^{-(b-\lambda)t})\). The two line bounds are uniform although the angle between the eigenvectors tends to zero. The coefficients are separately bounded by first multiplying by \(\ee^{-\lambda t}\) and sending \(t\) to infinity, and then using the formula at \(t=1\).

All fixed-window limits of these fields vanish by the proof of \eqref{eq:initiallip}. Indeed the initial state component is zero and normalization gives a bounded limiting field on the whole future since \(\lambda\to0\), so \eqref{eq:limitlin} and Lemma~\ref{lem:halfline} apply directly. Extract limiting coefficients. Since \(E_\pm\to E_0\), their limiting sum times \(E_0\) has norm at most \(K\ee^{-bt/2}\) at every fixed \(t\ge1\), hence the sum is zero. They cannot both vanish, since the expansion would then bound the weighted norms by less than \(1/2\) off a common compact interval for large indices, and compact convergence gives the same inside. This proves \eqref{eq:opposite} by taking the ratio. No uniform lower bound on the angle of the two eigenlines was used.

\subsection{Strict change under a positive shift}

We will show that for a fixed \(C_0\ge1\) and \(1\le v\le C_0\) almost everywhere there is \(c>0\) such that
\begin{equation}\label{eq:increase}
        \sigma(x+h_1 v)-\sigma(x)\ge c h_1\qquad (h_1>0)
\end{equation}
whenever both data lie in the enlarged ball, after reducing the parameter range. This gives a common transverse direction to the two level sets.

First, every bounded solution of \eqref{eq:limitlin} with \(w(0)\ge0\) has \(w,r_1\ge0\). For this claim let \(\cT\) be the full-line forward response for \(L_0\) and put \(\mathsf P=\cT^*\Lambda_*N\cT\). This positive-kernel operator is self-adjoint on time \(L^2\), with \(I-\mathsf P\ge0\) by \eqref{eq:loss}. Its operator kernel \(\mathsf P(t,s)\) has norm at most \(K\ee^{-c|t-s|}\) by integrating the two stable heat bounds. Thus it acts also on bounded paths. For \(V=(B^*r_1)_-\) on positive times, extended by zero into the past, forward comparison gives \(w_-\le\cT V\) on the future. Backward comparison gives \(0\le V\le\mathsf P V\) on the whole line.

Here \(V\) need only be bounded in time, and the norm bound need not be strict. Choose \(0\le\chi_l\le1\) equal to one up to \(l\), zero after \(2l\), Lipschitz with constant \(K/l\). By the inequality and symmetry,
\begin{align}
 0\le\ip{(I-\mathsf P)\chi_l V}{\chi_l V}_{L^2}
 &\le \tfrac12\iint_{\R^2}(\chi_l(t)-\chi_l(s))^2
              \ip{V(t)}{\mathsf P(t,s)V(s)}\,\de t\,\de s
 \le K/l .\label{eq:cutpos}
\end{align}
The last bound uses that at least one time lies in \([0,2l]\) and that \(|t-s|^2\ee^{-c|t-s|}\) is integrable in the lag. Pair \(\chi_l V\) with a nonnegative nonzero input supported in \([-1,0]\), using the \(I-\mathsf P\) form. By Cauchy--Schwarz and \eqref{eq:cutpos} the result tends to zero. But by disjoint supports and dominated convergence the limit is minus the pairing of that input with \(\mathsf P V\). This is strictly negative if \(V\ne0\), by strict positivity of both heat kernels through the nonzero multiplier \(N\). Thus \(V=0\), and both assertions follow from the heat formulas.

If \eqref{eq:increase} fails along parameters tending to zero, take a sequence for which the ratio on the left divided by \(h_1\) tends to a nonpositive number. Boundedness of these ratios follows from Lipschitz continuity. Divide the differences of the two rays by \(h_1\). By \eqref{eq:growth} and \eqref{eq:initiallip}, after extraction we obtain a bounded solution of \eqref{eq:limitlin} with \(w(0)=v_\infty\ge1\), a weak limit in \(H\). For positive times use compactness of the heat image of the initial data. The source integrals over a short initial part are uniformly small in \(H\), which gives the limiting mild formulas. By the preceding positivity argument \(w(t)>0\) inside for every \(t>0\).

If the limiting ratio is negative, \eqref{eq:slowdiff} and \eqref{eq:track} give \(\ip{\chi_*}{w(S_0+t)}\le-c\ee^{-\gamma_0 t}+K\ee^{-bt/3}\) for each fixed \(t>0\). For large \(t\) this contradicts positivity. If the ratio is zero, \eqref{eq:track}, \eqref{eq:slowdiff} and Lipschitz continuity of the selected graph give \(\norm{(w,r_1)(S_0+t)}\le K\ee^{-bt/3}\). The two limiting base states in the secant of \(h'\) tend uniformly to zero. This follows from the whole-line compactness argument preceding \eqref{eq:ufast}, also at the reference parameters. Hence \(K(t,\cdot)\ge(1-\eta)\Lambda_*N\) eventually for any \(\eta>0\). Use \eqref{eq:poslin} with \(\Lambda'=\Lambda_*\) and \(\mu_\eta<b/3\). The pair is a nonnegative supersolution there, and \(w\) at the initial cut dominates a positive heat image. The comparison following \eqref{eq:positivegap} contradicts the exponential upper bound. This proves \eqref{eq:increase}.
\subsection{The two graphs and the exact minimizer}

For a bounded function \(x\), write \(x=\xi+s\ind\), where \(s\) is its spatial mean, \(\ind\) is the constant function one and \(\xi\) has mean zero. The following result specifies the alternatives in Theorem~\ref{th:application}. In the switching case fix the phase of the crossing by \(q=q_a/2\), using \(q=\ip{\chi_*}y\). In a finite optimum take \(s_T\) to be a time hitting this level in the transition between the two long residences.

Tracking begins at time \(S_0\) on the ray. By \eqref{eq:sigma} and \eqref{eq:rescaled}, the corresponding point on the solid branch of Figure~\ref{fig:curves} has \(X_1=\sigma(x)/|q_a|\). Fix a mean-zero \(\xi\) with \(\snorm\xi\le2K_0\). By \eqref{eq:increase}, \(\sigma(\xi+s\ind)\) increases strictly with \(s\) in the enlarged ball. Write \(\tau_a(\xi)\) and \(\tau_0(\xi)\) for the means at which \(\sigma\) takes the values \(q_a\) and zero, respectively.

Figure~\ref{fig:thresholds} gives the exponent \(\alpha_1\) of the first residence in each case. When the minimizer switches, the exponent in the value correction depends on both residences and equals \((\alpha_1^{-1}+\lambda_0^{-1})^{-1}\) by Theorem~\ref{th:selection}.

Within the prescribed ball switching occurs up to and including the disk. At \(\sigma=q_a\) the tracked motion stays at \(a\), whereas the finite-horizon minimizer later leaves a neighborhood of \(a\) for zero. The square marks fast entry at zero.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.78cm,y=1cm,font=\small]
  \draw[inkblue,line width=1.1pt] (-2.46,0)--(-1,0);
  \draw[black!75,line width=.75pt] (-1,0)--(2.46,0);
  \fill[inkblue] (-1,0) circle[radius=2.9pt];
  \fill[ochre] (1,0) ++(-2.6pt,-2.6pt) rectangle ++(5.2pt,5.2pt);
  \foreach \pos/\level/\shift/\rate in {
    -2/{\sigma<q_a}/{s<\tau_a}/{\lambda_a},
    -1/{\sigma=q_a}/{s=\tau_a}/{2\lambda_a},
     0/{q_a<\sigma<0}/{\tau_a<s<\tau_0}/{\lambda_0},
     1/{\sigma=0}/{s=\tau_0}/{2\lambda_0},
     2/{\sigma>0}/{s>\tau_0}/{\lambda_0}}
  {
    \node at (\pos,.41) {\(\level\)};
    \node at (\pos,-.41) {\(\shift\)};
    \node at (\pos,-.90) {\(\alpha_1=\rate\)};
  }
\end{tikzpicture}
\caption{The five cases of Corollary~\ref{cor:application} in order of increasing mean (schematic).}\label{fig:thresholds}
\end{figure}

\begin{cor}\label{cor:application}
In Theorem~\ref{th:application} one may choose the parameter ranges so that for each fixed \(\snorm x\le K_0\) the exact minimizer is unique for all sufficiently large \(T\). We have
\begin{equation}\label{eq:tie}
       d(x,a)+W(a)=d(x,0)+W(0)
                \quad\Longleftrightarrow\quad
                       \text{compulsory switching from \(a\) to zero}.
\end{equation}
Otherwise the left score is strictly larger. There are two graphs \(\tau_a(\xi)<\tau_0(\xi)\) for mean-zero \(\snorm\xi\le2K_0\), Lipschitz in \(H\), with common Lipschitz bound and \(c\eps\le\tau_0-\tau_a\le K\eps\). Put
\[
         \theta_{\iota}=\frac{\lambda_0}{\lambda_0+\iota\lambda_a},\qquad
         \nu_{\iota}=\iota\lambda_a\theta_{\iota},\qquad F_T=V_T(x)-mT-W(x).
\]
For \(x\) in the prescribed ball the alternatives are as follows. Each \(C_x\) in the last column is strictly positive.
\[
\begin{array}{@{}lll@{}}
 \toprule
 \text{Mean at fixed }\xi&\text{Long-horizon minimizer}&
                      \text{Equivalent of }F_T\\
 \midrule
 s<\tau_a       & a\to0,\quad s_T=\theta_1T+O(1)& C_x\ee^{-\nu_1 T}\\
 s=\tau_a       & a\to0,\quad s_T=\theta_2T+O(1)& C_x\ee^{-\nu_2 T}\\
 \tau_a<s<\tau_0& \text{one residence at zero}& C_x\ee^{-\lambda_0 T}\\
 s=\tau_0       & \text{one residence at zero}& C_x\ee^{-2\lambda_0 T}\\
 s>\tau_0       & \text{one residence at zero}&-C_x\ee^{-\lambda_0 T}\\
 \bottomrule
\end{array}
\]
More precisely, with the coefficients \(c_j\) of \eqref{eq:alpha} in the specified phase, for a switch with index \(\iota=1,2\),
\begin{equation}\label{eq:timefull}
 \begin{gathered}
 L_x=\iota\lambda_a c_1,\quad R_0=\lambda_0 c_2,\qquad
 s_T=\theta_{\iota}T+\frac{\log(L_x/R_0)}{\iota\lambda_a+\lambda_0}+o(1),\\
       C_x=L_x^{\theta_{\iota}}R_0^{1-\theta_{\iota}}/\nu_{\iota},\qquad
       \inf\spec\cQ_T\sim
          \frac{\iota\lambda_a+\lambda_0}{\int_\R\norm{\dot u_1}^2\,\de t}
                          \,\nu_{\iota} C_x\ee^{-\nu_{\iota} T}.
 \end{gathered}
\end{equation}
For a single residence \(C_x=|c_1|\) and the second variation stays uniformly positive for large \(T\). In the table and \eqref{eq:timefull}, \(x,\eps,\beta\) are fixed as \(T\to\infty\).
\end{cor}

\begin{proof}
For fixed \(\xi\) take \(|s|\le2K_0+1\). The data are in the enlarged ball. At the lower endpoint \(x\le-1\), at the upper \(x\ge1\). With \(\snorm a<1/2\) compare the lower datum to \(a\) and the upper to zero by \eqref{eq:increase} with \(h_1=1/2\) and a common sufficiently large \(C_0\) depending on \(K_0\). Since \(\sigma(a)=q_a,\ \sigma(0)=0\), both levels are strictly between the endpoint values. Define the graphs by
\[
     \sigma(\xi+\tau_a(\xi)\ind)=q_a,\qquad
     \sigma(\xi+\tau_0(\xi)\ind)=0 .
\]
They exist and are unique by continuity and \eqref{eq:increase} with \(v=\ind\). The Lipschitz bound in \(H\) and strict lower bound on changes in \(s\) give the Lipschitz estimates for the two graphs by comparing at equal shifts. They give the two-sided gap estimate since \(|q_a|\) is comparable to \(\eps\) by \eqref{eq:tune} and \eqref{eq:center}.

Every itinerary starts with the unique ray. Its limiting well is \(a\) exactly at or below the first graph by \eqref{eq:chosen}. The only exit comes from zero by Proposition~\ref{prop:exit}. The only possible crossing is \(a\to0\), and its profile is unique up to translation. Thus there is just one itinerary, and Theorem~\ref{th:profiles} applies to every sequence of exact minimizers. If the ray tends to \(a\), calibration gives equality of the scores by \eqref{eq:direction}. Conversely at a score tie one can approach \(a\) with excess tending to \(W(x)-W(a)\), replay its steady input for diverging times, then append optimal free suffixes of diverging duration. By \eqref{eq:replay} and \eqref{eq:expansion} the total errors tend to zero. There are interior times tending in state to \(a\), so the unique itinerary must use \(a\) by Theorem~\ref{th:profiles}. This proves \eqref{eq:tie}. Also \eqref{eq:attain} is equivalent to the ray tending to zero. Indeed the prefix defect of a path in \eqref{eq:attain} tends to zero by \eqref{eq:direction}, so all prefixes are calibrated. The converse follows from the same identity.

The strict frequency tests, simple pairs and all profile conditions of Theorems~\ref{th:selection} and \ref{th:curvature} have now been proved. For the fast case use \eqref{eq:opposite}. For an ordinary singleton use the sign of its incoming coefficient, \eqref{eq:sig} and positivity of the exit coefficient. The two theorems give eventual uniqueness and all entries of the table. For two residences the exponents are \(\iota\lambda_a,\lambda_0\). Substitution into \eqref{eq:offset}, \eqref{eq:win} and \eqref{eq:eig} gives \eqref{eq:timefull}, since the matrix in \eqref{eq:matrix} then has size one.

To justify the phase in the full limit, extract any sequence and translate its crossing limit to the specified level. The limiting \(q\) is strictly increasing there, so the finite trajectories hit this level nearby. All hits within the bounded crossing window differ by \(o(1)\), since every limit of such hits gives that same phase. Equivalently one may choose a hit closest to \(\theta_{\iota} T\), which by \eqref{eq:offset} lies a bounded distance from the crossing on every extraction. The estimates \eqref{eq:tube} on the two successive intervals, or the one interval in the other cases, follow from Corollary~\ref{cor:single}. Their constants may be chosen for all long horizons at this fixed datum. Indeed after removal of fixed strips from the ends of the indicated intervals the states must be in the small tubes of Lemma~\ref{lem:tube}. Failure for arbitrarily large strips would contradict the gap convergence on an extraction with these phases. Short horizons in the single-residence case are covered by the common bounds.

For the first two rows Corollary~\ref{cor:budget} also gives the full range of fractions with approximate inputs. At error rate \(0\le\gamma<\nu_{\iota}\), the first fraction can be any point of
\[
                  [\,\gamma/(\iota\lambda_a),\,1-\gamma/\lambda_0\,].
\]
At \(\gamma\ge\nu_{\iota}\) only \(\theta_{\iota}\) is possible. These fractions refer to origins in Theorem~\ref{th:profiles}, so no phase regularity of the approximate input is needed. The itinerary is unique. Corollary~\ref{cor:norm} thus gives \eqref{eq:robust} at rate \(\nu_{\iota}\), with the full limit \eqref{eq:robustcost} at finite rescaled budget.

The initial states \(a\) and zero have constant rays. They lie on their respective graphs and \(\theta_2\to1/3,\ \theta_1\to1/2\) by \eqref{eq:rates}. This proves Corollary~\ref{cor:application} and Theorem~\ref{th:application}.
\end{proof}

\section{A cubic reaction with cheaper periodic operation}\label{sec:failure}

We prove Theorem~\ref{th:failure}. The mechanism uses an exterior observation whose time average vanishes to second order about every steady profile in a limiting measurement. A finite periodic motion has a nonzero average for the same measurement. We approximate it by smooth targets, with bounds uniform in the temporal frequency, and keep two strict steady minima at equal value throughout the final comparison.

\subsection{Two coefficients at the outer boundary}

Take \(\Omega=(-R,R)\), \(0<r\le R/2\), \(f(y)=y^3\). On each exterior interval use \(s=R-|x|\), increasing inward. A steady profile there satisfies \(Y_b''=Y_b^3\), \(Y_b(0)=0,\ Y_b'(0)=b\). If \(F\) has initial slope one, then \(F'=\sqrt{1+F^4/2}\) up to blowup at the finite length \(l_*=\int_0^\infty(1+t^4/2)^{-1/2}\,\de t\). Thus
\begin{equation}\label{eq:cubicslope}
     Y_b(s)=\operatorname{sign}(b)\sqrt{|b|}\,F(\sqrt{|b|}\,s),
             \qquad |b|< (l_* /(R-r))^2
\end{equation}
with \(Y_0=0\). Finiteness at the interface gives the strict bound. In particular, on a fixed shorter collar such as \(0\le s\le R/3\), all fixed-order spatial and slope derivatives are bounded uniformly even over all steady inputs. For slope zero use smooth dependence in the ordinary differential equation. Taylor recursion gives only powers \(s^{4j+1}\). In particular the coefficient of \(s^5\) is \(b^3/20\) and that of \(s^{11}\) vanishes.

For a time-periodic state smooth on the collar, let \(b(t)=\partial_s y(t,0)\) on one side and let \(A_j(t)\) be its Taylor coefficient of \(s^{2j+1}\). The equation \(y_{ss}=y_t+y^3\) and the zero boundary data give vanishing even coefficients and
\begin{equation}\label{eq:jets}
       A_0=b,\qquad (2j+3)(2j+2)A_{j+1}
                   =A_j'+\sum_{i+k+l=j-1}A_i A_k A_l .
\end{equation}
Here primes on time-dependent coefficients denote time derivatives. Thus
\[
 A_1=b'/6,\quad A_2=b''/120+b^3/20,\quad
                      A_3=b'''/5040+13b^2b'/840 .
\]
With \(\langle\cdot\rangle_t\) denoting time average, this gives
\begin{equation}\label{eq:signal}
 20\langle A_2\rangle_t=\langle b^3\rangle_t,\qquad
                  103950\langle A_5\rangle_t=\langle(b')^3\rangle_t .
\end{equation}
Indeed \(110\langle A_5\rangle_t=\langle3b^2A_3+6bA_1A_2+A_1^3\rangle_t\).
The terms proportional to \(b^4b'\) integrate to zero. Integration by parts gives
\(\langle b^2 b'''\rangle_t=\langle(b')^3\rangle_t=-2\langle b b'b''\rangle_t\), with resulting coefficient \(3/5040-1/240+1/216=1/945\).

Choose \(\psi_j\in C_c^\infty(1,2)\) with \(\int t^k\psi_j(t)\,\de t=\ind_{k=j}\) for \(0\le k\le11\), for \(j=5,11\). One may multiply a bump positive on an interval by a polynomial of degree at most eleven and solve using the positive definite moment matrix. For \(0<2\eta<R/3\) put
\begin{equation}\label{eq:collar}
 \begin{gathered}
   Z_{j,\eta}(s)=\eta^{-j-1}\psi_j(s/\eta),\qquad a_5=20,\quad a_{11}=103950,\\
   \cP_{j,\eta}(y)=\frac{a_j}{2}\sum_{\pm}\int Z_{j,\eta}(s)y(\pm(R-s))\,\de s .
 \end{gathered}
\end{equation}
The integral on one side extracts the coefficient of \(s^j\) with error bounded by \(K\eta^{12-j}\sup|\partial_s^{12}y|\). The same bound applies to differentiated profiles. Thus \(\cP_{5,\eta}\) converges to the average of the two cubed slopes and \(\cP_{11,\eta}\) to zero on all steady states, including two derivatives in the slopes. Their time averages on smooth periodic motions have the two limits in \eqref{eq:signal}, averaged over the sides.

For each fixed \(r>0\) there is a genuine periodic input with strictly positive limiting eleventh observation. Start on the exterior with the linear heat solution
\[
  v(t,s)=\Ima\left(
   \ee^{\ii t}\frac{\sinh(\sqrt{\ii}\,s)}{\sqrt{\ii}}
       +\ee^{2\ii t}\frac{\sinh(\sqrt{2\ii}\,s)}{2\sqrt{2\ii}}\right).
\]
Multiply its continuation by a smooth cutoff equal to one through the interface and slightly beyond, zero near the center. Reflect evenly. Then \(v_t-v_{xx}=Bu_1\) for a smooth \(2\pi\)-periodic input supported strictly inside \(\omega\). For input \(\delta u_1\) the cubic periodic response is \(y_\delta=\delta v+O(\delta^3)\), including the boundary slope and its first time derivative. Indeed the periodic Dirichlet heat inverse is bounded on \(C^k_{\rm per}(\R;C(\overline\Omega))\) by integration from the past, for each fixed integer \(k\). Apply the implicit function theorem to \(y=\delta v-(\partial_t-\partial_{xx})^{-1}y^3\) there. Taking \(k=10\), the equation for \(y_{xx}\) and interval Dirichlet inversion give spatial derivatives through order twelve, spending one time derivative per two spatial derivatives. On each side
\[
          b_\delta'(t)=\delta(\cos t+\cos 2t)+O(\delta^3),\qquad
                 \langle(\cos t+\cos 2t)^3\rangle_t=3/4 .
\]
Fixing \(\delta>0\) small gives the claimed sign. It remains to make this observation large in the cost while keeping the entire family of frequency forms positive.
\subsection{A small actuator and estimates uniform in frequency}

Use the fixed space \(\mathcal U=L^2((-1,1),\de\xi/2)\), with mean \(\mu(g)=\int_{-1}^1g\,\de\xi/2\). Write \(u(x)=g(x/r)/(2r)\) on \(\omega\), so \(2r\norm u^2=\norm g_{\mathcal U}^2\), and let \(B_rg=Bu\). Put \(B_0g=\mu(g)\delta_0\) as an auxiliary limit. In the dual of the gradient norm on \(\V\),
\begin{equation}\label{eq:point}
                \norm{B_r-B_0}_{\mathcal U\to H^{-1}}\le\sqrt r
\end{equation}
by \(|\varphi(r\xi)-\varphi(0)|\le\sqrt r\norm{\varphi'}\). For every \(r\ge0\) in this range the steady state \(Y=Y_r(g)\) exists uniquely by minimizing the strictly convex Dirichlet plus quartic energy with forcing \(B_rg\). On bounded input balls it is bounded in \(\V\) by energy testing. By \eqref{eq:point} and monotonicity it converges in \(\V\) to \(Y_0(g)\) uniformly on such balls. Convergence includes the first two derivatives in operator norm. In fact \(A_Y=-\partial_{xx}+3Y^2\) has inverse \(H^{-1}\to\V\) of norm at most one in the gradient norms, and \(\V\hookrightarrow C(\overline\Omega)\). Use the implicit function theorem and subtract the derivative equations with sources \(B_r v\) and \(-6Yw_1w_2\), where \(w_i\) are first variations.

For two parameters \(\theta,M\) take the even target on the two observation intervals
\begin{equation}\label{eq:cubictarget}
          z(\pm(R-s))=\frac{20\theta Z_{5,\eta}(s)+103950 M Z_{11,\eta}(s)}
                                  {4r\beta} .
\end{equation}
The scaled steady cost \(2r(\ell-\ell(0,0))\) becomes
\begin{equation}\label{eq:cubiccost}
 \mathcal J_{r,\eta}(g)=\tfrac12\norm g_{\mathcal U}^2+
       r\beta\norm{CY}^2-\theta\cP_{5,\eta}(Y)-M\cP_{11,\eta}(Y).
\end{equation}
The same formula for the running cost uses the actual time-dependent state. Denote the inward slopes of the steady \(Y\) at the two outer ends by \(b_\pm\). For a complex input direction \(v\in\mathcal U_\Cplx\) define
\begin{equation}\label{eq:cubicvar}
           W_1=(A_Y+\ii\nu)^{-1}B_r v,\qquad
                    W_2=-A_Y^{-1}(6Y|W_1|^2)
\end{equation}
and write \(w_\pm,\xi_\pm\) for their respective inward slopes. The frequency form in the scaled variables is
\begin{equation}\label{eq:cubicform}
 \begin{split}
 \mathcal Q_{r,\eta}(v,\nu)
   ={}&\norm v_{\mathcal U}^2+
       2r\beta\big(\norm{CW_1}^2+\ip{CY}{CW_2}\big)\\
     &-\theta\cP_{5,\eta}(W_2)-M\cP_{11,\eta}(W_2).
 \end{split}
\end{equation}
For nonzero frequency \(W_2\) is twice the mean second state variation in the real harmonic direction. Thus \eqref{eq:cubicform} is twice the mean second cost derivative as in Lemma~\ref{lem:harmonic}. At zero it is the complexified static Hessian. At a well with \(r>0\) it is exactly \(2r\) times the quadratic form in \eqref{eq:test} on the rescaled direction.

We claim that for bounded \(\norm g_{\mathcal U}\), \(\norm v_{\mathcal U}\le1\), \(0\le r\le R/2\), uniformly for \emph{all} real \(\nu\),
\begin{equation}\label{eq:uniformjets}
 \cP_{5,\eta}(W_2)=\tfrac12\sum_\pm
            (3b_\pm^2\xi_\pm+6b_\pm|w_\pm|^2)+O(\eta),\qquad
                  \cP_{11,\eta}(W_2)=O(\eta).
\end{equation}
First compute the coefficients at a fixed frequency. On the collar the steady equation, the equation for \(\Rea(\ee^{\ii\nu t}W_1)\) and the second variation equation are exactly the equations through second order in a real amplitude for \(y_{ss}=y_t+y^3\). The second variation has mean \(W_2/2\) for \(\nu\ne0\). Its second harmonic can be obtained locally by solving the corresponding inhomogeneous linear ordinary differential equation with zero outer datum and any inward slope. This gives a formal expansion through order two satisfying the collar equations to that order, which is sufficient for the algebraic recursion \eqref{eq:jets}. Twice the mean second derivative of \(b^3\) is \(3b^2\xi+6b|w|^2\). That of \((b')^3\) vanishes at every constant \(b\). Apply \eqref{eq:signal}, and then continuity at \(\nu=0\).

For the error bounds, real-part testing in \eqref{eq:cubicvar} gives uniform \(\V\) bounds on both variations. On the fixed collar \(W_1''=(3Y^2+\ii\nu)W_1\). Testing with a cutoff \(\zeta^2\overline{W_1}\) supported short of the inner edge, possibly nonzero at \(s=0\), gives
\[
      \int\zeta^2|W_1'|^2+|\nu|\int\zeta^2|W_1|^2
                                  \le K\int|\zeta'|^2|W_1|^2 .
\]
Use the real part first to absorb the cross term, and then the imaginary part. Iterating on finitely many nested collars gives decay of the local \(L^2\) norms of \(W_1,W_1'\) by any prescribed power of \(|\nu|^{-1}\) at large frequency. Each further two derivatives from the equation cost at most one power of \(1+|\nu|\), since the steady coefficients have uniform derivatives. By one-dimensional Sobolev embedding the spatial derivatives through order twelve are uniformly bounded on a smaller fixed collar. The equation for \(W_2\) gives the same bounded derivatives there. Taylor estimation in \eqref{eq:collar} proves \eqref{eq:uniformjets}.

Moreover, \(W_1,W_2\) converge in \(\V\) to their point-source counterparts uniformly over these directions and frequencies as \(r\to0\), by subtraction in \eqref{eq:cubicvar} and \eqref{eq:point}. Their slopes converge uniformly too, by the common collar \(C^2\) bounds and compactness into \(C^1\) there. The same argument applies to the static derivatives, and to continuity under small changes in \(g\) uniformly in \(\nu\). Consequently in the joint regime
\begin{equation}\label{eq:joint}
                       r\to0,\qquad (1+|M|)\eta\to0 ,
\end{equation}
for bounded \(\theta\), \eqref{eq:cubiccost} converges uniformly in \(C^2\) on bounded balls to
\begin{equation}\label{eq:limitprice}
      \mathcal J_0(g)=\tfrac12\norm g_{\mathcal U}^2-\theta b(\mu(g))^3 ,
\end{equation}
where \(b\) is the common slope at \(r=0\). The forms \eqref{eq:cubicform} converge uniformly on unit vectors and all frequencies to the expression using the limiting slopes in \eqref{eq:uniformjets}, with the terms in \(r\) and \(M\) removed. In particular \eqref{eq:joint} allows a large \(M\) chosen after \(r\).
\subsection{The tie in the point-source limit}

The state for \(B_0 g\) is even by uniqueness. On each side it equals \(Y_b\) on \([0,R]\), and the derivative jump gives \(\mu=2Y_b'(R)\). This is a smooth increasing bijection from \((-(l_*/R)^2,(l_*/R)^2)\) onto \(\R\). Indeed \(Z=\partial_bY_b\) satisfies \(Z''=3Y_b^2Z,\ Z(0)=0,\ Z'(0)=1\), so \(Z'(R)>0\), and blowup gives the endpoint limits. The least norm at fixed mean \(\mu\) is attained by the constant \(g=\mu\). Negative \(\mu\) has positive cost for \(\theta>0\), and for \(b>0\) the cost of this constant is \(b^3(\Theta(b)-\theta)\), where
\[
 \Theta(b)=\frac{2Y_b'(R)^2}{b^3}=\frac{2 F'(R\sqrt b)^2}{b},\qquad
 \frac{b\Theta'(b)}{\Theta(b)}
          =\frac{tF(t)^3}{F'(t)}-1,\qquad t=R\sqrt b .
\]
The ratio \(tF^3/F'\) goes from zero to infinity with positive derivative, since \(v^3/\sqrt{1+v^4/2}\) is strictly increasing for \(v>0\) with positive derivative. Thus \(\Theta\) has one nondegenerate minimum at \(b_*>0\). For \(\theta_*=\Theta(b_*)\), \eqref{eq:limitprice} has exactly two minima of value zero, at zero and at the constant \(\mu_*=2Y_{b_*}'(R)\). The scalar curvature is positive at each, and the part orthogonal to constants enters only by half its squared norm.

At zero the limiting frequency form is the identity. At \(\mu_*\) put \(Y=Y_{b_*}\) and solve on \([0,R]\)
\[
  R_\nu''=(3Y^2+\ii\nu)R_\nu,\quad R_\nu(0)=0,\quad R_\nu'(0)=1 .
\]
Then \(W_1=wR_\nu\) on each half and \(2wR_\nu'(R)=\mu(v)\). Let \(K\) solve \(-K''+3Y^2K=0\), \(K(0)=1,\ K'(R)=0\), so \(K>0\). Since \(W_2'(R)=0\) in the half-coordinate, testing its equation against \(K\) gives
\(\xi=W_2'(0)=-6|w|^2\int_0^R KY|R_\nu|^2\,\de s\).
The limiting form is therefore
\begin{equation}\label{eq:bracket}
 \norm{v-\mu(v)}_{\mathcal U}^2+|w|^2
 \left(4|R_\nu'(R)|^2-6\theta_* b_*
        +18\theta_*b_*^2\int_0^R KY|R_\nu|^2\,\de s\right).
\end{equation}
Where \(V=|R_\nu|>0\), differentiation gives \(V''\ge3Y^2V\) since the angular contribution is nonnegative and the frequency term has zero real part. Near zero \(V(0)=0,\ V'(0+)=1\). Integration and comparison up to any first positive zero give \(V\ge R_0,\ V'\ge R_0'>0\), precluding such a zero. Thus \(|R_\nu'(R)|\ge R_0'(R)\). The bracket in \eqref{eq:bracket} at zero frequency is \(c_*>0\) by static coercivity. At frequency \(\nu\) it is at least \(c_*+4(|R_\nu'(R)|^2-R_0'(R)^2)\) by positivity of \(KY\). Consequently the form is bounded below by
\[
       \norm{v-\mu(v)}_{\mathcal U}^2+
                \min\{1,c_*/(4R_0'(R)^2)\}|\mu(v)|^2 .
\]
This is a uniform positive gap, including frequencies at which the inward response is small.

\subsection{Returning to distributed control}

Choose two disjoint small closed input balls about the limiting minima, and then a short closed interval of positive \(\theta\) around \(\theta_*\). By the convergence in \eqref{eq:joint}, throughout both balls all frequency forms, including the steady Hessians, have common positive lower bounds for small \(r\) and \((1+|M|)\eta\). Zero remains a critical point with value zero, since a first steady variation at zero is linear on each exterior interval and both observations annihilate its first moment.

On the ball of radius \(d\) at \(\mu_*\), the Hessian dominates \(\gamma I\) for some \(\gamma>0\). We can arrange that the gradient norm at the center is less than \(\gamma d/4\) by taking the parameter interval and perturbations small. The cost is strictly higher on the boundary than at the center, and has a unique minimum in the interior by weak lower semicontinuity of a continuous convex function on the ball. Its value varies continuously in \(\theta\), for example by uniform Lipschitz dependence on this ball. At the limiting tie its derivative in \(\theta\) is \(-b_*^3<0\), by the implicit function theorem at the nondegenerate minimum. Thus the two ends of the parameter interval give opposite signs, preserved by uniform convergence. An intermediate \(\theta\) gives a tie with zero.

To exclude other global minima, the reward terms in \eqref{eq:cubiccost} are uniformly bounded on the full input space by \eqref{eq:cubicslope}, \eqref{eq:collar} and \eqref{eq:joint}. The squared norm therefore excludes the exterior of a fixed large ball. At \(\theta_*\) the limiting price has a positive gap off the two small balls. Indeed a sequence of costs tending to zero has orthogonal part tending to zero and scalar means approaching the two zeros by scalar coercivity. A sufficiently short interval in \(\theta\) and uniform convergence on the large ball preserve this gap. The rescaling from \(g\) to \(u\) is bijective at each \(r>0\) and has the same factor \(2r\) for squared norms and cost. Thus the frequency gaps transfer to \eqref{eq:test}.

Finally fix any sufficiently small positive \(r\). Use the periodic competitor following \eqref{eq:signal} for that \(r\). Its positive energy terms in \eqref{eq:cubiccost} are finite, the fifth observation remains bounded as \(\eta\to0\) and the mean eleventh observation has a strictly positive limit. Choose \(M>0\) large enough for a strictly negative mean for all \(\theta\) in the fixed interval and all sufficiently small \(\eta\). Then take \(\eta\) small enough also for the preceding perturbation estimates, and tune \(\theta\) to the tie. The target \eqref{eq:cubictarget} is now a single smooth target compactly supported in the exterior. Both steady optima have scaled excess zero, whereas a periodic input has negative scaled excess. This proves Theorem~\ref{th:failure}. The time-fraction conclusion of Theorem~\ref{th:value} applies to the true finite-horizon minimizers.

\section{Discussion}\label{sec:discussion}

The problem of selecting a steady minimizer has three distinct comparisons. The first concerns the cost per unit time. For a monotone reaction the heat flow contracts differences under a common input, so periodic replay tests this cost even when there is no periodic minimizer of finite period. The cubic example exploits a temporal boundary coefficient that every steady profile misses. It leaves open the structure of the motions attaining the lowest long-time mean in that example.

At the next order, the price of reaching a well must be combined with the price of leaving it. In \eqref{eq:direction} the score of zero is always minimal. Nevertheless, at the tie in \eqref{eq:tie} the unique minimizing ray approaches the negative well. A path can approximate the transition infimum to zero by waiting increasingly long near that negative well. Attainment by a ray and equality of the infima thus have different consequences for a finite-horizon minimizer.

Finally the exponentially small comparison selects lengths. In \eqref{eq:timefull} the energy scale that determines the displacement of the crossing also determines the least second variation. In particular eventual uniqueness is consistent with an exponentially small cost for shifting the transition. At larger displacements the entire region in \eqref{eq:offsetset} records the effect of a nonzero error budget. The loss of a uniform lower bound occurs despite strict frequency gaps at both steady optima. The quadratic bound of Theorem~\ref{th:dissipation} holds towards the two-point set. The equality of a directed price in Theorem~\ref{th:uniform} explains why this bound permits an interior switch.

The value expansion, the description of interior limits and the equivalence in Theorem~\ref{th:uniform} allow arbitrary leading spectrum. The formulas for timing and the small eigenvalues use simple real leading modes. Oscillatory or multiple leading modes, a vanishing interaction beyond the reflection in \eqref{eq:reflect}, and ties after the comparison in Theorem~\ref{th:selection} can require further information. The prices in \eqref{eq:costs} involve arbitrarily long durations. A finite procedure for testing their equality for a general target is still missing.

\paragraph{Use of artificial intelligence.}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}